\documentclass{llncs}
\def\Extended{1}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs,color,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\usepackage[hidelinks,hypertexnames=false,bookmarks=false,pdfauthor={},pdftitle={Sub-One-Bit Distributed Garbling against a Dishonest Majority}]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathcal R}
\newcommand{\adv}{\mathcal A}

\newcommand{\poly}{\operatorname{poly}}

\newcommand{\bits}{\{0,1\}}
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\fl}[1]{\lfloor#1\rfloor}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}
\newcommand{\g}{\mathbf g}
\newcommand{\Ga}{\mathsf{G}}
\newcommand{\Ev}{\mathsf{E}}
\newcommand{\pp}{\mathsf{pp}}
\newcommand{\prep}{\mathcal F_{\mathrm{prep}}}
\newcommand{\auth}{\mathcal F_{\mathrm{check}}}
\newcommand{\out}{\mathrm{out}}
\newcommand{\inp}{\mathrm{in}}

\newcommand{\dd}{D_*}
\newcommand{\mi}{M_{\inp}}
\newcommand{\mo}{M_{\out}}
\newcommand{\cs}{\mathcal C}

\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\dig}{\mathsf d}
\newcommand{\lin}{\mathsf{Lin}}

\newcommand{\OTcost}{P_{\mathrm{aux}}}
\newcommand{\he}{\mathrm{he}}
\newcommand{\prg}{\mathsf{PRG}}

\begin{document}
\title{Sub-One-Bit Distributed Garbling\\against a Dishonest Majority}
\author{
Tianpei Lu$^{1}$ \quad Xinle Cao$^{1}$ \quad Cong Wang$^{2}$ \quad Kui Ren$^{1}$\\[6pt]
\normalsize $^{1}$The State Key Laboratory of Blockchain and Data Security, Zhejiang University. \\
\normalsize $^{2}$City University of Hong Kong\\[4pt]
\small \texttt{\{lutianpei, kuiren\}@zju.edu.cn}, \quad \texttt{xinlecao72@gmail.com},  \quad \texttt{congwang@cityu.edu.hk}
}\institute{}
\maketitle
\thispagestyle{plain}
\begin{abstract}
How much must each garbler send to generate and reveal a garbling of a public Boolean circuit against a dishonest majority? While centralized succinct garbling achieves sub-one-bit size on layered circuits [CRYPTO 25], state-of-the-art distributed garbling [ePrint 26/3052] still requires each party to send roughly one bit per gate when revealing shares on general circuits, improving on classical BMR [STOC 90] only in the per-gate factor. We break the one-bit barrier for general arbitrary-fan-out circuits under one evaluation, static corruption of all but one garbler, and active security with selective abort. For a circuit with $G$ binary gates (counting all original gates, including XOR), depth $D$, and $M$ input and output bits, we give a constant-round protocol with per-party communication at most $(1/4+o(1))G+(D+M+1)\poly(\lambda,n)$ bits, a fourfold reduction in the leading term over [ePrint 26/3052]. On circuits whose edges join only consecutive gate layers, the leading coefficient drops further to $O(1/\log\log\lambda)$. Our graph-theoretic cover alternates a degree test with the closure of small parent-child neighborhoods, while cryptographic preparation amortizes secret multiplications per layer rather than per gate under decisional Ring-LWE, an indexed constant-locality pseudorandom generator, and an oblivious-transfer hybrid with broadcast for auxiliary calls.

We also construct an input-independent offline sharing protocol for a fixed circuit: adding a short random integer to each correction hides the bounded rounding carry, yielding purely local post-setup computation for one honest garbler and jointly distributed shares for any proper static corruption set under a larger Ring-LWE parameter family. Conversely, we prove that wide circuits exist requiring at least $(1/16-o(1))G$ single-output tables whenever cuts use original wires. Finally, we develop concrete-cost refinements that share prepared offset products across equal subtrees in $O(L^2\log r)$ products per layer and derive $L$ reader coordinates from $O(1)$ sampled rows per address.
\end{abstract}

\section{Introduction}

A garbled circuit~\cite{yao} can be short~\cite{ks08,zre15,rr21} and
still be expensive to construct. Suppose $n$ parties hold private
inputs to a public Boolean circuit and wish to provide one evaluator
with a garbling so that it can evaluate locally and either recover
correct outputs or detect cheating, even when the evaluator colludes
with all but one garbler. Removing the trusted garbler via secure
computation, as in Beaver, Micali, and Rogaway~\cite{bmr} and its
dishonest-majority follow-ups~\cite{dpsz12,lss16,hss17,wrk17}, turns
every private multiplication inside garbling into communication. A
compact output string therefore says little about how much each party
must send to produce it.

Li, Lin, and Lu~\cite{lll} recently sharpened this picture. On
sufficiently wide circuits, their parties generate garbling shares at
sublinear cost, yet the leading term reappears upon revelation: each
party still sends essentially one bit per Boolean gate. At that point
even a zero-cost preprocessing phase leaves one full bit per gate to
transmit.

Consider two XOR gates feeding an AND gate. An evaluator who needs only
the AND output could evaluate a single four-input truth table; paying
one bit for its output turns three charges into one. Two obstacles make
this intuition deceptive. First, each XOR may fan out to hundreds of
distant users across arbitrary layers, so eliminating intermediate wires
without blowing up truth-table arity is nontrivial. Second, jointly
preparing a secret encoding of a large-fan-in gate can easily cost more
communication than the bits saved. The first obstacle is combinatorial
and concerns which wires must persist; the second is cryptographic and
concerns which secret operations must be performed jointly.

\begin{quote}
\emph{Can each party send strictly less than one bit per original
binary gate, including the full cost of preparing the garbling, on
arbitrary circuit DAGs of sufficient width?}
\end{quote}

We answer affirmatively for a single evaluation with selective abort
against a dishonest majority. The leading per-party coefficient drops
to $2/3$ with four-input tables, to $17/35$ with fourteen-input tables,
and to $1/4+o(1)$ with slowly growing fan-in. The central principle is
to pay once per \emph{retained} gate while performing secret
multiplications once per \emph{layer}.

We also address input-independent offline sharing, where parties stop
with additive garbling shares before any input is chosen. Even for a
single packed integer, summing locally rounded shares can miss the
centralized value by a carry in $[0,n-1]$, which a party holding its
output share could later expose. Incorporating a small random integer
displacement directly into the central garbling hides this carry and
yields a simulation theorem via translated intervals.

\subsection{Main Results}

Let $G$ count all original fan-in-two gates, including XOR, in a public
circuit of depth $D$ with unrestricted fan-out and $M=\mi+\mo$ input
and output bit positions having public owners. The circuit, its wiring,
and a deterministic compiler are common input; circuit dimensions and
$n\ge2$ are polynomially bounded in the security parameter $\lambda$.
All parties act as garblers, and one may also act as the evaluator; if
the evaluator is separate, its messages are charged to that role.

\begin{center}\vspace{-4pt}
\fbox{\parbox{0.96\linewidth}{\small
\textbf{Ideal Functionality $\mathcal{F}_{\mathrm{eval}}$ (One-Shot Active Evaluation with Selective Abort).}
Parameterized by public circuit $C$ ($G$ binary gates, depth $D$, $M=\mi+\mo$ ports) and static corruption set $\cs$ of at most $n-1$ garblers (and possibly the evaluator).
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item \emph{Inputs:} Receive one bit per input port from its owner; on missing input or \texttt{abort} from $\adv$, output $\bot$ to all parties and halt.
\item \emph{Corrupted outputs:} Evaluate $y=C(x)$ and send all corrupted output port bits to $\adv$.
\item \emph{Selective delivery:} Receive from $\adv$ a subset of honest ports to suppress; output $\bot$ to suppressed ports and the true bit of $y$ to all others.
\end{enumerate}}}\vspace{-4pt}
\end{center}
We require computational real/ideal indistinguishability for one fresh execution without fairness; only client outputs are external, while the evaluator sees each sender's message.

\begin{theorem}[One-shot release]\label{thm:main}
Assume decisional Ring-LWE with small secrets and errors at the moduli
specified in Section~\ref{sec:params}, together with a
polynomial-stretch pseudorandom generator whose output bits are
computable by publicly indexed constant-depth bounded-fan-in circuits.
Over private authenticated channels with oblivious transfer (OT) and
synchronous broadcast for auxiliary calls, the functionality above
admits a constant-round protocol. For any
$4\le r\le\fl{\log_2\lambda}$, set $k=\fl{(r-2)/2}$ and $u=\fl{r/2}$,
and let $\theta_r\to 1/4$ be the quarter bound of
Theorem~\ref{thm:quarter}. For absolute constants $C,c>0$, define
\[
\begin{aligned}
 \eta_r=\min\Big\{&\theta_r,\ \frac{k+1}{2k+1},\
 \frac25+\frac{3}{5u},\ 0.318+C e^{-c\sqrt r},\\
 &0.308262+C e^{-c r^{1/3}},\
 0.299943+C(\log^2 r)/r\Big\}.
\end{aligned}
\]
For a fixed polynomial $P$, each party sends at most
\begin{equation}\label{eq:main}
 \left(1+O(1/\log\lambda)\right)\eta_r G
       +(D+M+1)P(\lambda,n)
\end{equation}
bits. If every gate-to-gate edge joins consecutive longest-path levels,
$\eta_r$ can be replaced by $1/\fl{\log_2 r}$. All local algorithms run
in polynomial time.
\end{theorem}

Equation~\eqref{eq:main} charges preparation, OT, public parameters,
reconstruction, output delivery, and checks, with $n$-fold broadcast
(the evaluator may \emph{receive} $n$ times the leading term). DDH-based
UC OT in the CRS model~\cite{pvw} preserves the bound while retaining
broadcast. Following the HSS-based succinct garbling
lineage~\cite{ill,lll}, Ring-LWE uses dimension $N=\Theta(\lambda)$ and
modulus bit length $O(\log^4\lambda)$ assumed directly.

\paragraph{Small arity vs.\ asymptotic limit.}
Writing $J=(D+M+1)P(\lambda,n)$, the sub-one-bit regime requires
$J=o(G)$. Crucially, breaking one bit per gate does \emph{not} rely on
the large thresholds of $\theta_r$: the elementary four-input
\texttt{Rank} cover already gives rate $2/3$ (and fan-ins $6,8$ give
$3/5,11/20$) with zero threshold overhead, while
$r=\Theta((\log\lambda)^\epsilon)$ ($0<\epsilon\le1$) attains
$1/4+o(1)$. On adjacent-level circuits, $J/G=O(1/\log\log\lambda)$
yields rate $O(1/\log\log\lambda)$. Narrow chains do not satisfy $J=o(G)$.

\paragraph{Offline shares as external outputs.}
In Section~\ref{sec:offline}, we fix the public circuit before inputs
are chosen and generate additive shares of a randomized garbling core,
both labels per input port, and output authentication keys, while
delivering decoding masks to their owners. For $K$ compiled tables,
generation costs $o(K)+(D+M+1)\poly(\lambda,n)$ bits per garbler and
subsequent opening costs $(1+o(1))K+(D+M+1)\poly(\lambda,n)$ bits,
authorizing a single input selection. With exactly one honest garbler,
all post-setup work is local and the Ring-LWE parameters of
Theorem~\ref{thm:main} suffice. For arbitrary proper static corruption
sets, a second construction achieves jointly uniform output shares
using short signed integer samplers and pairwise masks under a larger
Ring-LWE parameter family.

\begin{table}[t]
\caption{Leading communication terms for the indicated interfaces. $G$
counts all original binary gates, including XOR. Rows differ in setup,
assumptions, and local computation.}\label{tab:scope}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Setting & Quantity & Leading bound\\
\midrule
Ishai et al.~\cite{ill}, layered & Central garbling size
  & $O(G/\log\log\lambda)$\\
Li et al.~\cite{lll}, general & Per sender, share then reveal & $G$\\
This work, general & Per sender, one evaluation & $(1/4+o(1))G$\\
This work, adjacent levels & Per sender, one evaluation & $O(G/\log\log\lambda)$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to Prior Work}

Building on homomorphic secret sharing~\cite{bgi16,bks19}, Ishai, Li,
and Lin~\cite{ill} showed that paying one bit per large-fan-in gate
yields a subconstant rate for centralized garbling of layered circuits:
merging $a$ consecutive levels produces tables of at most $2^a$ inputs
whenever every edge advances one level. On general DAGs, that partition
argument fails: in a chain where gate $i$ reads gates $i-1$ and $i-2$,
every two-level partition keeps almost every gate regardless of width.

Li, Lin, and Lu~\cite{lll} distribute structured garbling so that heavy
per-gate work runs locally on shares, exposing a share-holding
interface before revelation. We compare against their share-then-reveal
application in Table~\ref{tab:scope}. Our one-shot proof simulates the
last honest sender's message directly, whereas our offline result
treats output shares as external outputs by fixing the circuit at setup
and deferring label selection to a later protected call.

Charbit et al.~\cite{ccmn} apply directed path hitting via feedback
vertex sets to reduce communication gates in a different MPC model,
obtaining a $2/5$ limiting hitting fraction. We adopt their
graph-theoretic starting point for finite-arity covers, then exploit
directed dependencies and distinct cut pins to reach $1/4+o(1)$ while
quantifying a $(1/16-o(1))G$ depth-robustness
barrier~\cite{val77,egs75,abp17}.
Cryptographically, a naive $r$-fold tensor product of length-$L$ vectors
has $L^r$ entries---already superpolynomial for $r,L=\Theta(\log\lambda)$.
Although $r=\Theta(\log\lambda/\log\log\lambda)$ keeps a direct tensor
polynomial (analyzed in Appendix~\ref{sec:direct}), our folded product
tree supports larger arity with substantially smaller setup.

\subsection{Technical Overview}

Our main bound rests on two claims: first, every binary DAG admits a
structural cover retaining at most $K\le\eta_r G+2\mo$ lookup tables
(LUTs) of fan-in at most $r$; second, garblers can jointly prepare and
release $K$ LUTs at $(1+o(1))K+(D+M+1)\poly(\lambda,n)$ bits per party.

\paragraph{Uniform quarter cover bound.}
To prove $\theta_r\to 1/4$ without outdegree or girth restrictions, we
iteratively remove a constant fraction of the remaining DAG while
charging at most $(1/4+1/k)$ roots per removed vertex and keeping every
unpaid path run shorter than $k$. Each reduction first runs a
topological sweep that pays for any vertex whose deletion destroys at
least four current two-parent vertices (joins), suppressing the
resulting single-parent chains by cutting a sparse height residue
modulo $k$. Whenever this sweep removes too few vertices, we undo it:
edge counting shows that more than half of the graph lies in
\emph{regular} balls where every vertex has indegree and outdegree two.
Inside a regular ball, walking parent-to-child-to-parent collects $l$
parents (or closes an earlier cycle) into a set $Z$ with boundary size
$h=|H(Z)|$ satisfying $|Z|\ge 2h-1$. Repeatedly closing $Z$ under
missing single parents and outside vertices with both parents in $Z$
never increases $h$. Stopping at $|Z|\ge 4h$ or exhaustion guarantees
at least $4h$ removed vertices (or $4l-1$ for $h=l$), because when
closure stalls, exactly $2h$ arcs leave $Z$ to $2h$ distinct
single-parent heads. Selecting nonadjacent balls removes a constant
fraction per round; after $s_l$ rounds, unpaid paths have length at
most $k^{s_l}-1$, fitting inside $r$ pins once
$k^{s_l}\le\fl{\log_2 r}$. Since these thresholds are large,
Section~\ref{sec:cover} also provides deterministic finite-arity covers
(Rank, FVS, Band), and Appendix~\ref{app:covers} develops probabilistic
covers reaching $0.318$, $0.308$, and $0.299943$ with faster decay in
$r$.

\paragraph{Structural lower bound.}
Conversely, Theorem~\ref{thm:hard} constructs wide polynomial-size
circuit families where every single-output structural cover cutting
original wires requires at least $(1/16-o(1))G$ roots. Each vertex
samples four earlier predecessors with probability proportional to
reciprocal distance and implements them via three binary gates. A
signed harmonic sum bounds how much path pressure short height
sequences can absorb, and sparse fresh marker inputs prevent long
surviving paths from hiding behind fewer than $r$ distinct pins.

\paragraph{Layer-shared product trees with unary readers.}
At each compiled layer $d$, the evaluator hashes all previously known
masked wire bits linearly into a length-$L$ digest $H_w(P)$ over $\R_q$
and holds exact labels $h=z+sx$ under secret key $s$ and uniform offset
$z$. Using the bilinear product of~\cite{lll}, garblers need secret
products only of the offsets. To support $r$-input LUTs, we switch the
incoming digest to $r$ leaf keys and multiply them along a balanced
binary tree, hashing each internal $L^2$-entry tensor back to length
$L$ and refreshing its labels to fresh offsets chosen \emph{before}
evaluation. All $(r-1)L^2$ offset products per layer can therefore be
prepared simultaneously without knowing any LUT address.

To extract a specific monomial for a gate, we traverse the product tree
depth-first from right to left using unary coordinate readers
as defined in Section~\ref{sec:unary}. Fixing row $i$ of the root tensor multiplies
the right subtree by coordinate $i$ of the left digest; reading the
right wires across all rows yields the left digest scaled by the right
monomial, after which reading the left wires finishes the product.
Signed sums of monomials select the unique LUT entry via secret-key
Ring-GSW ciphertexts of the masked truth table, and packing $b$ masked
output bits per scalar correction concentrates the $G$-dependent
communication into $\sum_d\ceil{K_d/b}$ words of $b+\ell$ bits. Setting
$\ell/b=O(1/\log\lambda)$ leaves $(1+o(1))K$ bits per sender.

\paragraph{One-shot simulation, bounded calls, offline sharing.}
In the one-shot release, simulating the last honest sender's truncated
word $\widetilde m_H$ requires only the evaluator's prescribed state,
target labels, and the other parties' prescribed shares, independent
of what corrupted parties actually transmit. A uniform shift $\alpha$
bounds boundary crossings by $|\nu|/\sigma$, after which layer-by-layer
Ring-LWE hybrids erase all source keys and a list-guessing argument
replaces private output checks by exact equality. To avoid superlinear
dependence on $D+M$, we decompose preparation and verification into
$O(\dd+M+1)$ bounded-size secure calls linked by algebraic
manipulation-detection (AMD) codes~\cite{amd} and instantiated via the
constant-round UC protocol of~\cite{ips}.

For input-independent offline sharing, the evaluator's prescribed
states are unavailable. Instead, each central correction word includes
a fresh uniform integer $D_i\in[0,T)$ with $n\ll T\ll 2^\ell$. Summing
locally floored shares misses the central floor by a carry
$c_i\in[0,n-1]$, so programming corrupted shares before their local
noise leaves the honest share at statistical distance at most
$(n-1)/T$. For multiple honest garblers, independent local noises sum
to a non-uniform law; we replace them by short signed integer shares of
a single $D_i$ plus pairwise pseudorandom masks on a spanning tree,
increasing the pack width $b$ above the short-call polynomial so that
generation remains $o(K)$.

\paragraph{Organization.}
Section~\ref{sec:cover} proves the uniform quarter bound, finite-arity
covers, and the $1/16$ lower bound. Section~\ref{sec:algebra} defines
the algebraic primitives and unary reader. Sections~\ref{sec:protocol}
and~\ref{sec:security} specify the distributed garbling protocol and
its security proof. Section~\ref{sec:backend} decomposes auxiliary
calls, sets asymptotic parameters, and completes the proof of
Theorem~\ref{thm:main}. Section~\ref{sec:offline} presents the
input-independent offline sharing protocols. Section~\ref{sec:concrete-summary}
summarizes our concrete-cost refinements and finite-size evaluation.
Appendices~\ref{app:covers}--\ref{app:baseline} contain alternative
finite-arity cover proofs, deferred backend and offline proofs,
concrete-cost protocols, full empirical benchmarks, and the direct
tensor baseline.

\section{Structural Circuit Covers}\label{sec:cover}

A structural cover retains original wires as single-output LUT roots.
Expand each root backwards until a cut of at most $r$ distinct primary
inputs or earlier roots meets every path. A cut may bypass a retained
wire, and we count every cut pin even if a truth table ignores it.
Since every compiled path expands into an original path, the compiled
depth is at most $D$. Temporarily remove the forced output roots; the
remaining simple DAG has $g$ gates of indegree at most two. Keeping
both input slots when forming tables, a connected expansion of $j$
binary gates uses at least $j-1$ internal wires and hence at most $j+1$
external pins.

\subsection{Uniform Quarter Bound}\label{sec:quarter}
\begin{theorem}[A quarter for arbitrary DAGs]\label{thm:quarter}
Let $G_0$ be a finite simple DAG on $g$ vertices of indegree
at most two. There is no outdegree or girth restriction. For
every integer $l\ge2$ put
\[
\begin{aligned}
 k&=6l+1,\qquad a=6l+4,\qquad B_j=\sum_{i=0}^j4^i,\\
 C_l&=1+8B_a,\qquad
 \delta_l=(2\max\{C_l,B_{2a+1}\})^{-1},\qquad
 s_l=k/\delta_l .
\end{aligned}
\]
One can deterministically delete at most $(1/4+2/k)g$ vertices
so that every remaining directed path has at most $k^{s_l}-1$
vertices. In particular, for every $r\ge2$ define
\begin{equation}\label{eq:theta-quarter}
 \theta_r=\min\left(\{1\}\cup
 \left\{\tfrac14+\tfrac2k:\ l\ge2,\ k^{s_l}
                \le\fl{\log_2 r}\right\}\right).
\end{equation}
The eligible vertices of a binary circuit admit a structural
cover retaining at most $\theta_r g$ of them. The rate satisfies
$\theta_r=1/4+o(1)$ as $r\to\infty$. Computing the cuts and
materializing the tables takes $\poly(G,r)2^{O(r)}$ time for
an original circuit of $G$ gates.
\end{theorem}

The key operation is to remove a group of vertices from the
graph while paying for only some of them as roots. Removed
vertices that are not roots can still occur on uncut paths.
We must control how long such paths become when the graph
operations are undone.

\paragraph{How to undo one reduction.}
In a current graph on $m$ vertices choose a set $F$ of paid
roots and a disjoint set $U$ to suppress. Work after deleting
$F$. Require a partition $U=U_0\cup U_1$ with no arc into
$U_0$ from outside $U_0$, and with each vertex of $U_1$
having at most one parent after discarding $U_0$.
Require that a directed path entirely in $U$ contains at most
$k-1$ vertices. Discard $U_0$. On each incoming arm of each
surviving vertex follow the unique parent through $U_1$ to
the first survivor, if any.
Add that parent arc, merging duplicates. Topological order
and the indegree bound are preserved.

Suppose further deletions among the survivors leave paths of
at most $p$ vertices in this reduced graph. A path avoiding
all paid roots in the old graph projects onto a path of at most
$p$ survivors since every consecutive pair of survivors on it
has a connecting arc. No path can enter $U_0$ after visiting
a survivor. There are at most $p+1$ runs in $U$,
including possible initial and final runs. The old path has at
most $p+(p+1)(k-1)=k(p+1)-1$ vertices. This includes paths
with no survivors. Only $F$ is charged in the old graph.

\begin{lemma}[One reduction]\label{lem:one-reduction}
For each nonempty current graph there are such $F,U$ with
\[
 |F|+|U|\ge\delta_l m,\qquad
 |F|\le(1/4+1/k)(|F|+|U|).
\]
\end{lemma}

\begin{proof}
Call a vertex with two distinct current parents a join.
Try the following sweep, considering vertices in topological
order. Delete a vertex if its deletion destroys at least four
current joins. The number destroyed is its own join indicator
plus its current join children. Deletion cannot increase a later
gain. Let $H$ be the vertices so deleted, $V'$ the joins left
at the end, and $u=m-|V'|$. We have $4|H|\le u$, since the
destroyed joins are disjoint and none belongs to $V'$.

\paragraph{When the sweep suffices.}
If $u\ge\delta_l m$, take all of $H$ as roots. In the graph
induced by the remaining nonjoins assign height zero to sources
and height one plus the parent's height otherwise. Add to the
roots a least frequent height residue modulo $k$ from this
subgraph. Suppress all its other vertices. They have indegree
at most one even counting parents in $V'$, and an uninterrupted
run has fewer than $k$ vertices. The cost is at most
$|H|+(u-|H|)/k\le(1/4+1/k)u$.

\paragraph{When the sweep is small.}
Suppose $u<\delta_l m$. We use the sweep only to count
neighborhoods and now operate on the original current graph
before the sweep. Each vertex in $V'$ has two original parents
and at most two children in $V'$. A selected root has no child
in $V'$. Any other vertex outside $V'$ has at most three children
in $V'$, since otherwise it would have been selected.
At most $3u$ arcs therefore enter $V'$ from outside and at most
$2u$ leave it by the indegree bound. The total deficit from two
children inside $V'$, summed on $V'$, is exactly the first
crossing count, by counting internal edges both ways.

Mark in $V'$ all endpoints of crossing arcs and all vertices
with deficient internal outdegree. There are at most $8u$ such
vertices. The undirected graph induced on $V'$ has maximum
degree four. Outside the distance-$a$ neighborhoods of its
marked vertices, every original radius-$a$ ball has all vertices
of indegree and outdegree two. Indeed, leaving $V'$ would first
require reaching a marked vertex. Call such a ball regular.
There are at least $m-C_lu>m/2$ regular centers in the current
graph. Distances here and below ignore edge direction.

\paragraph{Finding a set inside one regular ball.}
Start at its center. In an auxiliary undirected multigraph
connect the two parents of each child, labeling this edge by
the child. Distinct children with the same two parents give
parallel edges. Around the center every vertex has exactly two
incident edges in this multigraph. Follow an edge and then
always take the edge other than the one just used. Stop at
$l$ distinct vertices or when a cycle closes earlier. A first
repeat can only be the start, because each internal vertex
already used its two edges. This includes a cycle of length
two. One auxiliary step traverses two original edges.

Let $A$ be the visited vertices, $B$ the edge labels and
$Z=A\cup B$. For a path $|A|=l$ and $|B|=l-1$.
For an earlier cycle $|A|=|B|\le l$. The sets $A,B$ may
overlap. Define
\[
 H(Z)=\{v\in Z:\text{at least one parent of }v
                        \text{ is outside }Z\},\qquad h=|H(Z)|.
\]
Every vertex of $B$ has both parents in $Z$. Hence
$h\le|A\setminus B|\le l$ and $|Z|\ge |B|+h$.
In particular $|Z|\ge2h$, with the only possible deficit
being $|Z|=2h-1$ and $h=l$.

\paragraph{Closing the set.}
While $|Z|<4h$, apply either available rule and recompute $H(Z)$.
\begin{enumerate}
\item If a vertex of $Z$ has exactly one parent in $Z$, add
its other parent. The old vertex leaves $H(Z)$ and at most
the new vertex enters.
\item If an outside vertex has both parents in $Z$, add it.
It cannot enter $H(Z)$.
\end{enumerate}
Stop if neither rule applies. Thus $h$ never increases and
$|Z|$ increases by one per operation. All tests stay within
the regular ball. The initial vertices are within distance
$2l$ and there are at most $4l$ additions. Two further steps
suffice to inspect neighbors and their parents. At every stage
$h\ge1$, since a source in the nonempty induced DAG on $Z$
has two original parents. The initial size inequality, including
its exceptional case, persists.

\paragraph{Paying for the set.}
Take $F=H(Z)$ locally. Each vertex of $Z\setminus F$ has both
parents in $Z$. These vertices can be discarded as a closed
region after removing $F$, but some can still have two parents
inside that region. We specify the suppression order below.
If $|Z|\ge4h$, remove precisely $Z$ in this ball.
Otherwise closure stopped with neither rule applicable.
Then every member of $F$ has zero parents in $Z$ and every
other member of $Z$ has two. Exactly
\[
 2|Z|-2(|Z|-h)=2h
\]
arcs leave $Z$. They have distinct heads by the second rule.
Let $B^+$ be these $2h$ heads and remove $Z\cup B^+$.
Each member of $B^+$ has just one parent outside $Z$.
We remove at least $4h$ vertices except possibly $4l-1$
for $l$ roots. In that case
\[
 \frac{l}{4l-1}=\frac14+\frac1{16l-4}\le\frac14+\frac1k .
\]
There are at most $6l$ removed vertices per ball.

\paragraph{Combining the balls and projecting paths.}
Take a maximal collection of the above removed regions with
no overlap or edge between them, by scanning the regular centers.
Any omitted center has a path of length at most $2a+1$ to
a chosen center using only regular-degree vertices, via the
two balls and at most one joining edge. Thus a chosen center
accounts for at most $B_{2a+1}$ centers, even if there is a
high-degree vertex elsewhere. At least $m/(2B_{2a+1})$
regions are selected. The same cost ratio holds for their union.

Take $U_0$ to be the union of the sets $Z\setminus F$ and
$U_1$ the union of the additional boundary sets $B^+$.
By definition of $F=H(Z)$, every vertex in $Z\setminus F$ has both
parents in $Z$, so after deleting $F$ no arc enters $U_0$ from outside
$U_0$. Discard the closed initial region $U_0$ first in topological
order, deleting each current source without adding any arc.
Then suppress $B^+$ by the unique-parent rule. A run in the
union of all unpaid removed vertices has length at most $6l$,
as different regions are nonadjacent. A path that has already
visited a survivor can never enter a closed initial region.
Consequently every consecutive pair of survivors is still joined
by a projected arc. The same $k(p+1)-1$ bound follows.
\qed
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quarter}]
Apply the reduction at most $s_l$ times, stopping at the empty
graph. Retain the entire final residue. Its size is at most
$(1-\delta_l)^{s_l}g\le e^{-k}g\le g/k$.
The charged fractions apply to disjoint sets of removed
vertices. Adding the residue gives the displayed cost. Lifting
from path length zero yields the claimed path bound.

For the circuit delete forced output roots first. A retained
root sees at most $k^{s_l}-1$ consecutive unretained gates
below it, so binary expansion including the root uses at most
$2^{k^{s_l}}$ pins. Stop at every earlier retained root and
primary wire. The choice in~\eqref{eq:theta-quarter} makes this
at most $r$. Taking all gates is the fallback. For every fixed
$l$ the corresponding threshold is finite, proving the limit.
One can try $2\le l\le r$, saturating integer computations at
$\fl{\log_2 r}+1$. Every feasible round count is at most
$\log_2 r$. The reductions need only degree counts, graph
searches, bounded set additions and topological contractions.
The final materialization takes the claimed time.
\qed
\end{proof}

\subsection{Finite-Arity Covers}

Since the thresholds in Theorem~\ref{thm:quarter} are large, we also
provide deterministic covers that achieve concrete savings at small
arity $r$. Appendix~\ref{app:covers} develops intermediate
probabilistic covers reaching $0.318$, $0.308262$, and $0.299943$ with
faster decay in $r$, along with a sub-quarter join criterion and a
finite-round diagnostic.

\paragraph{Simultaneous ranking (Rank).}
Let $k=\fl{(r-2)/2}$. Maintain $2k+1$ candidate plans in which every
retained gate or input has load zero. Visiting eligible gates in
topological order, eliminate each gate in the $k$ plans of smallest
summed parental load (breaking ties by index) and set its load there to
one plus that sum, counting the internal nodes in its expanded formula.
By induction, the $j$-th smallest positive load at every gate is at
most $j$: increasing any zero parent vector to have positive entries
$1,\ldots,k$ leaves $c+1$ zero sums when the supports overlap in $c$
places, and for $j>c+1$ at least $2(j-1-c)$ further sums are at most
$j-1$ using small entries outside the overlap. Each retained root
therefore sees at most $2k+2$ leaf occurrences, and averaging yields a
plan retaining at most $(k+1)g/(2k+1)$ eligible gates.

\paragraph{Feedback vertex sets with level bands.}
A second finite-arity control adapts the feedback vertex set method of
Charbit et al.~\cite{ccmn}. The underlying undirected graph is
2-degenerate and admits a feedback vertex set of size $f\le 2g/5$ in
polynomial time~\cite{fvs}. Root the remaining forest and process it in
postorder: whenever a residual subtree reaches size $u=\fl{r/2}$,
retain its root and return size zero upwards. Each charge consumes at
least $u$ disjoint vertices, while remaining components have size below
$u$ so both inputs together need at most $2u$ pins. Including the
feedback set retains at most $f+(g-f)/u\le (2/5+3/(5u))g$ vertices---at
most $17g/35$ when $r=14$.

For Band, shift bands of $b_0=\fl{\log_2 r}$ consecutive longest-path
levels through all offsets and retain a gate whenever any user crosses
a band boundary. A gate with maximum level gap $s_v$ to its users
survives $\min(s_v,b_0)$ offsets, and each expansion spans at most
$b_0$ levels and $2^{b_0}$ pins. Some shift therefore retains at most
$\sum_v\min(s_v,b_0)/b_0$ eligible gates---at most $g/b_0$ when all edges
join consecutive levels.

\paragraph{Placement with release-length scoring.}
After selecting eligible roots, retain all forced output roots and add
distinct final copies for output aliases, passthroughs, or unequal
levels when needed (at most $\mo$ gates and one level). Then
$B=G+\mo$ bounds the gate count and $\dd\le D+1$. Number the resulting
gates by layer with widths $K_d$ summing to $K$, assuming $\mo\ge1$.
At common precision chosen for the worst budgets, the compiler may
minimize the variable part of the release length,
\begin{equation}\label{eq:score}
 N(2r-1)L\dd+\sum_d\ceil{K_d/b},
\end{equation}
over any additional valid covers within these budgets while inheriting
the worst-case guarantee from the original candidate.

\subsection{Structural Lower Bound}

\begin{theorem}\label{thm:hard}
There exist polynomial-size circuit families satisfying the width
condition of Theorem~\ref{thm:main} for which every structural cover
with $r\le\fl{\log_2\lambda}$ requires at least $(1/16-o(1))G$ roots.
\end{theorem}
\begin{proof}
We quantify the depth-robustness obstruction of~\cite[Theorem 4]{ccmn},
building on classical depth-robust graph
constructions~\cite{val77,egs75,abp17}.
Throughout this proof logarithms are natural unless marked otherwise.

\paragraph{Random graph construction.}
At each position $j=1,\ldots,m$, draw four parents independently where
earlier index $i<j$ has mass $1/((j-i)H_m)$ with
$H_m=\sum_{k=1}^m 1/k$, assigning unused mass to a dummy of height
zero. Put $d=3/16$. We show that some graph retains a path of
$T=\ceil{(\log m)^4}$ vertices after any $\fl{dm}$ deletions.

Fix a deletion set $S$ of size $\fl{dm}$. Deleted positions have height
zero, and a survivor's height is one plus the maximum parent height.
Let $x_j$ be the mass at heights strictly smaller than $j$'s own
height, including the dummy when appropriate. Generate the draws at $j$
via independent uniforms ordered by increasing past height (ties by
index); conditional on the past this matches the prescribed law. On
survivors, $x_j$ dominates the maximum $Z_j$ of four independent
uniforms, with density $4z^3$, and the $Z_j$ are independent for fixed
$S$.

\paragraph{Constraint on short height sequences.}
If every height is below $T$, then
\begin{equation}\label{eq:harmonic}
 \sum_{j\notin S}x_j\le \left((1-d^2)/2+o(1)\right)m .
\end{equation}
Indeed, the dummy contributes $m/H_m$, and real ordered pairs have
total unnormalized weight at most $mH_m$. Ties among deleted positions
alone weigh at least $(d^2-o(1))mH_m$: writing $s_1<\cdots<s_l$ for
$S$, for each $k<l$ the gaps $s_{i+k}-s_i$ sum to at most $km$, so
their reciprocal sum is at least $(l-k)^2/(km)$ by Cauchy--Schwarz;
summing over $k$ yields the bound.

The unnormalized weight difference between increasing and decreasing
pairs is $O(m\log T)$. Split heights by successive bits from the most
significant: each unequal pair first separates at a unique split into
sets $L,R$ of lower and higher heights. The signed sum for that split
satisfies
\[
 \left|\sum_{i\in L,j\in R}\frac1{j-i}\right|
 \le \pi\sqrt{|L||R|}.
\]
To see this, note that $\mathrm{i}(\pi-x)$ on $[0,2\pi]$ has nonzero
Fourier coefficients $1/k$ at frequency $k$; integrating against the
two exponential sums of $L$ and $R$ (one conjugated) and applying
Cauchy--Schwarz and orthogonality gives the bound. At each bit the
disjoint splits cost at most $\pi m/2$. Since $\log T=o(H_m)$, taking
half the untied weight plus half the signed difference proves
\eqref{eq:harmonic}.

\paragraph{Uniformity over deletions.}
Set $t=21/4$, $M(t)=\int_0^1 4z^3e^{-tz}\,dz$, and
$H(d)=-d\log d-(1-d)\log(1-d)$. By the exponential Markov inequality
and a union bound over deletion sets, the failure probability is at
most
\[
 \exp\left(m\left[H(d)+t(1-d^2)/2+(1-d)\log M(t)+o(1)\right]\right).
\]
Using $M(t)=24t^{-4}(1-e^{-t}\sum_{j=0}^3 t^j/j!)$, the bracketed
constant is below $-0.0059$ before the $o(1)$ term. The coupling need
only hold separately for each fixed $S$.

\paragraph{From paths to distinct pins.}
Implement each four-parent vertex by three binary gates feeding
outgoing wires from the last; any deleted gate charges its original
vertex, and surviving paths lift without shortening, so hitting every
$T$-vertex path needs more than $\fl{dm}$ gates. Peel sinks
simultaneously, stopping just before a round with at most $6m/T$ sinks
among the first $\ceil{T/2}$ rounds; each original path loses only a
suffix of fewer than $T/2$ vertices.

Mark each remaining gate independently with probability $1/\log m$.
After each marked gate, insert a binary gate combining its value with a
distinct fresh primary input, route all users through this export, and
join sink exports by a binary tree. We claim that $o(m)$ marks force
every cover to pay $\fl{dm}$ roots for $r=O(\log m)$.

From any start in the peeled graph, explore predecessors in fixed queue
order, visiting each vertex once, either accepting it and enqueuing its
parents or skipping it permanently, stopping after $w=\fl{T/2}$
acceptances. At most $\binom{w+r}{r}$ decision strings end in the
$w$-th acceptance with at most $r$ skips, each fixing $w$ distinct
vertices. The probability of at most $r$ marks is
$\exp(-\Omega(w/\log m))$ by a binomial tail bound, whereas the union
over all strings and starts costs $\exp(O(\log m\log\log m))$. With
high probability every such search meets more than $r$ marks and there
are $o(m)$ marks in total.

Project each retained gate to its original binary vertex, ignoring the
final tree. If a $w$-vertex path escapes this projection, follow its
last export to the first retained descendant (which exists by
liveness); its cut must expand that export. Searching backwards from
the path end and skipping a vertex precisely when its base or export
lies on this cut charges each skip to a distinct pin. The escaping path
ensures at least $w$ acceptances, and every accepted marked vertex
exposes its fresh pin, contradicting the mark count even for cuts
bypassing other retained roots. The projection thus hits all $w$-vertex
paths and hence all pre-peeling $T$-vertex paths. Since there are at
most $3m+o(m)$ gates, the ratio is at least $(1/16-o(1))$.

Finally, take $m$ parallel lanes with separate outputs, sharing marker
positions across lanes and using two lane-specific inputs for missing
slots. For fixed $n$, $G=\Theta(m^2)$ and $D+M=O(m)$. Choosing $m$ to
be a sufficiently large fixed power of $\lambda$ relative to the degree
of $P$ (subject to the generator stretch assumption) yields
$r=O(\log m)$ as required.
\qed
\end{proof}

This lower bound applies to any release format charging at least one
bit per retained root; semantic circuit rewrites or different message
formats may evade it.

\section{Algebraic Primitives}\label{sec:algebra}

\paragraph{Parameters and assumptions.}
All logarithms are binary. Let $N=\Theta(\lambda)$ be a power of two,
$\R=\Z[X]/(X^N+1)$ and $\R_m=\R/m\R$. Write $[x]_m$ for
coefficientwise canonical representatives and measure the norm of
errors by the largest absolute centered coefficient.
In $\R$, $\norm{xy}\le N\norm{x}\norm{y}$.
Choose powers of two $p=2^b$, $\Delta=2^t$, $q=p\Delta=2^Q=U^L$,
where $b,t$ are multiples of $\log U$. Set
$\g=(1,U,\ldots,U^{L-1})^\top$.
The vector $\dig(x)$ of base-$U$ digits satisfies
$\dig(x)^\top\g=x$. For a column $a$, write $\mathcal D(a)$ for
the matrix with rows $\dig(a_j)^\top$, so $\mathcal D(a)\g=a$.

We assume decisional Ring-LWE~\cite{regev,lpr10} over $\R_q$ for polynomially many
samples $(a,sa+e)$ with independent uniform $a$, a common small
secret $s$, and independent errors. The efficiently sampled secret
and error distributions have coefficient bounds $B_s,B_e$ polynomial
in $\lambda$, with $p>2B_s$ and $q>2B_e+1$. We require hardness for
the actual growing moduli in Section~\ref{sec:params}. We also
assume a pseudorandom bit generator in $\mathsf{NC}^0$~\cite{aik04}
with seed length $\lambda$ and polynomial stretch sufficient for all
wire addresses. Any one output
bit is given by a publicly indexed constant-depth, bounded fan-in
Boolean circuit on seed bits. Its description is computable in time
polynomial in $\lambda$ and the address length. These assumptions
are used for confidentiality. A bounded sampler with a negligible
tail can instead be truncated with its total tail probability added
to the distinguishing bound.

\paragraph{Two local computations.}
Write $\Ga$ for the aggregate garbler algorithm and $\Ev$ for the
evaluator algorithm. Both retain local states. The notation for an
exact pair is $\ell-k=sx$ in $\R_p$, where $k$ is an independent
uniform offset and $\Ev$ knows $x$. To use such a pair in $\R_q$,
lift both canonical representatives. An exact lift succeeds when
$[\ell]_p-[k]_p=sx$ over $\R$. A noisy pair under $s$ satisfies
\[
 E-G=sx\g+\eta\quad\text{in }\R_q^L .
\]
Here $G$ in a pair denotes a local vector, distinguished by context
from the original gate count. All maps below act coordinatewise
on lists of such pairs. We spell out the operations to identify
which coefficients can occur in the garblers' computation.

\paragraph{Switch and product~\cite[Sec.~4]{lll}.}
To switch a noisy pair from $s$ to $s'$, sample uniform
$a\in\R_q^L$ and publish $a,c=sa+e-s'\g$. The new pair is
$\mathcal D(a)G,\ \mathcal D(a)E-xc$. For input error bound $E_0$
and $\norm{x}\le Z$, its error is bounded by $NLU E_0+NZB_e$.
All switches from the same source are randomized together using
one Ring-LWE instance, when the targets are known.

For two lifted pairs $(k,\ell)$ and $(h,m)$ encoding $x,y$ under
independent keys $s,s'$, use the public vectors
\[
 a\gets\R_q^L,\qquad c_0=sa+e_0,\qquad c_1=s'a+e_1,\qquad
 c_2=s'c_0+e_2-w\g
\]
with uniform $a$ and fresh errors, for target key $w$. Set
\begin{equation}\label{eq:tensor}
 G=-kh\,a,\qquad E=xm c_0+y\ell c_1-xy c_2-\ell m a .
\end{equation}
Here $c_0$ occurs both directly and inside $c_2$. Its error
coefficient is $x(m-s'y)=xh$. Expanding gives
\[
 E-G=wxy\g+xh e_0+y\ell e_1-xy e_2 .
\]
For $\norm{x},\norm{y}\le T$ the error bound is
$N^2 B_e T(2p+T)$. The same public vectors serve all $L^2$
coordinate pairs of two digest vectors. Only the $L^2$ products
$kh$ require secret preparation. To randomize the public data,
first replace $c_0$ under $s$, sampling $s'$ to compute $c_1,c_2$.
Then $(a,c_0)$ are independent uniform bases for the joint
replacement of $c_1,c_2$ under $s'$. The target $w$ is known in
both reductions.

\paragraph{Ciphertext selection.}
Use secret-key Ring-GSW in the approximate linear decryption form
of Li et al.~\cite[Definition 4.7, Lemma 4.8 and Appendix A]{lll},
based on~\cite{gsw}. At Boolean depth $d_{\he}$, including a
terminal multiplication of a bit by a fresh encrypted small ring
element, its decryption coefficients $a,b'$ satisfy
\[
 sa+b'=\mu\g+e,\qquad \norm{e}\le
 E_{\he}=B_e(1+2NLU)^{d_{\he}} .
\]
These coefficients are public functions of the ciphertext. For a
noisy pair for a bit $x$ under $s$, output $\mathcal D(a)G$ and
$\mathcal D(a)E+xb'$. Their difference is
$x\mu\g+\mathcal D(a)\eta+xe$. This step removes the selector key
from the resulting message. The secret-key encryption of a polynomial
list of messages is semantically secure under the stated Ring-LWE
assumption.

\subsection{Unary Coordinate Reader}\label{sec:unary}

Let $m=WL$ and take independent uniform bases $a_i\in\R_q$,
$0\le i<m$. Put $b_i=\dig(a_i)$ and $H_0(x)=\sum_i b_i x_i$.
One common list of bases suffices, taking prefixes for smaller widths.
For every address $j$ choose an independent uniform $L$-by-$L$
matrix $A_j$ over $\R_q$, a fresh small matrix $F_j$, and independent
small columns $e_{ji}$. For the step from $s$ to $t'$ publish
\begin{equation}\label{eq:reader}
 A_j,\qquad C_{ji}=(sA_j+F_j)b_i+e_{ji}-\ind{i=j}t'\g .
\end{equation}
The same $F_j$ occurs in all columns for address $j$.
Let $\mathcal A_j$ be the $L$-by-$L^2$ matrix formed by replacing
each entry of $A_j$ by its transposed digit vector.
Given the concatenated noisy pairs for $H_0(x)$, compute
\begin{equation}\label{eq:extract}
 G'=\mathcal A_jG,\qquad E'=\mathcal A_j E-\sum_i C_{ji}x_i .
\end{equation}

\begin{lemma}[Unary reader]\label{lem:reader}
If the input error is bounded by $E_0$ and $\norm{x}\le Z$, the
output encodes $x_j$ with error at most
\[
 \beta E_0+NmZB_0,\qquad
 \beta=NL^2U,\quad B_0=(NLU+1)B_e .
\]
For an independent source key occurring only in this block and a
known target, the joint block is computationally indistinguishable
from uniform matrices and independent uniform correction columns,
even with the public bases. The same statements apply with $x$
replaced by $zx$ for a known ring weight $z$, using the norm of $zx$.
\end{lemma}
\begin{proof}
Substitution in \eqref{eq:extract} leaves error
$\mathcal A_j\eta-F_jH_0(x)-\sum_i e_{ji}x_i$.
The coefficient bound follows by expanding $F_jb_i+e_{ji}$.
For security, use $mL^2$ samples with one source to replace all
$sA_j+F_j$ by independent uniform matrices. For each of their $mL$
rows in turn use the row argument of~\cite[Lemma 4.14]{lll}.
Given Ring-LWE samples $(a_i,w_i)$ set $b_i=\dig(a_i)$ and use
$w_i+v^\top b_i$ in the row, for uniform $v\in\R_q^L$. A real
challenge has row vector $v+\xi\g$ for challenge secret $\xi$,
which is uniform. A random challenge gives independent uniform
entries. Remaining bases can be sampled independently and every
other row generated according to the current hybrid. Subtract the
known target term throughout. The row vector itself is never published.
\qed
\end{proof}

\paragraph{Trees and cost.}
Pad a vector to $LW^\gamma$ coordinates. Repeatedly hash blocks
of $WL$ entries into $L$ entries, obtaining a root $H(x)$ after
$\gamma$ levels. For a read, use one independent step per level,
from root to leaves. At a nonterminal level extract the $L$ entries
of the chosen child with the same step data. The last step selects
one coordinate. Branch indices are public. The bound on the norm of
any parent digest is $\rho=NmU$ times the largest child bound.
For an initial preimage bound $Z$, the successive preimage bounds
are $\rho^{\gamma-1}Z,\ldots,Z$. The same data work for every path
at that level. A unary step stores $(W+W^2)L^3$ ring elements.
By comparison the two-coordinate layout in~\cite[Construction 4.12]{lll}
stores $(W^2+W^4)L^5$ for two equal widths. Two unary steps introduce
an extra error multiplication and require a connecting key.

\section{Distributed Garbling Protocol}\label{sec:protocol}

We give the protocol first with two bounded-purpose functionalities.
Section~\ref{sec:backend} implements both. A helpful convention is
to describe the aggregate local computation before describing its
additive sharing. All tables and seeds are freshly sampled for one
execution. The primary construction uses the full precision of
\eqref{eq:reader}.

\subsection{Masked Wires}

Reserve a coordinate for the public bit $1$, then $\mi$ for inputs
and $B$ for computed wires. A seed $z$ determines a mask bit $r_i$
for every actual wire $i$ other than the constant. Its masked bit is
$\hat x_i=x_i\xor r_i$. At layer $d$ the vector $P$ contains the
constant and all masked bits at earlier levels. Future slots and
padding are zero. Write $H_w$ for the wire tree and $H_f$ for the
tree compressing $L^2$ tensor coordinates. Their capacities satisfy
\[
 LW_w^{\gamma_w}\ge 1+\mi+B,\qquad
 LW_f^{\gamma_f}\ge L^2 .
\]
The evaluator can maintain these trees over known masked bits. The
garblers need no clear preimages.

Choose independent small wire keys $s_0,\ldots,s_{\dd}$.
At level $d$ switch the incoming wire digest under $s_{d-1}$ to
$r+1$ keys, namely $s_d$ and $r$ fresh leaf keys. The switch to
$s_d$ carries the existing digest forward. Fix a binary tree on the
$r$ ordered input positions, splitting a size-$j$ subtree into
$\ceil{j/2}$ and $\fl{j/2}$ leaves. Give each internal node a distinct
fresh small target key. Its two children supply the source keys
in \eqref{eq:tensor}. The root key starts the reading chain. Its
last key $e_d$ is an independent small secret used for HE.
All connecting keys are fresh. No two children share a key even when
their clear digests agree. Publish the switches, products, readers
and independent encryptions of the bits of $z$ and of $s_d$ under
$e_d$. These publications and the hash bases constitute $\pp$,
together with a uniform constant label $\ell_{\rm one}\in\R_p$.

\paragraph{Refresh slots.}
Every switched digest and every non-root internal digest has $L$
exact-label slots. Thus each layer has $(2r-1)L$ slots.
Choose their offsets independently uniformly in $\R_p$ before
computing any gate. For a noisy pair encoding $x$ under $s$,
contract by $\dig(\Delta)^\top$ to obtain scalars $X_G,X_E$ in
$\R_q$ with $X_E-X_G=\Delta sx+\nu$. For a fresh offset $k$ we want
the evaluator's exact label to be $\ell=k+sx\bmod p$. With a
uniform shift $\alpha\in\R_q$ shared across slots define
\[
 R_\alpha(X)=\fl{[X+\alpha]_q/\Delta}.
\]
The aggregate correction would be $R_\alpha(X_G)-k\bmod p$.
Subtracting it from $R_\alpha(X_E)$ yields the desired label except
at a rounding boundary. We will implement all corrections by a
single release in Section~\ref{sec:release}.

\paragraph{Initial state and carry.}
For input $i$, take independent uniform $k_i\in\R_p$ and give the
evaluator $(\hat x_i,k_i+s_0\hat x_i\bmod p)$. The constant offset
is $\ell_{\rm one}-s_0\bmod p$. Lift the initial offsets and labels,
place them in their wire slots with zeros elsewhere, apply $H_w$
linearly to both vectors and multiply each digest coordinate by
$\g$. On exact lifting, the difference encodes $H_w(P)$ under
$s_0$. After the switches at layer $d$, the freshly lifted carry
under $s_d$ similarly encodes $H_w(P)$. To incorporate the new
layer, apply $H_w$ separately at each gadget coordinate to the noisy
authenticated wire pairs in their new positions, with zeros
elsewhere, and add the result to the carry. Linearity and disjoint
positions give the next incoming digest. Resetting the carry at each
layer prevents a multiplicative error recurrence across circuit depth.

\subsection{Public LUT Evaluation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\scriptsize,
  box/.style={draw, rounded corners=2pt, align=center, text width=3.15cm,
              inner sep=4pt, fill=white, line width=0.5pt},
  grp/.style={draw, dashed, rounded corners=3pt, inner sep=5pt, color=black!50},
  arr/.style={-{Stealth[length=4pt]}, line width=0.55pt},
  lbl/.style={font=\tiny, text=black!75}
]
  \node[box] (in) at (0, 0) {Incoming digest\\$H_w(P)$ under $s_{d-1}$};
  \node[box] (sw) at (4.15, 0) {$r+1$ switches\\$s_{d-1}\!\to\! s_d,\{\text{leaf}\}$};
  \node[box] (tree) at (8.3, 0) {Balanced product tree\\$(r{-}1)L^2$ offset products};

  \node[box] (carry) at (0, -2.15) {Linear append $H_w$\\carry under $s_d \to d{+}1$};
  \node[box] (sel) at (4.15, -2.15) {Ring-GSW selection\\$I_a(x)\!\mapsto\! \hat y,\, s_d\hat y$};
  \node[box] (read) at (8.3, -2.15) {Unary reader chain\\$S$ steps, root $\to e_d$};

  \node[box] (pack) at (4.15, -3.7) {$b$-bit direct release\\$(b{+}\ell)\ceil{K_d/b}$ bits};

  \draw[arr] (in) -- (sw);
  \draw[arr] (sw) -- (tree);
  \draw[arr] (tree) -- (read);
  \draw[arr] (read) -- (sel);
  \draw[arr] (sel) -- node[lbl, above, pos=0.62] {$s_d\hat y$} (carry);
  \draw[arr] (sel) -- node[lbl, right, pos=0.65] {$\hat y$} (pack);
  \draw[arr] (sw.south) -- (4.15, -1.08)
    -- node[lbl, above, pos=0.5] {carry under $s_d$} (0, -1.08)
    -- (carry.north);

  \begin{pgfonlayer}{background}
    \node[grp, fit=(sw)(tree),
      label={[lbl]above:Per-layer preparation (shared across LUTs)}] {};
    \node[grp, fit=(sel)(read),
      label={[lbl, anchor=north east]south east:Per-gate local traversal}] {};
  \end{pgfonlayer}
\end{tikzpicture}
\caption{Data flow at compiled layer $d$. Secret offset products are
prepared once per layer in the balanced product tree, while each LUT
reads its monomials via depth-first unary readers and packs $b$ masked
output bits per scalar correction.}\label{fig:layer-flow}
\end{figure}

Figure~\ref{fig:layer-flow} summarizes the data flow at layer $d$.
Each leaf represents $h_v=H_w(P)$. At a node $v$ with children
$l,u$, form the $L^2$ coordinate pairs for $P_v=h_l\otimes h_u$
using \eqref{eq:tensor}. Unless $v$ is the root, apply $H_f$
linearly to these $L^2$ pairs at each gadget coordinate. Refresh the
result to an exact pair for $h_v=H_f(P_v)$. At the root retain
the uncompressed tensor. Intermediate values are the same for
all gates of this layer, so every refresh is paid for just once.

\begin{lemma}[Weighted traversal]\label{lem:traverse}
For each choice of one wire per leaf, the root tensor suffices to
encode the product of the selected masked bits under $e_d$. The
chain needs
\[
 S=r\gamma_w+(r-2)\gamma_f
\]
distinct unary steps per circuit layer. The garbler's traversal
depends only on public addresses and the $A_j$ matrices of the steps.
\end{lemma}
\begin{proof}
At a non-root node, suppose the input encodes $z' h_v$ for a ring
element $z'$ known to the evaluator. At a leaf read the requested
wire with preimage $z'P$. Otherwise extract \emph{all} coordinates
of $z'P_v$ with the same fold reader, using $z'P_v$ as preimage.
At the root start here with weight one and the original tensor.
For each row $i$ the input now encodes $z'h_l[i]h_u$.
Recurse on $u$ with weight $z'h_l[i]$ using the same right-hand
chain for all rows. If $x_u$ denotes the product of the selected
bits in that subtree, stacking the results gives an encoding of
$z'x_u h_l$. Recurse on $l$ with weight $z'x_u$. This proves
the induction. The depth-first order visits one wire tree per leaf
and one fold tree per non-root internal node. All rows at the same
visit have identical source and target keys. Equation~\eqref{eq:extract}
shows that the garbler never uses a weight, even if it is zero.
\qed
\end{proof}

\begin{example}
For four inputs use $(1,2)$ and $(3,4)$ as the two children
of the root. Put $H=(NW_wLU)^{\gamma_w}$,
$H'=(NW_fLU)^{\gamma_f}$, $V=NH^2$, $T=H'V$.
The traversal and its entrance preimage bounds are
\[
\begin{array}{c|cccccc}
 &\text{right fold}&4&3&\text{left fold}&2&1\\ \hline
 Z&NTV&NTH&T&V&H&1 .
\end{array}
\]
In particular the right child's last wire still carries the left
digest coordinate. The largest refreshed digest represents two leaves.
Left-associated multiplication would refresh a three-leaf digest
using the same $3L^2$ prepared products per layer.
\end{example}

\paragraph{Selection and packing.}
Use a constant-one address in every unselected position to obtain
each monomial. For a gate's vector $x$ of masked input bits, expand
\[
 I_a(x)=\prod_{j:a_j=1}x_j\prod_{j:a_j=0}(1-x_j),
 \qquad a\in\bits^r ,
\]
as signed sums of the encodings. Pad lower arities with constant
positions ignored by the public LUT $f$. Using HE and the indexed
generator, publicly evaluate ciphertexts for
\[
 t_a=f(a\xor r_{\inp})\xor r_{\out},\qquad s_dt_a .
\]
Here the masks refer to the actual input addresses and output of
this gate. A tree of $r$ multiplexers in depth, with a final XOR
and the terminal product, has NAND depth at most
$d_{\he}=d_{\prg}+2r+6$, where $d_{\prg}$ bounds the mask computation.
Use ciphertext selection for each $I_a$ and sum over $a$.
Exactly one selector is one. The two output pairs encode
$\hat y\g$ and $s_d\hat y\g$, respectively, up to noise.

Use the authenticated pair in the carry. At final output positions
contract it at $\Delta$ and refresh with independent output offsets
$k_i^{\out}$. In each layer pack groups of at most $b$ ordinary bits
by contracting position $j$ against $\dig(\Delta 2^j)$ and summing,
for $0\le j<b$. Keep only the constant coefficient. The target
integer is $\sum_j 2^j\hat y_j\in[0,p)$, with zero offset.
Reading its binary digits gives the masked wires used at the next
layer. There are
\begin{equation}\label{eq:R}
 R=N\big((2r-1)\dd L+\mo\big)+
                 \sum_{d=1}^{\dd}\ceil{K_d/b}
\end{equation}
scalar corrections. The first term counts all ring coefficients
of exact labels. Only the second term scales with the number of LUTs.

\subsection{Direct Release}\label{sec:release}

The preparation $\prep$ accepts all client bits, fixes the masked
input labels and samples the above data. It never evaluates a LUT.
The vector $u$ over $\R_q$ consists of the initial lifted offset
digest, the lifted offsets of the carried digests, and, for each
internal node, all $L^2$ products of lifted child offsets.
The vector $v$ over $\R_p$ contains all refresh offsets and output
offsets, with public zeros for the packs. Products and lifts are
performed \emph{before} sharing. In particular, lifting the shares
separately would give a different distribution.

For fixed $\pp$, all pre-rounding garbler scalars are
$X_G=\lin_{\pp}(u)$. Indeed the only nonlinear term in the garbler
side of \eqref{eq:tensor} uses a prepared product. Switches, digit
matrices of public coefficients, contractions, projections and
additions are additive maps. Fresh offsets, rather than results of
earlier corrections, determine the next prepared terms.
The computation of $X_G$ has no evaluator feedback.

Give each garbler fresh additive shares $u_h,v_h,\alpha_h$ over the
respective rings, with each field shared independently even for
correlated secrets. All shares of fixed zeros may be zero. Give
$\pp$ to the garblers and evaluator, the input labels to the evaluator
and only the mask of output $i$ to its owner. Retain $s_{\dd}$ and
$k_i^{\out}$ for one private validity check per output. The retained
state is implemented by protected shares in Section~\ref{sec:backend}.
No client receives the authentication key.

Choose an integer $\ell$ with $0<\ell<t$. Put
$g_0=2^\ell$ and $\sigma=\Delta/g_0$. At every scalar position
use the matching coefficient of $\alpha_h$ (the constant one for
packs) and write $Y_h=\lin_{\pp}(u_h)+\alpha_h\bmod q$.
Each garbler sends $\alpha_h$ once and the following word for every
position, in one message to the evaluator. The second expression
gives the evaluator's reconstruction.
\begin{equation}\label{eq:packet}
 m_h=\fl{[Y_h]_q/\sigma}-g_0v_h\bmod pg_0,\qquad
 C_{\rm core}=\fl{[\sum_h m_h]_{pg_0}/g_0}.
\end{equation}
The evaluator recovers $\alpha$ by addition. It subtracts the
corresponding $C_{\rm core}$ from $R_\alpha(X_E)$ modulo $p$
at each refresh or pack. This costs each sender
$NQ+(b+\ell)R$ bits before the auxiliary traffic.

The evaluator sends each owner a candidate bit and label. The
functionality $\auth$ takes one candidate per position from its
owner, checks canonical encoding and
\begin{equation}\label{eq:auth}
  l'=s_{\dd}z'+k_i^{\out}\pmod p,\qquad z'\in\bits,
\end{equation}
and returns only the verdict to the owner. An honest owner releases
$z'\xor r_i$ on success. Missing or malformed messages cause
rejection. There are no retries. The calls for different positions
can run in parallel. We allow delivery of some verdicts before a
different position is submitted, as justified below.

\section{Security Analysis}\label{sec:security}

We analyze an execution on \emph{prescribed} labels. It uses the true
masked wires and at every exact slot inserts the intended label,
whether or not an actual rounding would succeed. Let $\delta_{\rm lift}$
bound the probability of any incorrect lift. For a scalar slot let
$x$ be its intended increment, so its target is $l^*=v+x\bmod p$.
For a pack $x$ is the packed integer. With correct lifts,
\begin{equation}\label{eq:coupling}
 Y_E-Y_G=\Delta x+\nu\bmod q,\qquad
 Y_P=X_P+\alpha,\quad P\in\{\Ga,\Ev\}.
\end{equation}
Here $X_P$ denotes a scalar in the corresponding local computation.
Let $\Gamma$ upper bound the sum of $|\nu|$ over the $R$ positions.
The next section derives these bounds without conditioning on any
successful rounding.

\begin{lemma}[Recovery and one-sender simulation]\label{lem:packet}
With honest messages all outputs are correct except with probability
at most $\delta_{\rm lift}+\Gamma/\Delta+Rn/g_0$.
For one honest garbler $H$, suppose the simulator has the other
garblers' prescribed shares, $\alpha$, the prescribed evaluator
states and target labels. Write $Y_{\cs},v_{\cs}$ for the sums of
the corresponding prescribed values outside $H$. It can send
$\alpha_H=\alpha-\sum_{h\ne H}\alpha_h$ and
\begin{equation}\label{eq:simulate}
 \widetilde m_H=
 \fl{\frac{[Y_E-Y_{\cs}]_q}{\sigma}}
          -g_0(l^*-v_{\cs})\pmod{pg_0}.
\end{equation}
The joint statistical cost of replacing the honest sends, retaining
the real output check state, is at most
$\delta_{\rm lift}+\Gamma/\sigma$.
\end{lemma}
\begin{proof}
Write $r_h=[Y_h]_q\bmod\sigma$. Summation of \eqref{eq:packet}
recovers $\fl{[Y_G-\sum_h r_h]_q/\Delta}-v$ modulo $p$.
The total loss is less than $n\sigma$. A discrepancy with ordinary
rounding requires $[Y_G]_q\bmod\Delta<n\sigma$.
For fixed non-shift coins each relevant coefficient is uniform
modulo $\Delta$. The failure cost is thus at most $Rn/g_0$.
Ordinary rounding in \eqref{eq:coupling} fails only at a boundary
of width at most $|\nu|$ per position. Induction in evaluator order
gives honest recovery.

For the second assertion fix the non-shift coins and the prescribed
shift shares outside $H$. The aggregate shift is still uniform.
We have $Y_E-Y_{\cs}=Y_H+\Delta x+\nu\bmod q$. Translation by
$\Delta x$ in the floor contributes $g_0x$, which cancels against
the label term. Hence the difference from the real word is
\[
 \fl{(([Y_H]_q\bmod\sigma)+\nu)/\sigma}\pmod{pg_0}.
\]
The probability of a difference is at most
$\min(1,|\nu|/\sigma)$. A union bound proves the assertion. All
prescribed pre-shift states and error bounds were fixed independently
of the shift. This proof works even when the same shift coefficient
occurs at every pack. It takes no conditional distribution given
successful lifting, adversarial delivery, or successful recovery.
\qed
\end{proof}

\subsection{Transcript Simulation}

We first isolate the garbling-level statement for the full reader.
A central release consists of $\pp$, the input labels, the shift
and the corrections $R_\alpha(X_G)-v$ at their natural precision
in $\R_p$. Its evaluator subtracts these corrections as in
Section~\ref{sec:release}. Only a single input labeling is used.

\begin{corollary}[From a central release to sender messages]\label{cor:transcript}
Given a central release and the private fields disclosed at the
corrupted client ports, one can sample the joint view of the
evaluator and any proper subset of garblers up to their direct
transmissions, at statistical distance at most
$\delta_{\rm lift}+\Gamma/\Delta+\Gamma/\sigma$.
This statement includes the corrupted garblers' preparation shares
and allows arbitrary replacement of their own transmissions.
\end{corollary}
\begin{proof}
Fix one honest garbler $H$. Sample all other nonconstant preparation
shares and shift shares independently uniformly, and complete
$\alpha_H$ by subtraction. Run the public evaluator on the central
corrections, saving its pre-rounding states and all recovered
labels and packs. Use these values in \eqref{eq:simulate}. Generate
the remaining honest transmissions from their sampled shares.
An incorrect lift or a central rounding failure can spoil the saved
states, at cost at most $\delta_{\rm lift}+\Gamma/\Delta$.
Outside these events the saved states are the prescribed states.
Take the union with the honest sender's boundary events from
Lemma~\ref{lem:packet}. The sampled shares are independent of the
central release even given the underlying prepared values. Dropping
the extra honest states and applying any corrupted transmission
strategy finishes the proof.
\qed
\end{proof}

The application proof below additionally treats candidate outputs
and private checks.

\subsection{Prescribed-State Simulation}

Temporarily give the evaluator and all garbler roles except $H$ to
the adversary. Client roles remain exactly as corrupted in the target
experiment. In the ideal auxiliary calls a role's private outputs
are visible only to that role. To handle arbitrary corruption patterns
we will run the extra roles internally.

Sample all garbler shares outside $H$ uniformly and independently
for nonconstant fields. Given any hidden aggregate, this is their
exact conditional distribution. For the moment retain the real wire
masks and output check state. Replace the honest messages by
\eqref{eq:simulate}. Every input or refreshed evaluator label is
uniform conditional on the keys and plaintexts, by translation of
a separate offset. We may equivalently choose these labels first
and set the hidden offsets by subtraction. The constant label is
already public and uniform. For output $i$ choose $l_i^*$ uniformly
and write $k_i^{\out}=l_i^*-s_{\dd}\hat z_i^*$ using its intended
masked output bit $\hat z_i^*$.

The resulting computation uses only the published data, the
prescribed wires and labels, the aggregate shift and the sampled
shares to compute the honest sends. In particular, it does not need
the hidden offsets or tensor products. One runs all evaluator-side
maps, recording their pre-rounding states and using prescribed
values in place of recovered values, including at intermediate
product nodes. This is well defined even for synthetic public data.
The adversary's actual messages never enter this computation.
The replacement costs the second bound of Lemma~\ref{lem:packet}.
One can couple complete latent outputs first and subsequently
suppress undelivered fields. Thus selective abort after seeing
corrupted outputs does not bias a boundary estimate.

\begin{lemma}[Erasing the source keys]\label{lem:erase}
In this experiment, the joint public data can be changed to independent
uniform switch, product and reader fields, and HE encryptions of
zeros, with negligible computational loss. The terminal wire key may
be retained privately for checking outputs.
\end{lemma}
\begin{proof}
Process circuit layers in increasing order. At entry to layer $d$,
the incoming $s_{d-1}$ has disappeared from prior HE plaintexts.
For the first layer the initially uniform labels no longer depend on
$s_0$. Replace the $r+1$ switches together. The $r+1$ targets can
all be sampled by this reduction. Process internal nodes in
postorder. When a node is reached, both input keys have disappeared
as targets and are used only by the product being replaced.
Apply the two-step argument after \eqref{eq:tensor}.
Process the $S$ readers in traversal order using
Lemma~\ref{lem:reader}. Each connecting key is needed only in the
next block, with the last one used by HE. Finally replace the HE
messages $(z,s_d)$ by zeros under $e_d$. This secret is no longer
required to form any other field. Continue to the next layer.

At every step the reduction can choose all still-needed targets.
The common hash bases, including those supplied by a row challenge,
can be used to compute all remaining maps and initial states: in
Lemma~\ref{lem:reader}, the challenge bases $a_i$ are uniform and
independent of the challenge secret $\xi$, which enters only the single
target row being replaced. Repeated
use of a table is deterministic postprocessing. No public-data
hybrid requires correctness of randomized ciphertexts. For a layer
the loss is bounded by one joint switch reduction, $2(r-1)$ product
reductions, $\sum_{i=1}^S(1+m_iL)$ reader reductions and one
multi-message HE reduction. All are polynomially many.
\qed
\end{proof}

\paragraph{Authenticity before privacy.}
First replace the private check \eqref{eq:auth} by equality with
$(\hat z_i^*,l_i^*)$ for each well-formed submission. The equality
test always implies the real test. Up to the first discrepancy the
transcript is the same as in a game answering by equality alone.
In that game record every distinct-bit candidate and form
\[
 \widehat s_i=(l'-l_i^*)/(z'-\hat z_i^*)\pmod p .
\]
The denominator is $1$ or $-1$. An additional real acceptance implies
one guess equals $s_{\dd}\bmod p$. A different label for the same
bit cannot pass. This list argument applies in any order of
submissions, even with feedback from earlier positions.

Apply Lemma~\ref{lem:erase} to the event that the list contains the
terminal key. In the last game the list is independent of that key.
A nonnegligible success would distinguish independent Ring-LWE
samples under a fresh secret. Lift each guess to its unique bounded
representative if one exists, and test whether all $L$ sample
residuals are bounded by $B_e$. A correct guess passes. With uniform
samples the false-positive probability is at most
$\mo((2B_e+1)/q)^{NL}$. This proves that switching the check in the
original prescribed-state game costs negligible advantage.
The terminal key is kept only by the reduction testing the event.

\paragraph{Privacy and the simulator.}
With equality checks in place, apply the same public-data hybrids
again, now to the adversary's view and the external results.
All HE messages have been cleared before replacing the indexed
mask generator by independent bits. For fixed inputs, every actual
nonconstant wire is now independently masked. The simulator submits
the corrupted port inputs to the ideal functionality. It samples
uniform masked wires, setting the corresponding input or output
mask by XOR where the corrupted owner knows the value. It uses
the true constant and zero padding. It samples the prescribed labels,
corrupted shares, shift, uniform public fields and fresh zero
encryptions, computes \eqref{eq:simulate}, and runs the checks by
equality. It needs neither honest output values nor their decoding
masks. For each honest owner receiving a valid pair the functionality
delivers the correct bit. The other honest output ports are suppressed.
These steps exactly generate the last game, including aborts before
or after the corrupted parties receive their fields.

For a smaller corruption set, simulate the evaluator and the other
honest garbler roles internally, following the protocol and forwarding
only the originally visible messages. Do not add their client roles
to the corrupted set. This works because the external functionality
has only client inputs and results, as in~\cite[Claim 5.4]{lll}.
Equivalently, in the auxiliary hybrids one may sample the prescribed
shares of all garblers other than $H$, use them for honest sends as
well, and discard those private states at the end. This argument
depends on role separation in the auxiliary interfaces and does not
give adaptive security.

\section{Auxiliary Calls with Precision Selection}\label{sec:backend}

The following decomposition is required even for an asymptotic bound,
since the degrees of the polynomials in $D$ and $M$ govern the additive
term in~\eqref{eq:main}. We first establish an information-theoretic
linking argument in a hybrid of independent bounded secure calls, where
each call has fixed polynomial size in $\lambda,n,\log(2+G+M)$
independent of the number of layers or ports. Calls carry public type,
session, and index identifiers and execute in synchronous batches with
deadlines; a missing indispensable input prevents delivery of the
dependent result.

\subsection{AMD-Protected Records}

We use an algebraic manipulation-detection (AMD) code in the sense of
Cramer et al.~\cite{amd}. Encode a string of fixed public length
injectively as an element $x\in\F_{2^j}$ with $j\ge\lambda$ under a
fixed efficient field representation. A producer call samples
$a\gets\F_{2^j}$ independently of all other coins, forms
\begin{equation}\label{eq:amd}
  W(x)=(x,a,a^3+ax),
\end{equation}
and distributes independent additive $n$-out-of-$n$ shares of the three
coordinates to the garblers. Each consumer call reconstructs the triple
internally, verifies the third coordinate and canonical padding, and
uses only $x$ without releasing $a$ or the check value. All consumers
of an unchanged record reuse the same shares. The extra term $a^3$
prevents an adversary from modifying $(a,ax)$ to test guesses of $x$.

\begin{lemma}[Repeated internal uses]\label{lem:amd}
For at most $J$ checks, the real checks can be replaced by a rule
accepting exactly unchanged aggregate triples, at statistical loss at
most $\sum_{i=1}^J 2^{1-j_i}$. This holds even if later submissions
depend on earlier validity bits and on prescribed outputs computed from
$x$, provided no output otherwise uses the private AMD coins.
\end{lemma}
\begin{proof}
Compare against a game that rejects every nonzero aggregate shift
$(d,e,f)$ without evaluating the code. At least one garbler's shares
are private, so the other prescribed shares are uniform independently
of $(a,x)$. Any transcript determining a shift is therefore independent
of $a$ even given $x$. A first discrepancy satisfies
$ea^2+(e^2+d)a+e^3+ex+ed+f=0$, which has degree at most two and is not
identically zero whenever $(d,e,f)\ne(0,0,0)$. At most two values of
$a$ pass per check; a union bound over the comparison transcript
completes the proof.
\qed
\end{proof}

\subsection{Batch Decomposition}

All parties know the public indices, shapes, and deterministic circuit.
Each garbler must receive all required local fields before sending its
direct packet or contributing to an output check; incomplete deliveries
disable that garbler, and an honest client lacking its mask or a
verdict aborts at that port. The protocol executes three sequential
batches:

\begin{enumerate}
\item \emph{Producer batch.}
One call per input bit accepts that bit once and distributes its
protected record. Independent calls generate protected records for the
master seed $z$ and each wire key $s_0,\ldots,s_{\dd}$, publish
consistent common hash bases, and share the uniform shift $\alpha$.
Garblers wait for this batch to complete before supplying inputs to any
consumer call.

\item \emph{Consumer batch.}
Each call verifies its referenced records via Lemma~\ref{lem:amd} and
checks agreement on required public producer fields, returning failure
otherwise. Conditional on unchanged inputs, three families of calls run
in parallel with fresh local randomness:
\begin{itemize}
\item \emph{Layer $d$ call} on $(z,s_{d-1},s_d)$: produces layer $d$'s
public data, local keys, refresh offsets, garbler shares of all lifted
child products and carried offsets, and shares of small-modulus refresh
offsets. It depends only on the layer shape and hash trees, not on the
list of gates.
\item \emph{Input $i$ call} on $(x_i,z,s_0)$ (and a constant call for
$\ell_{\rm one}$): outputs the evaluator label and fresh shares of
$H_w(\mathbf e_i)[k_i]_p\in\R_q^L$, where $\mathbf e_i$ is the wire
unit vector. Each garbler sums its contributions locally to obtain a
uniform sharing of the initial digest.
\item \emph{Output $i$ call} on $(z,s_{\dd})$: outputs the owner's
decoding mask, shares of $k_i^{\out}$ for $v$, and a fresh independent
protected record of $(s_{\dd},k_i^{\out})$.
\end{itemize}

\item \emph{Delivery with verification.}
Parties execute~\eqref{eq:packet}, and the evaluator returns candidates
to their owners. One bounded call per output port verifies the
protected record and tests~\eqref{eq:auth} internally, returning only
the verdict to the owner.
\end{enumerate}

\begin{lemma}[Batch composition]\label{lem:batches}
Under the comparison rule of Lemma~\ref{lem:amd}, the protocol admits
the simulator of Section~\ref{sec:security} with local erasures of
deliveries. It uses $O(\dd+M+1)$ bounded calls across three sequential
batches in addition to the direct and return messages.
\end{lemma}

The full proof of Lemma~\ref{lem:batches} and an explicit distinguishing
loss bound~\eqref{eq:loss} accounting for both key-erasure hybrids
appear in Appendix~\ref{app:proofs}.

\subsection{Parameters, Main Proof}\label{sec:cost}\label{sec:params}

Instantiate each bounded call via the constant-round computational UC
protocol of Ishai, Prabhakaran, and Sahai~\cite[Theorem 3]{ips} in the
OT hybrid, running calls in parallel under distinct session identifiers
within each batch. Private authenticated channels and synchronous
broadcast are part of the model, with broadcast charged at $n$-fold
delivery cost and both OT strings plus the selection bit counted.
Letting $B_{\rm call}=\poly(\lambda,n)$ bound the charged bits of one
bounded call, the per-party communication satisfies
\begin{equation}\label{eq:account}
 T\le NQ+(b+\ell)R+
      c(\dd+M+1)B_{\rm call}+\mo(1+Nb)+O(\poly(\lambda,n)),
\end{equation}
where the penultimate term charges a designated evaluator for returned
candidates. Realizing UC OT in constant rounds from DDH in the CRS
model~\cite[Theorems 4.1 and 5.2]{pvw} preserves~\eqref{eq:account}
with a different $B_{\rm call}$ while retaining broadcast.

\paragraph{Asymptotic parameter family.}
Take $W_w=W_f=W=2^{\ceil{(\log N)/4}}$ and let $\gamma$ be the least
positive integer with $W^\gamma\ge 1+\mi+B$, used for both trees
($\gamma$ is constant for any polynomial-size circuit family). Set
\[
\begin{aligned}
 \kappa&=\ceil{(\log N)^2}, & U&=2^{\ceil{(\log N)^3}},\\
 S&=2(r-1)\gamma, & A&=(2\gamma+4)r,\\
 p&=U^{A+2}, & \Delta&=U^{2A+2S+2d_{\he}+\gamma+20}.
\end{aligned}
\]
Then $L=\log_U(p\Delta)=O(r+d_{\he})=O(\log N)$ for fixed $\gamma$ and
$Q=O(\log^4 N)$. Choose $\ell=\kappa+\ceil{\log R}+\ceil{\log n}+3$,
so $2^\ell\le U$ eventually and $\ell/b=O(1/\log N)$. Decisional
Ring-LWE is assumed directly over $\R_q$ for this growing modulus
family.

\begin{lemma}[Error budget]\label{lem:err}
For the parameter family above,
$\delta_{\rm lift}+\Gamma/\sigma+Rn/2^\ell$ is negligible. The same
holds if the fresh reader noise bound $B_0$ is multiplied by $n$.
\end{lemma}

The full proof of Lemma~\ref{lem:err} (establishing explicit lift and
aggregate rounding bounds) is given in Appendix~\ref{app:proofs}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemmas~\ref{lem:err} and~\ref{lem:packet}, the lifting and rounding
losses are negligible. The prescribed-state simulation, the two
applications of Lemma~\ref{lem:erase}, the generator hybrid, and the
output-guessing argument of Section~\ref{sec:security} establish active
security in the ideal preparation and verification hybrid.
Lemmas~\ref{lem:amd} and~\ref{lem:batches} add negligible statistical
loss, and composable instantiation of the bounded calls adds negligible
computational loss. The three batches and two direct message stages run
in a constant number of rounds.

In~\eqref{eq:R}, $\sum_d\ceil{K_d/b}\le K/b+\dd$. Substituting into
\eqref{eq:account} gives
$T\le(1+\ell/b)K+(\dd+M+1)\OTcost(\lambda,n)$. The best guaranteed
cover of Section~\ref{sec:cover} and Appendix~\ref{app:covers} yields
$K\le\eta_r G+2\mo$ (including final output copies), proving
\eqref{eq:main}. Finally, the $2^r$ table entries, at most $3^r$ signed
terms, and $L^{O(\log r)}$ recursive row multiplicities are polynomial
for the balanced tree, so all local algorithms and bounded calls run in
polynomial time.
\qed
\end{proof}

\section{Offline Sharing before Input Selection}\label{sec:offline}

The packet proof of Section~\ref{sec:security} relies on the
evaluator's prescribed internal states, which are unavailable in an
offline interface that receives no input. We now give a separate
simulation for input-independent sharing. At the output of a linear
map, summing locally floored shares differs from the centralized floor
only by an integer carry in $[0,n-1]$. Randomizing the least
significant part of each correction hides this carry even from a
distinguisher that subsequently observes the honest output shares.

\subsection{Ideal Sharing Interface}

Fix the public circuit, its compiled layout, and all public lengths
before preparation. Use the full reader of Section~\ref{sec:unary}
inside each layer call, the ordinary final authentication key, and the
$R$ scalar slots of~\eqref{eq:R} (the same result holds when the layer
call generates grouped public rows as in Appendix~\ref{sec:anchors}).
No evaluator-only local table enters a share.

Write $g_0=2^\ell$, $\sigma=\Delta/g_0$, $m=pg_0$, and
$Y_i=X_{G,i}+\alpha_i\bmod q$ at scalar position $i$. Choose $T=2^a$
and sample an independent uniform integer $D_i\in[0,T)$ per position.
Define the central garbling core by
\begin{equation}\label{eq:dither}
 \widehat C=(\alpha,W),\qquad
 W_i=\fl{[Y_i]_q/\sigma}-g_0 v_i+D_i\bmod m .
\end{equation}
During evaluation, the evaluator uses $\fl{[W_i]_m/g_0}$ in place of
$C_{\rm core}$ in~\eqref{eq:packet} and never needs $D_i$. The input
key pair at port $i$ is
\[
 K_{i,x}=(x\xor r_i,\ k_i+s_0(x\xor r_i)\bmod p),\qquad x\in\bits ,
\]
which are correlated and must never both be opened. Output
authentication material is $(s_{\dd},(k_i^{\out})_i)$, and output
owners receive their decoding masks.

\begin{center}\vspace{-4pt}
\fbox{\parbox{0.96\linewidth}{\small
\textbf{Ideal Functionality $\mathcal{F}_{\mathrm{share}}$ (Input-Independent Offline Garbling Shares).}
Parameterized by public circuit $C$, fresh session identifier, and static proper corruption set $\cs$.
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item \emph{Central sampling:} Run the input-independent central setup and~\eqref{eq:dither} to obtain $\pp$, core $\widehat C=(\alpha,W)$, input key pairs $(K_{i,0},K_{i,1})_i$, output authentication $(s_{\dd},(k_i^{\out})_i)$, and decoding masks.
\item \emph{Corrupted shares:} Deliver $\pp$ and corrupted owners' decoding masks to $\adv$; receive $\adv$'s prescribed shares for $\cs$ of $\widehat C$, both input keys per port, and output authentication material.
\item \emph{Honest completion:} Sample remaining honest shares uniformly subject to the additive constraints (XOR for bits, $\R_p$ for labels/keys, $\R_q$ for $\alpha$, $\Z_m$ for $W$). Deliver each honest garbler's bundle and honest owners' decoding masks, allowing selective suppression by $\adv$.
\end{enumerate}}}\vspace{-4pt}
\end{center}
Private setup records remain internal. A consumer may later select a single input, extract its chosen labels via protected calls, reconstruct the core, and verify one output candidate per port; unauthenticated shares alone cannot enforce single-use selection or authenticity.

\paragraph{Comparison with prior interfaces.}
Li et al.~\cite[Section 5.2, Theorem 5.3, and Claim 5.4]{lll} formally
treat one honest garbler for sharing, combining client input delivery,
label replacement, and designated rounding leakage inside their
functionality. Here we fix the circuit earlier, output shares of both
input labels, include guard bits and fresh integer noise in the core,
and defer label selection to a later protected consumer call.

\subsection{One Honest Garbler}

\begin{theorem}[Offline output shares for one honest garbler]\label{thm:local-offline}
In the ideal setup hybrid, for any fixed static set of $n-1$ corrupted
garblers, the local protocol below realizes $\mathcal F_{\rm share}$
with statistical distance at most $R(n-1)/T$, using no
garbler-to-garbler messages after setup. Honest reconstruction and
evaluation on a single input fail with probability at most
\[
 \delta_{\rm lift}+\Gamma/\Delta+R n(T+1)/g_0 .
\]
Each core share has length $NQ+(b+\ell)R$ bits.
\end{theorem}

\paragraph{Generation.}
Run the setup of Section~\ref{sec:protocol} without private inputs.
Each port call samples $k_i$, computes both keys $K_{i,0},K_{i,1}$,
shares each separately, and contributes fresh shares of
$H_w(\mathbf e_i)[k_i]_p$ to the initial digest. Output calls share
authentication material independently of its occurrences in $v$, with
$s_{\dd}$ shared once. Each garbler $h$ locally computes
$Y_{hi}=\lin_{\pp}(u_h)_i+\alpha_{h,i}$ and stores
\begin{equation}\label{eq:local-smudge}
 W_{hi}=B_{hi}+d_{hi}\bmod m,\qquad
 B_{hi}=\fl{[Y_{hi}]_q/\sigma}-g_0 v_{hi}\bmod m ,
\end{equation}
where $d_{hi}\gets[0,T)\cap\Z$ are independent local coins.

\begin{proof}
For all prescribed shares, define the carry
$c_i=\fl{\sum_h([Y_{hi}]_q\bmod\sigma)/\sigma}\in[0,n-1]$.
Since $q=m\sigma$, the exact identity modulo $m$ is
\begin{equation}\label{eq:carry-id}
 \fl{[Y_i]_q/\sigma}-g_0v_i=\sum_h B_{hi}+c_i .
\end{equation}
Let $H$ be the sole honest garbler. The simulator samples all corrupted
setup shares uniformly (preserving public zeros), sets corrupted input,
authentication, and shift shares accordingly, and prescribes each
corrupted core word as $B_{hi}$ \emph{before} local randomization. By
\eqref{eq:carry-id}, the ideal honest word is $B_{Hi}+D_i+c_i$, while
the real word is $B_{Hi}+d_{Hi}$. Conditional on all hidden data and
setup shares, these two translated intervals have statistical distance
at most $c_i/T\le (n-1)/T$; tensorizing over $R$ independent positions
gives $R(n-1)/T$ without knowing $c_i$ or any input.

For correctness, the reconstructed sum equals the unperturbed central
floor plus $\sum_h d_{hi}-c_i$, a displacement of magnitude at most
$nT$. With non-shift coins fixed, the uniform shift makes the fine bin
modulo $g_0$ uniform, so a coarse rounding change occurs with
probability at most $n(T+1)/g_0$ per position. A union bound with the
coarse rounding estimate completes the proof.
\qed
\end{proof}

\paragraph{Why the restriction matters.}
With two honest garblers, two independent local noises do not match the
single uniform noise $D_i$: for zero carry and $m>2T$, their sum
reaches at least $T$ with probability $(T-1)/(2T)$ in the real protocol
versus zero in the ideal distribution, and zero-sum masks cannot erase
this aggregate discrepancy.

\subsection{General Static Corruptions}

To support any proper static corruption set, add one short randomized
call per scalar position in parallel. Each call samples
$D_i\gets[0,T)\cap\Z$ and $d_{1i},\ldots,d_{n-1,i}\gets[0,H_0)\cap\Z$,
sets $d_{ni}=D_i-\sum_{h<n}d_{hi}$ over $\Z$, and delivers each signed
integer privately to its owner using a sign bit and
$\ceil{\log(nH_0+T)}$ magnitude bits. Separately, each unordered pair
of garblers receives a fresh private seed expanded via a PRG into $R$
words of $b+\ell$ bits, added by the lower-index party and subtracted
by the higher-index party to form zero-sum masks $P_{hi}$ with
$\sum_h P_{hi}=0\bmod m$. Each garbler stores
$W_{hi}=B_{hi}+d_{hi}+P_{hi}\bmod m$.

\begin{theorem}[Joint output distribution]\label{thm:all-offline}
For every static proper corruption set, the protocol above realizes
$\mathcal F_{\rm share}$ with distinguishing advantage at most
\[
 R\left(\frac{T-1}{H_0}+\frac{n-1}{T}\right)
 +\binom n2\epsilon_{\rm pad}
\]
in the ideal preparation and short-call hybrid, where $\epsilon_{\rm pad}$
bounds the PRG advantage for one pair seed. The correctness bound of
Theorem~\ref{thm:local-offline} continues to hold.
\end{theorem}

\paragraph{Proof intuition.}
On any spanning tree of the honest garblers, replacing honest--honest
pair expansions with uniform pads makes the honest words uniformly
distributed conditional on their sum and the corrupted view. Marginal
corrupted views of the signed shares $d_{hi}$ depend on $D_i$ at
statistical distance at most $(T-1)/H_0$ per position, after which the
carry $c_i$ is absorbed by $D_i$ at distance at most $(n-1)/T$. The
complete proof of Theorem~\ref{thm:all-offline}, the single-opening
privacy and authenticity analysis, and the AMD-linked preparation
implementation appear in Appendix~\ref{app:proofs}.

\begin{corollary}[Two parameter regimes]\label{cor:offline-cost}
Let $K$ count the compiled LUTs, let $r\le\fl{\log\lambda}$, and set
$\kappa=\ceil{\log^2\lambda}$. Both regimes below achieve per-sender
generation cost $o(K)+(\dd+M+1)\poly(\lambda,n)$ and core opening cost
$(1+o(1))K+(\dd+M+1)\poly(\lambda,n)$. For one honest garbler, the
Ring-LWE family of Section~\ref{sec:params} suffices with guard length
$5\kappa$. For arbitrary proper corruption sets, setting $U=2^u$ with
$u=\ceil{\lambda^2(P_s(\lambda,n)+1)}$ (where $P_s$ bounds one short
signed sampler call) and $N=2^{\ceil{4\log u}}$ makes the $R$ short
calls cost at most $\lambda^{-2}K+(\dd+M+1)\poly(\lambda,n)$ under
Ring-LWE at the resulting larger parameter family.
\end{corollary}

The proof of Corollary~\ref{cor:offline-cost} and a description of the
companion arithmetic fixture (\texttt{offline.py}) appear in
Appendix~\ref{app:proofs}.

\section{Concrete-Cost Refinements with Finite-Size Evaluation}\label{sec:concrete-summary}

The asymptotic bound of Theorem~\ref{thm:main} hides large additive
terms in $D+M+1$ and high reader overhead at moderate widths.
Appendices~\ref{app:concrete}--\ref{app:baseline} develop six
concrete-cost refinements preserving security while sharply reducing
finite-size direct traffic, plus a reproducible evaluation on public
circuits and a direct-tensor baseline.

\paragraph{Concrete-cost protocol refinements.}
First, Appendix~\ref{sec:local} introduces \emph{private completion},
analyzed in Proposition~\ref{prop:local}: each garbler samples fresh
local junction keys and sends truncated reader columns directly to the
evaluator, removing reader-column generation from bounded MPC calls at
the cost of multiplying fresh reader noise by $n$. Second,
Appendix~\ref{sec:compact} reduces fixed-cover costs without changing
the circuit cut:
\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item \emph{Shared product arrays:} Lemma~\ref{lem:shared} shares one
prepared offset product array across equal-size subtrees, reducing
secret ring products from $(r-1)L^2$ to $O(L^2\log r)$ per layer
($2L^2$ for $r=4$, $3L^2$ for $r=8$).
\item \emph{Scalar terminal tag:} Proposition~\ref{prop:short} replaces
each $N(b+\ell)$-bit terminal output ring label with a single
$(k_T+\ell)$-bit scalar tag.
\item \emph{Public-address pruning with per-position schedules:}
Propositions~\ref{prop:live} and~\ref{prop:visits} exploit public wiring
to omit unused rows and zero-padded columns, shrink product trees on
low-arity layers, and restrict each input position to its queried
addresses.
\item \emph{Grouped anchor rows:} Theorem~\ref{thm:anchors} and
Corollary~\ref{cor:constant} zero low coordinates below the error
allowance and derive groups of $k$ higher coordinates from one anchor
row by scaling by $U^v\bmod q$ and re-decomposing into base-$U$ digits;
asymptotically $k=\Theta(L)$, generating all $L$ coordinates from $O(1)$
sampled rows per address.
\end{itemize}
Appendix~\ref{sec:construction} gives the complete refined protocol in
message order with a worked trace for $(x_1\land x_2)\xor x_3$.

\paragraph{Finite-size empirical findings.}
Appendix~\ref{app:experiments} evaluates nine covers (Rank, Band,
Greedy at $r\in\{4,6,8\}$) across six Bristol Fashion
circuits~\cite{bristol} (Add-64, Mult-64, Div-64, AES-128, SHA-256,
Keccak-$f$) and a width-only sweep up to $w=2^{64}$:
\begin{enumerate}\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
\item \emph{Depth can reverse cover rankings.} On Div-64, an eight-input
cover retaining 247 more LUTs saves 1044 refresh layers, strictly
beating the smaller cover at every precision;~\eqref{eq:score} captures
this trade-off.
\item \emph{Per-position schedules cut direct traffic.} Across 54
matched pairs at common precision, layer-arity adaptation, per-position
addresses, and per-row pruning cut combined direct packet and local
reader columns by a median of 61.66\% (8.92\%--90.50\%), changing the
best cover on three circuits.
\item \emph{Grouped anchor rows remove most reader volume.} Over the
same 54 pairs, anchor grouping saves a further median 95.36\%. At
$w=2^{64}$ (width-only model), four-input direct rate drops from
0.72122 to 0.52225 bits per gate, and eight-input from 5.04109 to
0.40091 at matched parameters.
\item \emph{Scope and limitations.} On the six narrow circuits, the
smallest direct rate remains $2.07\cdot10^{10}$ bits per gate. All
percentages count original binary gates (including XOR), exclude
auxiliary MPC, public matrices, broadcast, and client traffic, and
claim no concrete lattice hardness.
\end{enumerate}

\paragraph{Disclosure of AI Assistance.}
Generative AI tools were used during this work to assist with protocol
analysis, implementation of verification and evaluation scripts, and
manuscript drafting and editing. The authors reviewed, verified, and
validated all mathematical proofs, protocol constructions, code, and
text, and take full responsibility for the entire submission.

\clearpage
\appendix
\section{Alternative Cover Bounds for Moderate Arity}\label{app:covers}

Theorem~\ref{thm:quarter} establishes the asymptotic $1/4+o(1)$ rate
for general DAGs, but its threshold $k_l^{s_l}\le\fl{\log_2 r}$ is very
large. This appendix develops probabilistic covers with faster
convergence in the arity $r$ (yielding the intermediate terms in
Theorem~\ref{thm:main}), a structural criterion under which the leading
coefficient drops below $1/4$, a finite-round diagnostic, and the
equivalence between optimal structural covers and path hitting.

\subsection{Two-Phase Cover Bound}

\begin{lemma}[Two phases]\label{lem:phase}
For $h=\fl{\sqrt{r/2}}$, one can retain at most
$(0.318+e^{-\Omega(h)})g$ additional roots. The deterministic
algorithm runs in $\poly(G,r)2^{O(r)}$ time.
\end{lemma}
\begin{proof}
Independently give each gate a type $A,S,B$ with probabilities
$a=0.5005$, $s=0.2835$, $1-p=0.216$, where $p=a+s$.
Call a gate good if it is $A$, or if it is $S$ and all parents
are good. Initially retain every $A$ with a non-good parent.
The other good gates are early and the non-good gates late.
No late-to-early arc survives. With $B<S<A$, goodness is increasing.
Increasing events on independent coordinates are positively
correlated, by induction conditioning on the last coordinate
and the nonnegative covariance of two increasing functions of one
variable. Thus by topological induction each gate is good with
probability at least $m=0.60388$, since $a+sm^2\ge m$.
The initial charge per gate is at most $a(1-m^2)<0.318$.

\paragraph{Early ancestors.}
We bound the size of the backwards early cone from any start.
Use a queue initially containing the start, without testing its type.
For each popped gate test its parents jointly in a batch.
Within the batch take pending tests in a fixed order and stop
each branch at a previously certified gate. On a fresh $A$ save it for the queue,
on $S$ test all its parents, and on $B$ fail the batch. Ignore
duplicates. On success certify all fresh gates and enqueue the
saved ones. On failure discard the entire batch, remembering only
failure. There are no cycles. All certified gates are good.
An early gate always passes the joint test. Every vertex on
an all-early path back from the start is reached, since a certified
$S$ has already had its parents examined and each certified $A$
is processed once.

\paragraph{Why failed tests may be forgotten.}
With the certified types fixed, a past failure imposes a decreasing
event on the remaining coordinates. Indeed it witnesses a path
through zero or more $S$ gates to a $B$ before reaching the
boundary certified at the time of that test.
Earlier boundaries are determined by successful batches.
Conditioning further on any exact partial transcript of the current
batch preserves this decreasing restriction. By positive correlation
the next fresh type satisfies
$\Pr[A]\le a$ and $\Pr[A\text{ or } S]\le p$ conditionally.
In particular a failed batch must not reveal its individual
observations to the search policy.

\paragraph{A bound on offspring.}
For $k$ pending distinct tests and $i$ saved $A$ gates, the
following entries bound the expected number $Y$ enqueued at the
end of this batch, counting a failed batch as zero.
\[
\begin{array}{c|cccc}
 &i=0&i=1&i=2&i\ge3\\ \hline
 k=0 &0&1&2&i\\
 k=1 &.999&1.4162&2.096&i\\
 k=2 &.999&1.4642&2.096&i\\
 k\ge3 &1.023&1.4642&2.096&i
\end{array}
\]
Write $F(k,i)$ for the entry. An $A$ leads to
$u=F(k-1,i+1)$, an $S$ to at most
$v=\max_{0\le j\le2}F(k-1+j,i)$, and a $B$ to zero.
Direct substitution gives $u\ge v$ and $au+sv\le F(k,i)$.
For instance at $(2,0)$ the bound is
$a\cdot1.4162+s\cdot1.023=0.9988286$.
For $i\ge3$ use $pi+a\le i$. The conditional bounds therefore
give the table by induction on the number of fresh gates left.
Indeed the conditional expectation is bounded by
$(u-v)\Pr[A]+v\Pr[A\text{ or }S]\le au+sv$.
Each batch starts with at most two tests, so $\mathbb E Y\le.999$.

\paragraph{From a queue to a local test.}
Let $U$ be the number of newly certified gates, zero on failure.
Conditionally on the history between batches,
$\Pr[U\ge j]\le p^j$, since success requires $j$ fresh non-$B$
types. Hence $W=Y-1+10^{-4}(1+U)$ has uniformly negative mean
since $\mathbb E W\le-.001+10^{-4}/(1-p)<0$.
As $Y\le U$, it also has a uniform exponential moment. For fixed
$\theta>0$, $\mathbb E e^{\theta W}\le1$ by Taylor expansion
with uniformly bounded second derivative. Iterating until the
queue empties gives
$\mathbb E\exp(\theta\,10^{-4}\sum(1+U))\le e^\theta$,
since $\sum(Y-1)=-1$ and at most $g+1$ batches occur.
Flag a start if the cumulative sum reaches $h$ or one batch
needs more than $h$ probes. The probability is at most
$e^{\theta(1-10^{-4}h)}+h p^h$ by a union bound on the first
$h$ batches. An unflagged early cone has at most $h-1$ gates,
including its start.

For late cones simply explore the superset of ancestors reached
through non-$A$ gates. Each step generates at most two fresh
tests with probability $1-a$, otherwise none. The same exponential
argument applies since $2(1-a)<1$. Flag at $h$ tests. The initial
retention test also admits a local upper estimate by charging a
timeout after $h$ probes of the joint parent test, at extra
probability at most $p^h$.

\paragraph{Compilation.}
Retain all flags and initial charges. A backward expansion can pass
from late to early only once on each path. Its late part costs at
most $h$ pins, each expandable into at most $h$ early pins. A
retained root thus costs at most $2h^2$ pins. The sum of charge
indicators is an upper bound even with overlaps. Each indicator
queries $O(h^2)$ types, stopping at the first cutoff. Only the
untruncated process was used in the tail proof, so no failing
batch length enters the conditioning history. Enumerate its decision tree, reusing
previously queried values even after a discarded batch. Fix each
type to minimize the conditional expectation of the sum.
The original independent rational weights give exact arithmetic
of polynomial bit length. This proves the bound.
\qed
\end{proof}

\subsection{Second-Pass Rebate}

The preceding argument pays for every transition from a late parent
to a gate of type $A$. Some of these gates can be substituted back
without joining the two large cones that the transition separated.
The cost of this substitution depends on the users of the gate.
All parents and children below are in the simple graph of eligible
gates. A forced output is already a boundary.

\begin{theorem}[A second pass]\label{thm:rebate}
For arbitrary fan-out, a deterministic structural cover needs at most
\[
 \bigl(0.308262+C e^{-c_1 r^{1/3}}\bigr)g
\]
eligible roots for absolute $C,c_1>0$. The time bound of
Lemma~\ref{lem:phase} suffices. The leading constant before rounding
is approximately $0.308261457631394$.
\end{theorem}
\begin{proof}
Use exactly the types of Lemma~\ref{lem:phase}. Let $C_0$ consist of
the $A$ gates with a non-good parent, before any timeouts. Mark $v$
for removal when
\[
 v\in C_0,\qquad d_v\le 2,\qquad
 \text{every child of }v\text{ belongs to } C_0 ,
 \tag{*}
\]
where $d_v$ is outdegree. Write $R_v$ for this event. Every vertex
of $C_0$ has at most one parent of type $A$. Thus even if two
marked gates feed the same region, the backwards expansion through
marked gates from a single start is a chain. We first bound the
expected saving without a chain cutoff.

\paragraph{How to pay for dependencies.}
Put $g_v=\Pr[v\text{ good}]$, $\epsilon_v=g_v-m\ge0$,
$c=a(1-m^2)$ and $\delta_v=c-\Pr[v\in C_0]\ge0$.
A missing parent is good with probability one. For actual parents
$v,w$ of $x$, the positive correlation used above gives
\begin{equation}\label{eq:excess}
 \delta_x=a\bigl(\Pr[v,w\text{ good}]-m^2\bigr)
 \ \ge\ am(\epsilon_v+\epsilon_w).
\end{equation}
Let
\[
 u=1-m,\qquad v_0=u(1-sp),\qquad z=ca^2u v_0.
\]
We will save $(3-d_v)z$ at $v$, allowing deductions from the
$\delta$'s. This linear target is useful because
$\sum_v d_v\le 2g$. Vertices of degree at least three need no
analysis.

Call an arc $v\to x$ obstructed if $x$ has no other parent, or
if its other parent is also a child of $v$. For the moment assume
$v$ has no obstructed arc and $d_v\le2$. List its children in
topological order, with other parents $w_1,w_2$ as applicable.
Force $v$ and the children to have type $A$. The event that $v$
has a non-good parent and the events that the $w_i$ are non-good
are all decreasing on the remaining independent coordinates.
The first has probability $(c-\delta_v)/a$. The first other parent
cannot descend from $v$, so its probability of being non-good
is $u-\epsilon_{w_1}$.

For two children $y,x$ in that order, the later other parent
$w=w_2$ may descend from $v$ only through $y$. We claim that
after forcing, its probability of being non-good is at least
$(v_0-2\epsilon_w)_+$, with $t_+=\max(t,0)$. If $w$ has fewer
than two parents then $\epsilon_w\ge a+sm-m$ and the event
$w$ has type $B$ suffices, since $1-p\ge v_0-2(a+sm-m)$.
Otherwise pick a parent $t$ of $w$ distinct from $y$. It cannot
be $v$ since $v$ has just two children. Couple by changing only
the three forced types. A change in goodness at $w$ requires
that $w$ have type $S$, that $y$ originally be non-good, and
that $t$ not have type $B$. When $y$ already is good, every
path of influence from $v$ to $w$ is blocked at $y$. When $t$
has type $B$, an $S$ at $w$ cannot become good. The type of $w$
is independent of the last two events. Those two events have
opposite monotonicities, so the probability of a change is at
most $s(1-g_y)p\le s\,u\,p$. Subtracting
this from $1-g_w$ even gives $v_0-\epsilon_w$ in this case.

Multiplying the decreasing-event bounds and restoring the probability
of the forced types now gives
\[
 \Pr[R_v]\ \ge\ (c-\delta_v)
 \begin{cases}
  1 & d_v=0,\\
  a(u-\epsilon_{w_1}) & d_v=1,\\
  a^2(u-\epsilon_{w_1})(v_0-2\epsilon_{w_2})_+ & d_v=2.
 \end{cases}
\]
This remains valid when the other parents coincide. With the
deviations set to zero these bounds are at least $(3-d_v)z$
since $3z\le c$ and $2z\le cau$. Apply
$\prod_i(1-t_i)_+\ge1-\sum_i t_i$ to the ratios to the
zero-deviation bounds, scaling down first to the linear target.
The resulting deductions are at most
\[
 \frac{3z}{c}\delta_v+
 \max\{2z/u,2z/v_0\}\sum_i\epsilon_{w_i}.
\]
Here $3z/c<0.1$ and the maximum is less than $0.4am$.
Each child $x$ can be charged for each of its two parents at
most once as an other parent. By~\eqref{eq:excess}, these
deductions together use at most $0.5\sum_x\delta_x$.

\paragraph{Obstructed arcs.}
For a vertex with an obstruction, use the trivial lower bound zero
and charge the entire positive target to one obstructed child $x$.
If $x$ has a single parent, $\delta_x\ge am(1-m)>4z$.
Otherwise its parents are $v$ and a child $y$ of $v$.
Here $d_v\ge2$, so the target is at most $z$. Given that $v$ is
good, the other parent of $y$, if present, is good with probability
at least $m$ by positive correlation. Its type and the type of $v$
are sampled before the type of $y$. Consequently
\[
 \Pr[v,y\text{ good}]\ge m(a+sm),\qquad
 \delta_x\ge am(a+sm-m)>2z .
\]
At most one incoming arc of $x$ is obstructed, by acyclicity.
This spends at most the remaining half of the deviations. Thus
\begin{align*}
 \sum_v\Pr[R_v]&\ge z\sum_v(3-d_v)-\sum_v\delta_v,\\
 \mathbb E|C_0|-\sum_v\Pr[R_v]&\le(c-z)g .
\end{align*}
All constants above use the original rational probabilities.
In particular $z=0.009720679641406\ldots$.

\paragraph{Local implementation.}
Take $h=\fl{(r/2)^{1/3}}$. Use the three local charges of
Lemma~\ref{lem:phase} with this $h$. Subtract one only if (*) is
certified, using a separate joint parent test of at most $h$
fresh probes for each of the at most three required memberships.
Only a witnessed failure with type $A$ certifies membership.
The missed savings cost at most $3p^h$ per vertex. The resulting
score is nonnegative at each vertex since a witness implies the
initial charge.

Add one last flag. Starting at a gate of type $A$, follow the
unique parent of type $A$ while exactly one exists. Flag the
start if the walk reaches $h$ vertices. At each step the previously
tested vertices are descendants on the walk or off-path vertices
known to be non-$A$. With two fresh parents the chance to continue
is $2a(1-a)\le a$, with one it is at most $a$, and with none it
is zero. The flag probability is at most $a^h$. This argument uses
the walk's own history, without conditioning on (*).

Retain all vertices with positive score. An old unretained gate
cannot have a newly removed parent, since all users of such a
parent were in $C_0$. Its expansion still costs at most $h^2$ pins.
A newly removed gate starts a backwards chain of at most $h-1$
such gates. The chain has at most $h$ incoming wires from outside
it. Each costs at most $h^2$ pins, including any primary or forced
boundary. A retained root therefore uses at most $2h^3\le r$ pins.
Each signed term in the score is a decision tree of $O(h^2)$ probes.
Conditional expectation works on their sum exactly as before.
All extra costs are exponentially small in $h$.
\qed
\end{proof}

\subsection{Bridging Late Gates}\label{sec:bridges}

Consider a transition $v\in C_0$ with two users $x,y$. The preceding
rule needs both users to be transitions. Now suppose $x$ is late
and every user of $x$ is a transition. Substituting $v$ can change
the expansion of $x$, but this change stops at those transitions
unless we also remove them. Repeating this operation can create a
branching region. We need to bound both the size of that region
and the frequency of the additional substitutions.

\begin{theorem}[One intervening gate]\label{thm:bridge}
For an eligible DAG of indegree at most two and unrestricted
outdegree, a deterministic structural cover can retain at most
\[
 \left(0.2999421372728+O\left(\frac{\log^2 r}{r}\right)\right)g
\]
eligible roots, in time $\poly(G,r)2^{O(r)}$.
\end{theorem}

Split type $S$ into a marked and an ordinary part. Sample one
type at each vertex independently, according to
\[
 \begin{array}{c|cccc}
   \text{type}& A&B&S_*&S\setminus S_*\\\hline
   \text{probability}&a=.5005&b=.216&t=.033&s-t=.2505
 \end{array}
\]
Here $b$ is local to this proof. The coarse phase assignment is
unchanged. A \emph{bridge} is a non-good gate of type $B$ or
$S_*$ with at most three children, all of type $A$. All its
children necessarily belong to $C_0$. Write $E_v$ for the event
\begin{equation}\label{eq:bridge-rule}
 v\in C_0,\qquad d_v\le2,\qquad
 \text{each child is in }C_0\text{ or is a bridge}.
\end{equation}
The rule includes the earlier removals. We analyze it as a
single rule, so a gate receives at most one saving.

\paragraph{The size of the new region.}
Call the types $B,S_*$ collectively $T$. Before looking at
goodness, form the following auxiliary graph of backwards arcs.
From $A$ follow every $T$ parent, and also the $A$ parent if
there is exactly one. From $T$ follow every $A$ parent.
Ordinary unmarked $S$ gates have no arcs in this graph.
A transition has at most one $A$ parent. Two bridges cannot be
adjacent, since the children of a bridge have type $A$.
Thus the graph covers all backwards steps within the region of
removed transitions and intervening bridges.

\begin{lemma}[Counting shortest paths]\label{lem:shortest}
From any fixed start the expected number of reachable vertices,
including the start, is at most $2505$.
\end{lemma}
\begin{proof}
Count a superset of shortest paths. For each proposed path, expose
only the types on that path and, on each $A$-to-$A$ step, the
fact that the other parent, if present, is non-$A$. Call these
other parents side vertices. Forbid visiting an earlier side
vertex later on the path. Indeed, if it is visited it must be
of type $T$, and the earlier $A$ had a direct arc to it. This
would shorten the path strictly. In particular every shortest
path obeys the prohibition.

Give an endpoint of type $A$ weight one and one of type $T$
weight $w=1.002$. For an ordinary $S$ start use weight one.
Condition on a single allowed prefix, without requiring that
it is shortest. No parent can be an earlier path vertex by
acyclicity. Past side vertices are unavailable as next vertices.
All other parents are fresh. At $A$ the expected number of
$A$ extensions is at most $\max(2a(1-a),a)=a$, treating a
missing or previously exposed side parent as non-$A$. For a
$T$ extension there is no sibling test. At $T$ there are at
most two fresh candidates of type $A$. Hence for $\theta=.9996$,
\[
 a+2(b+t)w=.999496\le\theta,\qquad 2a\le\theta w .
\]
The expectation here sums over prospective extensions of one
prefix. It never conditions on observations used to count a
different extension. By linearity the expected weight at length
$j$ is at most $w\theta^j$. Each reachable vertex has at least
one shortest path and weight at least one. Sum the series to
obtain $w/(1-\theta)=2505$.
\qed
\end{proof}

\paragraph{The saving before truncation.}
Retain the notation $c,\delta_v,\epsilon_v,u$ from the preceding
subsection, in particular $c=.3179821372728$ and $u=1-m$.
Set
\[
 \begin{aligned}
 z_*&=.01804, & L_d&=z_*+.023(2-d),\\
 R(x)&=.07x+.15(x-.03)_+, & H(x)&=x-R(x).
 \end{aligned}
\]
The function $R$ is a reserve for a gate's own removal probability.
The remaining amount $H$ pays for losses at its parents.
In this proof $L_d$ is a target saving, unrelated to gadget length.

\begin{lemma}[Aggregate saving]\label{lem:saving}
The rule~\eqref{eq:bridge-rule} satisfies
$\sum_v\Pr[E_v]\ge z_*g-\sum_v\delta_v$.
\end{lemma}
\begin{proof}
We show how to pay for each positive shortfall from $L_{d_v}$
using the local reserve $R(\delta_v)$, charges
to children totaling at most $H(\delta_x)$ at each child $x$,
and $.0024(d_x-2)_+$ per incoming arc of $x$.
For $d\ge3$, $-L_d\ge2\cdot.0024(d-2)$. Thus the negative
targets cover the third source. We make no removal claim for
those vertices. Finally $\sum_v L_{d_v}\ge z_*g$ by the degree sum.

\paragraph{Zero or one child and missing inputs.}
With no children, $\Pr[E_v]=c-\delta_v$. With one child $x$
and another parent $w$ of $x$, just require $x\in C_0$.
Condition on $v,x$ both having type $A$. The other parent cannot
descend from $v$. The two required non-goodness events are
decreasing, giving the lower bound
$(c-\delta_v)a(u-\epsilon_w)$. Use the local reserve and charge
$.106\epsilon_w$ to $x$. The required scalar inequalities are
\[
 c-d+R(d)\ge L_0,\qquad
 (c-d)a(u-e)+R(d)+.106e\ge L_1 .
\]
Check $d\in\{0,.03,c\}$ and $e\in\{0,u\}$, since the expressions
are bilinear on each rectangle. At either positive outdegree
under consideration, if a child has no other parent, charge the
full target to one such child and stop. Its $\delta_x$ is at
least $am(1-m)$ by the one-parent formula.

\paragraph{Two children.}
Write $x,y$ in topological order and $l,w$ for their respective
other parents. There is no path from $v$ to $l$. If $w=x$ we
have a triangle, and charge $z_*$ to $y$ without requiring any
saving. Otherwise put $f_i=a^{d_i}$ for $d_i\le3$ and $f_i=0$
for $d_i>3$. This is the probability factor for forcing all
children of a prospective bridge to type $A$.

Write $U_1=u-\epsilon_l$, and let $U_2$ be the probability
that $w$ is non-good when $x$ is forced to type $A$. Forcing
$v$ as well has no further effect on $w$, since any path
from $v$ to $w$ must pass through $x$. Set $J=0$ if $x$ is
a parent of $w$, and $J=b$ otherwise. We have
\begin{equation}\label{eq:bridge-mass}
\begin{aligned}
 \Pr[E_v]\ge(c-\delta_v)\big[
 &aU_1\{aU_2+f_y(b+tU_2)\}\\
 &+f_x(b+tU_1)\{aJ+f_y(b+tJ)\}\big].
\end{aligned}
\end{equation}
To verify this inequality, first force $v$ to type $A$.
The first line uses $x$ of type $A$ with $l$ non-good. The
second uses $x$ as a bridge, either $B$ or marked $S$ with $l$
non-good. In each line $y$ is either a transition or a bridge
with the analogous alternatives. When $x$ is a bridge, forcing
its users may force $w$ to type $A$. If $w$ is not forced, its
own type $B$ suffices for non-goodness. This gives $J$. When
both are bridges, a common user need only be forced once, so the
product of the two forcing factors is conservative. No user of
$y$ can be an ancestor of either other parent. Once the required
types are fixed, all remaining non-goodness events, including
the failure of the parent test at $v$, are decreasing on a product
space. Positive correlation lower bounds their intersection by
the product, even for coincident other parents. The alternatives
for $x,y$ have disjoint types. This proves~\eqref{eq:bridge-mass}.

\paragraph{Three distances.}
Use $T_0=a+sm$, $\xi=T_0-m>0$, $\gamma_0=sm$, and
$D_0=am\xi$. Distance refers to a shortest forward path from $x$
to $w$, with infinity allowed.
\begin{itemize}
\item At distance one, call the configuration a diamond.
Let $g^+=1-U_2$ and $e^+=g^+-T_0\ge0$. Indeed, if $w$ has
another parent, its goodness probability after forcing $x$ is
at least $m$. With a missing parent take that probability to be one.
\item At distance two use
$U_2\ge(u-e_1-\epsilon_w)_+$ with
$e_1=su(2sp-s^2)$.
A change requires $x$ originally non-good, $w$ of type $S$
and at least one parent of $w$ changing. If both parents descend
from $x$, at least one must be $S$ and neither may be $B$.
Their fresh types satisfy this with probability $2sp-s^2$.
With just one such parent the probability is at most $s$.
All the types used in these upper bounds are strictly downstream
of $x$ and independent of its original goodness.
\item At distance at least three use
$U_2\ge(u-e_2-\epsilon_w)_+$ with
$e_2=2s^2(2s-s^2)u$.
A change requires an $S$ at $w$, an $S$ at a changing parent
and an $S$ at one of that parent's changing parents. For each
of two choices of the middle vertex, only strict descendants of
$x$ need be counted. A union bound gives the expression, also
when the two branches meet.
\end{itemize}

\begin{table}[t]
\centering
\caption{Lower estimates before deductions. Replace $U_1$ by $u$,
$f_x,f_y$ by $a^2$ and $\delta_v$ by zero in~\eqref{eq:bridge-mass}.
Numbers in the last column are rounded down.}\label{tab:mass}
\begin{tabular}{@{}lccc@{}}
\toprule
Distance & Reference $U_2$ & $J$ & Reference probability\\
\midrule
One & $1-T_0$ & $0$ & .01492826\\
Two & $u-e_1$ & $b$ & .01779705\\
At least three & $u-e_2$ & $b$ & .01811487\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Deductions.}
The last row of Table~\ref{tab:mass} exceeds the target.
For the first two rows charge respectively $.003112$ and
$.000243$ to $y$ for the difference from $z_*$.
Charge $.042\epsilon_l$ to $x$ and $.042\epsilon_w$ to $y$,
replacing the latter charge by $.042e^+$ in a diamond.
The local reserve pays for $\delta_v$. To check these deductions
clip the factors $f_i$ above at $a^2$ and let
$Q_0=au+a^2(b+tu)$. In moving downwards from the reference
probabilities the absolute partial derivatives with respect to
$\delta_v$, either $U_i$, and either $f_i$ are bounded by
\[
 Q_0^2<.07,\qquad c Q_0(a+a^2t)<.042,\qquad c Q_0(b+tu),
\]
respectively. Each decrease in $f_i$ is at most
$\max(a^2-a^3,a^2/2)(d_i-2)_+$. Multiplying gives at most
$.0024(d_i-2)_+$ as promised. The bounds also hold after clipping
a negative estimate for $U_i$ to zero.

\paragraph{Balancing incoming charges.}
We check that $H(\delta_y)$ covers all charges to a child $y$
apart from the degree payment. Ordinary charges from both parents
together cost at most $k\delta_y$ by~\eqref{eq:excess}, with
$k=.106/(am)<.351$. A missing input costs at most $L_1$ and
$L_1<.78am(1-m)$. A special charge for a triangle, diamond or
distance two can occur on only one incoming arc, because the
charging parent is a strict ancestor of the other parent.
Any opposite ordinary charge is at most $.106\epsilon_v$.

Condition on $v$ good. Then $x$ is good with probability at
least $T_0$, by positive correlation of the two parents.
Along a further arc a conditional lower bound $m+\rho$ propagates
to at least $m+sm\rho$. For precision, when conditioning on an
increasing event one cannot simply assume positive correlation.
Here all vertices on the chosen path are descendants of $v$.
One may instead force $v$ to type $A$ throughout the downstream
calculation. This fixes its goodness and leaves a product space.
The true conditional law dominates this calculation for increasing
downstream events, since the remaining ancestor types conditioned
on goodness of $v$ dominate their original law. This follows by
positive correlation, after averaging over the type of $v$.
Thus one can apply the propagation argument entirely in the
forced product space.

In a triangle this gives $\delta_y\ge D_0+am\epsilon_v$.
At distance two it gives $\delta_y\ge\gamma_0^2D_0$.
In a diamond we have the stronger estimate
\begin{equation}\label{eq:diamond}
 \delta_y\ge\gamma_0 D_0+am\epsilon_v+amT_0e^+ .
\end{equation}
Indeed, let $q^+$ be the probability that the other parent of
$w$ is good with $x$ forced good, using one for a missing parent.
Then $g^+=a+sq^+$. With $v$ forced good the event that $x$
is good and the event that this other parent is good with $x$
forced good are increasing. On the first event the forced and
actual values for this other parent agree. Their joint probability
is at least $T_0q^+$, since forcing $v$ can only help. Hence
$\Pr[w\text{ good}\mid v\text{ good}]\ge a+sT_0 q^+
\ge m+\gamma_0\xi+T_0e^+$. Multiply by $ag_v$ and subtract
$am^2$ to get~\eqref{eq:diamond}.

The triangle and diamond costs are therefore bounded by
$P+k(\delta_y-F)$ for $(P,F)=(z_*,D_0)$ and
$(.003112,\gamma_0D_0)$ respectively, using $.042\le .106T_0$.
In both cases $P\le H(F)$ and both slopes of $H$ exceed $k$.
At distance two, all costs are bounded by
$(k+.000243/(\gamma_0^2D_0))\delta_y<.78\delta_y$.
This completes the accounting and proves the lemma.
\qed
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bridge}]
Use the original three charges of Lemma~\ref{lem:phase} with cutoff
$h$. Subtract one for~\eqref{eq:bridge-rule} only upon a witnessed
parent-test failure for $v$ and every child requiring one.
A $B$ bridge needs no such test. Each of at most three tests
times out with probability at most $p^h$. The local score remains
nonnegative because the witness for $v$ implies its initial charge.
Add one flag at a start if the backwards exploration of
Lemma~\ref{lem:shortest} reaches $l$ distinct vertices. Markov's
inequality bounds its probability by $2505/l$. Retain precisely
the vertices with positive final score.

A newly removed transition has only transitions or bridges as
children. Its intervening bridges have only transitions as children.
Every old unretained vertex outside these two sets therefore
keeps its original bound of $h^2$ pins. From an unretained
vertex inside, the new part of the backwards expansion lies in
the auxiliary reachable set, so contains fewer than $l$ vertices.
Its connected expansion has at most $l$ external inputs. Each
costs at most $h^2$ pins. Hence $2lh^2\le r$ suffices.

The signed score uses $O(h^2+l)$ probes per local test, including
the constant number of grandchildren checked for a bridge.
Take $l=\fl{r/(2h^2)}$ and try every integer
$1\le h\le\fl{\sqrt{r/2}}$, retaining the cheapest valid cover.
The choice $h=\Theta(\log r)$ with sufficiently large constant
makes the original exponential tails and $3p^h$ at most $O(1/r)$.
It gives $2505/l=O(\log^2 r/r)$. Conditional expectation on each
signed sum is deterministic as before, splitting $S$ into the
two rational subtypes whenever a type is first queried. By
Lemma~\ref{lem:saving} the leading term is $c-z_*=.2999421372728$.
\qed
\end{proof}

\subsection{Sub-Quarter Join Criterion}\label{sec:joins}

Removing an output root can leave a long chain of gates that
each have only one remaining gate parent. A chain can introduce
many distinct primary inputs, so simply contracting it may
violate the pin budget. The following construction pays for such
chains separately.

\begin{corollary}[Counting two-parent gates]\label{cor:joins}
Let $H$ be any additional set of eligible vertices fixed as roots.
In the graph induced by the other eligible vertices let $j(H)$
count vertices with two distinct parents. With $c_*=.2999421372728$
one can deterministically retain at most
\[
 |H|+c_* j(H)+O\left(g\,\frac{\log r}{\sqrt r}\right)
\]
eligible roots, including $H$, in $\poly(G,r)2^{O(r)}$ time
given $H$. In particular, if $j(\varnothing)\le5g/6$, the leading
coefficient is at most $.249951781061$.
\end{corollary}
\begin{proof}
Call the two-parent vertices joins. Form a simple graph on the
joins alone. From each incoming arm of a join, follow the unique
remaining parent through nonjoins until the first join or the
end of the arm. In the former case add a parent arc from that
join. Merge duplicates. The resulting graph still has indegree
at most two. All these operations are on the graph after removing
$H$ and the forced roots.

We need the number of expanded joins, since two equal pins in
the contracted graph can hide different original paths.
Use the proof of Theorem~\ref{thm:bridge} on this graph with
parameters $h,l$. Starting at any unretained join there are at
most $4lh^2$ reachable joins by backwards paths of unretained
joins. Indeed, outside the removed transitions and intervening
bridges, there are fewer than $h$ late vertices, with at most
$h$ entering early cones of size at most $h$ each. This also
bounds a purely early start. The added region, if present, has
fewer than $l$ vertices and at most $l$ entering arms. It cannot
be reentered after leaving it along an unretained path, by the
child condition in~\eqref{eq:bridge-rule}. These bounds count
vertices even when the external pin count is much smaller.

In the nonjoin subgraph give each source height zero and increase
height by one from the unique parent. Retain a least frequent
height residue modulo $k$. This costs at most $(g-|H|-j(H))/k$.
There are fewer than $k$ consecutive unretained nonjoins on
any path. Expand a retained root, including a forced root, in
the original graph. Its two arms reach at most two initial
unretained joins, so at most $J=8lh^2$ distinct unretained joins
in all. Each of the root and these joins starts at most two
nonjoin chains. The expansion has at most
$1+J+2(1+J)(k-1)$ vertices and at most one more pin.
This argument also covers an expansion with no joins.

Choose $h=\Theta(\log r)$ large enough for the exponential
terms, and $k=l=\fl{\sqrt r/(8h)}$ for sufficiently large $r$.
Then $2(1+8lh^2)k\le r$ and both $1/l$ and $1/k$ are
$O(\log r/\sqrt r)$. The join charges are at most
$(c_*+O(1/l))j(H)$. One can enumerate all feasible triples under
this pin inequality and keep the cheapest result, falling back
to the original circuit for small $r$. The probe bound is still
$O(h^2+l)=O(r)$. Multiplying $c_*$ by $5/6$ gives the claim.
\qed
\end{proof}

\paragraph{Choosing extra roots.}
Sweep the eligible vertices in topological order. Retain a vertex
if deleting it removes at least four current joins, counting
itself if applicable. The gain is the indicator of being a join
plus the number of current join children. Each such step decreases
$|H|+c_* j(H)$ by at least $4c_*-1$. Gains never increase.
This criterion alone cannot guarantee a quarter on general DAGs.
For example, let vertex $i$ use $i-1$ and $i-2$ after two initial
vertices. There are $g-O(1)$ joins and each deletion removes at
most three. Thus even the best $H$ for this expression is empty,
since $1-3c_*>0$. This is a limitation of the expression. The
example itself admits very cheap cuts across consecutive pairs.

\subsection{Finite-Round Diagnostic}\label{sec:iterated}
One can apply the contraction of Corollary~\ref{cor:joins}
repeatedly and use the faster finite cutoff of
Theorem~\ref{thm:bridge} on the residual graph. Use height
spacing $k$ at every round. The path lifting rule of
Section~\ref{sec:quarter} applies with $U_0$ empty.

\paragraph{A computable sufficient condition.}
For diagnostics one can keep the uncut arm links in subsequent
graphs even where the height cuts block those arms. The resulting
graph is a supergraph of the required one, and every original
uncut path still projects to a path. For $s$ fixed rounds let $h$
be the total chosen roots before height cuts and $m_s$ the
residual size. We obtain
\begin{equation}\label{eq:iterated}
 h+c_*m_s+o(g)
\end{equation}
as an upper bound on eligible roots as $r\to\infty$, uniformly
over the graphs. In fact use the proof of
Theorem~\ref{thm:bridge} on the residual with both exploration
cutoffs $k$. Its unretained paths have at most $4k^3$ vertices
by the cone count of Corollary~\ref{cor:joins}, at cost
$(c_*+O(1/k))m_s$. Choose the largest $k$ with
$k^s(4k^3+1)\le\fl{\log_2 r}$. The height cuts together cost
at most $g/k$. A retained root with uncut paths of at most
$\fl{\log_2 r}-1$ vertices below it has at most $r$ input pins
by binary expansion. This also covers forced roots.
The diagnostics use this supergraph convention.
In particular $g-4h-m_s\ge(4c_*-1)m_s$ suffices for a
quarter leading coefficient. In the lag-one, lag-two example
of Corollary~\ref{cor:joins}, deleting the first two sources
by suppression alone takes two joins out of consideration per
round up to boundary effects. There is a better choice.
Retain two consecutive roots every $b$ positions. The remaining
segments have length below $b$ and the cover rate tends to
zero as $b$ grows within the pin budget.

\subsection{Limiting Structural Constant}\label{app:limit}

Here we relate optimal covers to path hitting without a constant
factor loss. The order of limits matters. For a nonempty finite
DAG $H$ with indegree at most two let $\tau_t(H)$ be the minimum
number of vertices meeting all directed paths of $t$ vertices.
For a live circuit $C$ let $K_r(C)$ be the minimum number of
roots in a structural cover of arity $r$, before terminal copies.
Set
\[
 \rho_t=\sup_H\frac{\tau_t(H)}{|H|},\qquad
 \alpha_r=\limsup_{G\to\infty}
 \max_{\substack{|C|=G\\\text{one output}}}\frac{K_r(C)}G .
\]
Both sequences are nonincreasing. Here we may use arbitrarily
large circuits for each fixed $r$.

\begin{proposition}[Limiting rate]
For $t>r\ge2$ and $0<p<1$, put
$\delta=\binom{t+r}{r}\Pr[\operatorname{Bin}(t,p)\le r]$.
Then
\[
 \frac{\rho_{2t}-\delta}{1+p+1/t}
 \le\alpha_r\le\rho_{\fl{\log_2 r}} .
\]
The resulting limits satisfy
$1/16\le\lim_t\rho_t=\lim_r\alpha_r\le1/4$ by
Theorem~\ref{thm:quarter} and the lower bound above.
\end{proposition}
\begin{proof}
For the upper bound hit every path of $b=\fl{\log_2 r}$ vertices
and retain the output. Each expanded LUT has at most $b$ levels
including its root, hence at most $2^b$ pins. The output adds at
most one root.

For the reverse direction take any $H$ on $m$ vertices and set
$d=\tau_{2t}(H)/m$. Assume $d>\delta$. Disjoint copies make $m$
arbitrarily large without changing $d$. Peel sinks as in
Theorem~\ref{thm:hard}, stopping before a round with at most
$m/t$ sinks among the first $t$ rounds. For the remaining graph
$H'$, $\tau_t(H')\ge dm$. Indeed, at most $t-1$ vertices
disappear from the end of any original $2t$-vertex path.

Mark each surviving vertex with probability $p$ and use the same
one-output construction. Write $U$ for the marked set. A start
is bad if some backward search with at most $r$ skips and $t$
acceptances has at most $r$ marks among the acceptances. Let
$B$ denote the bad starts. Each of at most $\binom{t+r}{r}$
transcripts per start determines a fixed set of $t$ vertices
independent of the marks. Thus $\mathbb E|B|\le\delta m$.
For $c=(d-\delta)/(1+p+1/t)$ choose marks satisfying
\[
 |B|+c|U|\le(\delta+cp)m .
\]
Such a choice exists by averaging. The circuit uses
$G\le m+m/t+|U|$ gates, supplying missing inputs by primary wires.
All original vertices are live because all sink exports reach
the output.

Project the roots of any cover onto original vertices. By the
cut argument of Theorem~\ref{thm:hard}, a $t$-vertex path avoiding
the projection has a bad endpoint. Thus the projection together
with $B$ hits every such path, and
\[
 K_r(C)\ge dm-|B|\ge c(m+m/t+|U|)\ge cG.
\]
Since $c>0$ these sizes are unbounded. Take the supremum over $H$.

Finally, set $t=r^2$ and $p=r^{-1/2}$. The binomial tail is at
most $\exp(-r^{3/2}/8)$ for all large $r$. The transcript factor
is $\exp(O(r\log r))$, so $\delta=o(1)$. This proves the equality.
Theorem~\ref{thm:quarter} gives the upper endpoint. The harmonic
graphs in Theorem~\ref{thm:hard} after binary expansion require
at least $(1/16-o(1))$ of their vertices to meet all
$\ceil{(\log m)^4}$-vertex paths. These paths are eventually
longer than any fixed $t$, proving the lower endpoint.
\qed
\end{proof}

\paragraph{A tight comparison for Rank and Band alone.}
Let $s$ be the smallest odd integer at least $\fl{\log_2 r}$.
For $m\ge2s+2$, let $v_i$ read $v_{i-1}$ and $v_{i-s}$.
Supply nonpositive positions with initial wires, using a separate
first input if desired. Force only $v_m$. At each eligible
gate the positive supports of the gate predecessors coincide by
induction, since both lags are odd. Thus Rank with index ties
alternates the first and second blocks of $k$ plans. The last
of the $2k+1$ plans never eliminates a gate. The best plan keeps
$m-\ceil{(m-1)/2}=\ceil{m/2}$ gates. Every band shift keeps
at least $m-s$ gates. In contrast, evaluating the chain on each
assignment to its at most $s+1\le r$ initial inputs constructs
a single LUT in $O(m2^r)$ time. Multiple disjoint lanes give
the same separation with negligible depth and port overhead.

\paragraph{Exact checks.}
In the upper proof all decimals in the assignment law and in
$F$ are rationals. It suffices to check $1\le k\le4$,
$0\le i\le3$ since the last rows stabilize and $pi+a\le i$
extends to $i>3$. The smallest slack $F(k,i)-au-sv$ on this
grid is $0.0000513$.
For the lower proof, truncating the exponential at odd degree
41 bounds $e^{-21/4}$ from below. This gives $M(t)<0.024272917$.
The script bounds logarithms with
\[
 \ln x=2\sum_{j=0}^{J-1}\frac{z^{2j+1}}{2j+1}+R,\quad
 z=\frac{x-1}{x+1},\qquad
 0\le R\le\frac{2z^{2J+1}}{(2J+1)(1-z^2)}
\]
for $x>1$ and $J=360$. Substitution gives an exponent below
$-0.00590277$ before the vanishing terms. These estimates concern
the limiting coefficients. They do not give small finite
thresholds for the asymptotic bounds.

\section{Deferred Proofs for Auxiliary Calls, Parameters, Offline Sharing}\label{app:proofs}

\subsection{Proof of Lemma~\ref{lem:batches}}

\begin{proof}[Proof of Lemma~\ref{lem:batches}]
The simulator fixes all prescribed corrupted record shares by uniform
sampling. It extracts the corrupted bits in the producer batch.
Prior to these inputs being fixed, only independent shares and
input-independent public coins can be exposed. Any honest party missing
a required producer field withholds its contributions to dependent
calls. In a consumer call the simulator knows the net changes to the
corrupted shares, so it knows whether the comparison rule fails.
For an unchanged call the result is a projection of the latent
preparation with the same records and fresh private coins.
In particular, one may sample all corrupted input-digest summand
shares separately and use their sum in \eqref{eq:simulate}. The
summands reveal no more about $k_i$ than uniform shares.

Sample the full latent preparation and suppress the fields and
messages excluded by these rules. For a suppressed check or disabled
garbler, reject the dependent port. If one honest garbler fails
to participate, no check requiring all garblers can accept. Other
honest senders may still have sent messages. Their distribution is
covered by the same latent simulation, with the missing garbler's
message erased. For honest garblers internally emulated in the
one-honest reduction, the simulator follows the delivery schedule
of their own fields. Honest clients' masks are never supplied to
the emulated garbler roles. The final comparison checks depend only
on known changes, delivery and equality with the prescribed candidates.
The adversary can schedule calls within a batch, since all responses
are defined by this joint experiment. This proves the composition
claim for the external application, without presuming atomic delivery
of all setup outputs.

The number of producer, consumer and check calls is linear in
$\dd+M+1$. The number of records per call is bounded by a constant.
A layer uses $O(rL^2)$ prepared products, $S$ polynomial-size reader
blocks and polynomial-size encryption and switch data. It never
scans a level. An input or output call computes at most one indexed
generator bit and a polynomial-size local map. Field checks, lifts,
hashing a unit vector and secret sharing have bounded circuit size.
This proves the count.
\qed
\end{proof}

\subsection{Distinguishing Loss Bound}\label{sec:loss}

The following accounting specifies which assumptions enter the
two applications of key erasure. Write $\epsilon_R$ for the largest
advantage of the Ring-LWE reductions in Section~\ref{sec:security},
including the independent-sample key test. Let $\epsilon_E$ be the
corresponding advantage for HE encryption of a list of $\lambda+1$
elements, and $\epsilon_P$ the advantage against the indexed generator.
All these quantities are for the indicated polynomial-time reductions,
with auxiliary input. Define
\[
 \mathcal L=\dd\left[
 \left(1+2(r-1)+\sum_{i=1}^S(1+m_iL)\right)\epsilon_R+
 \epsilon_E\right].
\]
There are three record checks per layer, three per input, one
for the constant, two per output during setup and one per output
during authentication. Public hash bases are checked by agreement.
Thus $J\le 3\dd+3M+1$. If $\epsilon_{\rm aux}$ bounds the sum
of the implementation errors over the bounded calls, one upper
bound on distinguishing advantage is
\begin{equation}\label{eq:loss}
\begin{aligned}
 &\epsilon_{\rm aux}+J2^{1-\lambda}
 +\delta_{\rm lift}+\Gamma/\sigma+2\mathcal L\\
 &\qquad{}+\epsilon_P+\epsilon_R+
 \mo\left((2B_e+1)/q\right)^{NL}.
\end{aligned}
\end{equation}
The factor two pays for erasure first in the guessing experiment
and again in the privacy experiment. In particular the event in
the first use can depend on the terminal key. The second experiment
needs only equality with prescribed labels. The two erasures have
the same reduction counts. The $\epsilon_R$ outside $\mathcal L$
pays for one list test, using the same fresh samples for every
guess. Honest recovery is analyzed separately by
Lemma~\ref{lem:packet}. The $Rn/g_0$ term bounds a failure of
ordinary reconstruction and is unnecessary when coupling just
the honest transmissions under \eqref{eq:simulate}.

\subsection{Proof of Lemma~\ref{lem:err}}

\begin{proof}[Proof of Lemma~\ref{lem:err}]
Set $\rho=NWLU$ and $H=\rho^\gamma$. For a subtree with $j$
leaves the digest norm is at most $T_j=N^{j-1}H^{2j-1}$ by the
recursion $T_{i+j}=NH T_iT_j$. For sufficiently large $N$,
$NH\le U^{\gamma+1}$, $\beta\le U^2$ and $T_j\le U^A$ for $j\le r$.
The weight at any point is a product of coordinates of digests
on disjoint subtrees, times bits. Together with the subtree being
read, the number of leaves is at most $r$. A product of $h$ digest
coordinates covering $j$ leaves has norm at most
$N^{j-1}H^{2j-h}$, by $h-1$ ring multiplications. Expanding a
digest into the tensor of its two children costs no more than the
same bound with one compression removed. Along that fold tree the
intermediate amplification is at most $H$. In a wire tree the
leaf preimage is binary, so the weighted tree likewise fits the
bound. Consequently $U^A$ suffices for every reader preimage,
including internal levels of a traversal.

For a fixed signed translation $sx$, a uniform offset wraps in
a given lifted coefficient with probability at most
$\norm{sx}/p$. The prescribed clear digests are independent of
the offsets. The constant label is uniform before its public
release, and is charged once. A union bound gives
\begin{equation}\label{eq:lift}
 \delta_{\rm lift}\le
 \frac{NB_s}{p}\big(\mi+1+
 N\dd L((r+1)H+\sum_{v\in\mathcal I}T_{|v|})\big),
\end{equation}
where $\mathcal I$ contains the non-root internal nodes of one
product tree and $|v|$ counts leaves. This is at most
$\poly(N)U^{-2}$ for a fixed polynomial-size family.

Every product starts with error at most
$N^2 B_e U^A(2p+U^A)\le U^{2A+3}$ eventually.
A reader step contributes at most $NmU^A n B_0\le U^{A+2}$
in addition to the input error times $\beta$. Thus the terminal
read error $E_R$ is at most $U^{2A+2S+4}$, by summing the $S$
fresh terms and bounding $S+1\le U$. This absorbs all repeated
ring factors \emph{before} taking $S$ powers. The signed expansions
of the indicators have $3^r$ terms in total. Only the selected
ciphertext contributes its own decryption error. Hence
\[
 E_g\le E_{\he}+3^r NLU E_R,\qquad
 E_s\le NH(LU E_g+B_e).
\]
The second bound follows from linear append followed by a switch.
It also covers the initial switch. An internal digest before refresh
has error at most $H U^{2A+3}$. The contraction digits for $\Delta$
or $\Delta 2^j$ are scalar constants. Summing errors over all
coefficients and all packs gives
\begin{equation}\label{eq:gamma}
 \Gamma\le LU\left((K+N\mo)E_g+
 N\dd L\big((r+1)E_s+(r-2)HU^{2A+3}\big)\right).
\end{equation}
Since $3^r$ is polynomial, $E_{\he}\le U^{2d_{\he}}$, and
$NH\le U^{\gamma+1}$, the right-hand side is at most
$U^{2A+2S+2d_{\he}+\gamma+12}$ eventually.
The margin in $\Delta$ pays for $2^\ell$, and
$Rn/2^\ell\le2^{-\kappa-3}$. All three errors are negligible.
\qed
\end{proof}

\subsection{Proof of Theorem~\ref{thm:all-offline}}

\begin{proof}[Proof of Theorem~\ref{thm:all-offline}]
Replace the expansions on honest--honest edges by independent
uniform vectors. These seeds never enter another field or
the external outputs. For each position the signed incidence
map on a tree spanning the honest vertices is a bijection onto
the zero-sum vectors over $\Z_m$. This follows by successively
solving the edge at a leaf, without dividing in the ring.
Conditional on the corrupted view and the honest sum, the honest
words are therefore uniform over that sum. A single honest
vertex needs no edge. Corrupted endpoints can change their local
uses of seeds but have no influence on the prescribed masks at
other endpoints.

For a fixed $D_i$ replace the corrupted signed-share view by
its law at $D_i=0$. When party $n$ is honest these views agree.
Otherwise fix all sampler coins except one honest
$d_{hi}$ with $h<n$. The last signed share is a translated
interval of length $H_0$. Its distance is at most
$D_i/H_0$. This replacement is made in the marginal corrupted
view \emph{after} expressing the honest outputs by their uniform
conditional law. Keep the true $D_i$ in the formula for the sum.
Other honest signed shares have no separate external use.

Sample the corrupted setup shares and incident seeds. Use
the signed view at zero. Program corrupted words as their
prescribed $B_{hi}+d_{hi}+P_{hi}$. By~\eqref{eq:carry-id} the
ideal sum of honest words then exceeds the real conditional
sum by $c_i$. With the replaced view, $D_i$ is fresh independent
uniform noise for this comparison. A translated-interval bound
costs at most $(n-1)/T$ per position. The distribution given
the sum already agrees. This also handles zero corrupted garblers.
All other external shares have fresh additive sharings, with
the only shared shift appearing once as an external field.
Missing fields and selective suppression are projections of the
latent experiment. Finally the net noise in the honest execution
is $D_i-c_i$, giving the stated rounding estimate.
\qed
\end{proof}

\subsection{Single-Opening Security}

\paragraph{Central privacy and authentication.}
Consider a fixed public circuit. Allow one input selection after
public setup and before the core or honest core shares are opened.
Only the selected input labels, the core and the requested decoding
masks are disclosed, with at most one candidate check per output.
For the usual garbling privacy experiment all decoding masks can
be supplied to the evaluator and the simulator receives the output.
For the client-only application reveal only the masks at corrupted
ports. The ordinary label keys and unselected labels stay private.

The central object has the same single-evaluation simulation as
Section~\ref{sec:security}, with the following replacement of the
core. In the prescribed-state computation let $l_i^*=v_i+x_i$,
with $x_i$ the intended increment in~\eqref{eq:coupling}. Simulate
\begin{equation}\label{eq:central-guard}
 \widetilde W_i=
 \fl{[Y_{E,i}]_q/\sigma}-g_0 l_i^*+D_i\bmod m .
\end{equation}
Subtracting~\eqref{eq:dither} leaves just a possible crossing
of a $\sigma$ boundary by $\nu_i$. Before the single selection
the shift has not been opened. The loss is at most
$\delta_{\rm lift}+\Gamma/\sigma$. The intended input, refresh
and output labels are uniform translations of independent offsets.
The lift bound applies conditional on the public fields that
precede selection, except for the constant label, whose single
bad-lift event is charged unconditionally. The fresh offsets of
every other coordinate remain hidden at selection. The same
reasoning allows a proper set of prescribed uniform share bundles
to be seen first in an ordinary sharing of the central object.
No guarantee is needed for selecting an input after reconstructing
the core.

Now run the two erasures and the list test of
Section~\ref{sec:security}. Equation~\eqref{eq:central-guard}
depends only on the quantities available there and independent
$D_i$. In the last game of the privacy proof choose independent
masked wires and prescribe output masks using the known output
where disclosed. For arbitrary port ownership use the client
simulator of Section~\ref{sec:security}. The proof never simulates
both input labels for the evaluator. The case where a layer call
generates grouped public rows follows by projecting the central
reader and applying~\eqref{eq:reexpand} with one aggregate source,
one aggregate target and a single rounding of each anchor.
Its noise is bounded by Theorem~\ref{thm:anchors}. No local
correction column needs private completion in this version.

\paragraph{Using the shares.}
If all senders follow the release procedure, each sends its
stored word vector and shift share once. The evaluator adds
componentwise. An untrusted sender may instead send arbitrary
words. The sharing theorem is not a certification of reconstruction.
For the active client application retain independent protected
records of the port key pairs and the authentication data during
the original setup. Use a bounded call per input to select one
label and a bounded call per output to test one candidate. These
records stay internal and are never in the evaluator's bundle.
They can be added in the sharing hybrid by independently sharing
the AMD triples of Section~\ref{sec:backend}. Any proper subset
of these extra shares is uniform even given the external fields.
Use the aggregate-change comparison of Lemma~\ref{lem:amd}.

For clarity, in the sharing hybrid the simulator obtains the
prescribed corrupted shares by its own sampling. For one honest
garbler the honest transmission is the central core minus these
prescribed shares, not minus the adversary's reported words.
Thus~\eqref{eq:central-guard} supplies the transmission in the
prescribed-state proof regardless of the received messages.
For the local construction the programmed corrupted $B_{hi}$
are computed from sampled short setup shares before local coins.
For the joint construction they also include the simulated short
signed shares and incident pads. Their dependence on public data
is computable in each erasure hybrid. The output checks can
therefore be replaced by equality as before. With only client
results external, the role-emulation argument of
Section~\ref{sec:security} applies. This last step does not
extend Theorem~\ref{thm:local-offline} to multiple honest
external share holders.

\paragraph{Implementing preparation.}
Use the producer and consumer batches of Section~\ref{sec:backend}
without client inputs. A producer shares the seed, the wire keys
and the shift as before. Input consumers need just the seed and
initial key records. Use separate independent randomness for
external key shares, protected records and internal lifted fields.
The common output key has a single external sharing from its
producer. The public fields consist only of those of the central
setup. Pair seeds and signed integers, when used, are fresh
random outputs of independent calls with no private inputs.
A party missing a mandatory field does not emit a bundle.
Simulate corrupted record shares by uniform sampling and suppress
failed outputs as in Lemma~\ref{lem:batches}. Each altered
record is rejected in the comparison game. Thus this implementation
adds the record-check losses and the sum of the bounded-call
implementation advantages, including the scalar samplers.
This is a selective-abort implementation with synchronous
deadlines, not an atomic delivery guarantee.

\begin{proof}[Proof of Corollary~\ref{cor:offline-cost}]
Take $T=2^{2\kappa}$, $H_0=2^{4\kappa}$ and
$g_0=2^{5\kappa}$. All statistical terms displayed above are
negligible for polynomial $R,n$. In the local regime
$g_0\le U$ eventually, so Lemma~\ref{lem:err} still applies,
using the new direct bound on $Rn/g_0$. Setup uses just
$O(\dd+M+1)$ bounded calls. Opening costs
$NQ+(b+5\kappa)R$, and $5\kappa/b=o(1)$.

For the joint regime let $P_s(\lambda,n)\ge1$ be a fixed
polynomial upper bound on the per-party charged cost of one
signed sampler in the OT hybrid, including delivery, using the
constant-round backend of Section~\ref{sec:cost}. This call
handles only $O(\kappa+\log n)$-bit integers, no large-ring
inputs or outputs, and a session index of length at most
$\lambda$ eventually. Thus $P_s$ is chosen \emph{before} the
large-ring parameters. Put
\[
 u=\ceil{\lambda^2(P_s(\lambda,n)+1)},\qquad U=2^u,\qquad
 N=2^{\ceil{4\log u}} .
\]
Use this $N$ for the ring, keep the mask generator's seed length
$\lambda$, and retain the definitions of $W,\gamma,S,A,p,\Delta$
from Section~\ref{sec:params}. In particular $b=(A+2)u$,
$Q=O(u\log\lambda)$ and $N$ is polynomial in $\lambda,n$.
Assume decisional Ring-LWE directly for this family with the
stated bounded secrets and errors. We have no reduction from
the smaller modulus family. The estimates of Lemma~\ref{lem:err}
use only polynomial ancillary factors dominated by $U$, polynomial
$3^r$, and $g_0\le U$. They all continue to hold.
The number of short calls can depend on $K$. Their charge is
\[
 R P_s\le K P_s/b+
 [N((2r-1)\dd L+\mo)+\dd]P_s .
\]
The first coefficient is at most $\lambda^{-2}$.
The second term and the pair-seed calls fit the additive
polynomial. The calls run in parallel. Pair expansion and local
maps cost polynomial time. This proves the bounds without
counting a per-pack secure call as free.
\qed
\end{proof}

In particular the general quarter bound carries over to
the sum of generation and opening.
No concrete break-even width follows for the larger parameter
family. The direct counts of Section~\ref{sec:experiments} refer
to different schedules and cannot be used to price this regime.

\paragraph{Arithmetic fixture.}
The supplement generates shares of both labels and of the
garbling before passing any bits to the selector. The two modes
of \texttt{offline.py} use the symmetric two-LUT example,
public grouped readers, a scalar terminal tag and three senders.
The local mode draws one noise per sender. The joint mode splits
one integer and uses ideal pair masks. In each mode eight fresh
sessions recovered all eight outputs, with one label selection
per session and a single aggregate core passed to evaluation.
The second selection is blocked by a local test flag.
This checks the arithmetic, including the toy tag variant.
It does not implement distributed enforcement of single use,
the protected calls, or the asymptotic parameter selection.

\section{Concrete-Cost Refinements}\label{app:concrete}

This appendix presents the concrete-cost refinements summarized in
Section~\ref{sec:concrete-summary}: removing evaluator-only reader
columns from bounded MPC calls, sharing prepared product arrays across
equal-size subtrees, replacing terminal ring labels with scalar tags,
pruning unused reader rows and columns using public addresses,
adapting reader schedules per input position, and generating $L$
gadget rows from $O(1)$ anchor samples.

\subsection{Private Completion}\label{sec:local}

Theorem~\ref{thm:main} allows the layer call to produce the whole
reader. In that interface a large fraction of the auxiliary output
consists of the columns $C_{ji}$ of \eqref{eq:reader}. They are used
only by $\Ev$. The following variant removes their generation from
the bounded calls. It is useful when nonlinear computation inside
a call is expensive. It does not reduce the principal coefficient
of Theorem~\ref{thm:main}.

\paragraph{Protocol change.}
The layer call still generates full uniform public $A_j$ matrices
and the common bases. It independently shares just the entry and
exit keys of its read chain over $\R_q$. The two endpoint keys are
the root product target and the HE key. Each garbler $h$ samples a
fresh small local key at each interior junction and uses it as the
target of one step and the source of the next. Denote its source
and target portions at a step by $s_h,t_h$. It draws fresh errors
and sends to the evaluator, concurrently with \eqref{eq:packet},
the high $Q-c$ bits of every coefficient of
\[
 Z_{hji}=(s_h A_j+F_{hj})b_i+e_{hji}-\ind{i=j}t_h\g .
\]
Use a public precision $0\le c<Q$ for each step.
After receiving these words the evaluator sets
$R_{hji}=2^c\fl{[Z_{hji}]_q/2^c}$ and uses
$C_{ji}=\sum_h R_{hji}$ in $\R_q$.
The garblers neither receive nor validate this aggregate.

\begin{proposition}[Private completion]\label{prop:local}
For this variant replace $B_0$ in the reader recurrence by
$n(B_0+2^c-1)$ at each step. With the corresponding rounding budget,
the one-shot guarantee holds. Per sender the direct table cost is
\begin{equation}\label{eq:tc}
 T_C=N\dd\sum_{i=1}^S m_i^2 L (Q-c_i).
\end{equation}
At $c_i=0$ the parameter family of Lemma~\ref{lem:err} suffices.
\end{proposition}

\begin{proof}
An honest row has residual at most $B_0+2^c-1$ from
$s_h A_jb_i-\ind{i=j}t_h\g$. Summation proves honest correctness.
Internal sums cancel between adjacent steps, irrespective of their
distribution. No lift of such a sum is performed.

For security fix the honest sender $H$. For the other garblers
use their prescribed endpoint shares, and set every interior
portion outside $H$ to zero for the proof. Use the same completion
on both sides of a junction. In the prescribed-state experiment
compute with
\begin{equation}\label{eq:virtual}
 C^\circ_{ji}=R_{Hji}+
 \sum_{h\ne H}(s_h A_j b_i-\ind{i=j}t_h\g).
\end{equation}
This private value need not be a multiple of $2^c$. It is never
transmitted. Its endpoints match the keys of the real product and
HE blocks. Its error is bounded by the single honest residual.
The full $\Ga$ map, including every carried digest, is independent
of the correction columns by Lemma~\ref{lem:traverse}. Therefore
\eqref{eq:coupling} holds for this evaluator state and the
\emph{actual prescribed garbler map}. Lemma~\ref{lem:packet} applies
whether the adversary sends a different table or nothing at all.

Now erase keys in the same order. At the first read step, subtract
the known other endpoint portions times the bases from the
Ring-LWE challenge's second components. This realizes the honest
source portion. At every later step the honest local source itself
has the small challenge distribution, and its previous use as a
target has been erased. The honest target is known to the reduction,
including at the last step. Apply Lemma~\ref{lem:reader} before taking
high bits. In the random hybrid the honest message consists of
independent uniform high words. Recompute \eqref{eq:virtual} and
\eqref{eq:simulate} with the current words in every hybrid.
The approximation bound was needed only before these replacements.
All further activity on the actual received tables is postprocessing
of the simulated view. Output checks and honest-role emulation
proceed as before. Counting the columns gives \eqref{eq:tc}.
\qed
\end{proof}

\paragraph{What is guaranteed.}
The completion proves a statement about the joint view and external
results. A deviating party can change what the evaluator computes.
The owner may then reject. No party obtains a certificate that the
received table is correct. A protocol which fed the aggregate back
into garbler operations would need a separate argument.
The variant still pays for uniform $A_j$; a public seed expanded by
an ordinary PRG has no justification from the above row hybrid.

\phantomsection\label{sec:compact}
There are three different uses of a circuit's shape. Equal subtrees
occur before addresses are known. A terminal output has no successors.
A reader sees only public addresses in a partly filled tree. We use
these facts separately so that each saving can be measured.

\subsection{Shared Product Arrays}

Let $\mathcal J$ be the distinct subtree sizes in the ordered
balanced tree, including $1,r$. Every occurrence of size $j$ has
the same clear digest. Indeed $h_1=H_w(P)$ and, for $1<j<r$,
\[
 h_j=H_f(h_{\ceil{j/2}}\otimes h_{\fl{j/2}}).
\]
Set $c_j=1+\ind{2j\in\mathcal J}$ for proper sizes $j<r$ in
$\mathcal J$. Allocate $c_j$ independently keyed copies of $h_j$,
with separate offsets for every coordinate of every copy.
Use the first copy of each child size unless the two sizes agree,
in which case use copies one and two. Thus each product still has
two independent source keys. Both copies of a parent, if needed,
use the same child copies but independent public product randomness,
target keys and offsets. The root uses one target without a refresh.

\begin{lemma}[Shared preparation]\label{lem:shared}
For $r\ge2$ write
\[
 d_r=|\mathcal J|-1,\qquad h_r^*=1+\sum_{j\in\mathcal J,\ j<r}c_j .
\]
A layer with a carry needs $h_r^* L$ exact ring labels and
$d_r L^2$ prepared offset products. Both $d_r,h_r^*$ are
$O(\log r)$. For $r=2^k$ they are $k$ and $2k+1$.
The traversal, error bounds and one-shot security of the original
protocol are preserved.
\end{lemma}
\begin{proof}
The extra one counts the carry. Each distinct internal size needs
one array of products of the two lifted child offsets. In
\eqref{eq:tensor} only the public multiplier $a$ changes on the
garbler side between targets of this size. Share the array once.
The root, even when both children have equal size, needs a separate
array. At a given depth, splitting as evenly as possible produces
at most two consecutive sizes, by induction on depth. At powers
of two there is just one and every proper size has two copies.

A logical visit to a subtree still uses its own reader steps and
its own addresses, as in Lemma~\ref{lem:traverse}. In particular
there are still $r\gamma_w+(r-2)\gamma_f$ steps. The proof of
traversal depends only on the clear digests. Every physical copy
can be assigned to a distinct occurrence of its size, since a
second copy requires an equal-child split. Each physical lift and
refresh thus already occurs in the old error budget. Sharing
creates correlations but neither the norm estimates nor the
union bounds require independence between uses.

For simulation sample one prescribed evaluator label per physical
coordinate, reusing it on each reference. The honest message
formula is unchanged since multiplication by different public
vectors is linear on the one sharing of the array. The erasure
order requires care. Order the physical keys by increasing size,
breaking ties by copy number. For each product orient $s,s'$ in
\eqref{eq:tensor} from the earlier to the later key, permuting
tensor indices back to the specified order. First erase all
incoming switches jointly. Process each non-root key in the
specified order. When its turn comes, its occurrences as a
product target have disappeared. There are two kinds of source use.
\begin{itemize}
\item For a first source, replace $c_0$ using the sample with
base $a$. Compute $c_1,c_2$ using the known later key and the
current $c_0$.
\item For a second source, $c_0$ has already been randomized.
Use the two independent bases $(a,c_0)$ for the pair
$(c_1,c_2+w\g)$ and subtract the known target term.
\end{itemize}
Use a single common-secret challenge for all such uses at this
key. Bases from distinct targets are independent because the public
product fields have fresh coins even when their secret array is
shared. A reduction samples all later keys and regenerates the
whole view. After the last such replacement the root key has no
remaining use as a target. Reader and HE erasures now proceed as
in Lemma~\ref{lem:erase}. The number of product challenges is at
most $\sum_{j<r}c_j\le2r-2$, summing over proper sizes only.
\qed
\end{proof}

\paragraph{An eight-input example.}
The sizes are $1,2,4,8$. The six proper copies and one carry
replace fifteen refreshed digests. Three prepared arrays replace
seven. There are still five independent public product blocks,
two for size two, two for size four and one for the root.

\subsection{Scalar Terminal Tag}

At $d=\dd$ there is no incoming digest to construct for layer
$\dd+1$. Remove the carry switch and its $L$ labels. The key
$s_{\dd}$ is now needed only for output authentication. Replace
its producer by one sampling $k_T$ independent bits $t_j$, where
\[
 k_T=\kappa+\ceil{\log\mo},\qquad
 k_T\le N,\qquad k_T+\log U\le b.
\]
These conditions hold eventually for the asymptotic family and
are checked separately at finite points. Define
\[
 T=\sum_{j<k_T}t_j X^j,\quad
 \tau=\sum_{j<k_T}2^jt_j,\quad
 p_T=2^{k_T},\quad \Delta_T=q/p_T ,
\]
with indices starting at zero. The final layer receives the protected
bits in place of the final wire key and encrypts $T$ under $e_{\dd}$.
Use the terminal HE multiplication with this small polynomial.
Each output call uses the same protected bits to compute $\tau$,
samples a fresh uniform offset $v_i$ modulo $p_T$ and retains a
protected record of $(\tau,v_i)$. The mask, packet and check
interfaces require no additional call.

For an intended masked output $z_i$, the authenticated noisy pair
$(G_i,E_i)$ now has difference $T z_i\g+\eta_i$. At each side
apply the additive map
\[
 \Psi(V)=\sum_{j=0}^{k_T-1}[X^j]\bigl(
          \dig(\Delta_T2^j)^\top V\bigr)\pmod q ,
\]
where $[X^j]$ extracts a coefficient. Every argument of $\dig$ is
a power of two below $q$, with one nonzero scalar digit less than
$U$. Consequently
\[
 \Psi(E_i)-\Psi(G_i)=\Delta_T\tau z_i+\nu_i\pmod q,
 \qquad |\nu_i|\le k_T U E_g .
\]
This conversion avoids putting the large integer $\tau$ directly
in a small HE plaintext. Keep the ordinary masked-bit packs. Use
\eqref{eq:packet} at this one scalar position per output with
$(p_T,\Delta_T,\sigma_T=\Delta_T/2^\ell)$ and the constant
coefficient of the existing shift. The exact label is
$l_i=v_i+\tau z_i\bmod p_T$. The evaluator returns a canonical bit
and a $k_T$-bit label. The call tests this equation once.

\begin{proposition}[Packet and check]\label{prop:short}
With Lemma~\ref{lem:shared} the exact packet length per sender is
\begin{equation}\label{eq:short}
\begin{aligned}
 P_{\rm short}={}&NQ+(b+\ell)
 \left[NL(h_r^*\dd-1)+\sum_{d=1}^{\dd}\ceil{K_d/b}\right]\\
 &+\mo(k_T+\ell).
\end{aligned}
\end{equation}
The return traffic is $\mo(1+k_T)$ bits. The old statistical
rounding budget suffices. In~\eqref{eq:loss} replace the two final
terms after $\epsilon_P$ by $\mo 2^{-k_T}\le2^{-\kappa}$.
\end{proposition}
\begin{proof}
For a tag, the word, the simulator and the rounding boundary use
the same slot-specific precision. The honest recovery term is
$|\nu_i|/\Delta_T+n/2^\ell$ and the simulation term is
$|\nu_i|/\sigma_T$. In units of the old error sum, one output
therefore costs at most
\[
 k_T U\,2^{k_T-b}E_g\le N E_g.
\]
The old exact contraction used $N E_g$ per output. The total number
of scalar positions also decreases. The shift is independent of
all prescribed pre-shift states, so using its same coefficient at
two precisions is covered by the same union bound. No tag is lifted.

Sample the true prescribed labels first and define
$v_i=l_i-\tau z_i\bmod p_T$. As in the equality experiment,
the adversary's first extra acceptance must have a different
bit and gives the guess $(l'-l_i)/(z'-z_i)$ for $\tau$.
The denominator is a unit even modulo $2^{k_T}$. Record guesses
only on the equality transcript, with no retries. The reduction
samples the protected bits itself. After erasure of all public data,
including the encryption of $T$, this list is independent of the
uniform $\tau$. Each position contributes at most one guess.
This gives the claimed probability without a test of a lattice
secret. A second erasure applies to privacy. The earlier protected
record argument is unchanged, including its separate loss for
altered shares. Counting the surviving labels, packs and scalar
tags gives~\eqref{eq:short}.
\qed
\end{proof}

\subsection{Public-Address Pruning}

In a step of~\eqref{eq:reader}, let $J$ contain all requested
indices $j$ and $I$ contain every coordinate $i$ which can be
nonzero in a prescribed preimage for any of these requests.
Both sets are fixed using public wiring alone. Keep $A_j$ for
$j\in J$ and $C_{ji}$ for $(j,i)\in J\times I$. The hash bases
and the digest dimension stay fixed.

Here is an explicit choice for a tree of width $W$ and height
$\gamma$. For $h$ steps remaining, including the current one, set
\[
 (B_h,e_h)=
 \begin{cases}
 (1,1) & h=1,\\
 (LW^{h-1},L) & h>1 .
 \end{cases}
\]
For a set $S$ of zero-based leaf addresses let $\pi_h(S)$ be the
union of the $e_h$-entry groups with indices
$\fl{i/B_h}\bmod(WL/e_h)$ for $i\in S$.
Use $J=\pi_h(S)$ for the public requested addresses and
$I=\pi_h([0,F))$ for an occupied prefix of length $F$.
For a wire tree,
\[
 F=1+\mi+\sum_{t<d}K_t,\qquad
 S=\{0\}\cup\{\text{all input addresses of layer }d\}.
\]
For a fold tree take $S=[0,L^2)$ and $F=L^2$. If only widths
are known, use the full occupied prefix as $S$ also for wire trees.

\begin{proposition}[Public restriction]\label{prop:live}
In the local variant the per-sender column length is
\begin{equation}\label{eq:live}
 T_{\rm live}=N L\sum_{d=1}^{\dd}\sum_{i=1}^S
 |J_{di}|\,|I_{di}|\,(Q-c_i),
\end{equation}
where $S$ in the summation limit denotes the logical reader
step count of Lemma~\ref{lem:traverse}.
The matrices supplied by the layer calls have aggregate length
$NQL^2\sum_{d,i}|J_{di}|$ for one copy. The same noise bounds
and one-shot simulation apply, including with the two changes above.
\end{proposition}
\begin{proof}
A nonterminal read extracts all $L$ coordinates of a child digest.
A terminal read extracts one leaf. These are exactly the groups
in the definition of $\pi_h$. A block of zero leaves hashes to
zero. Multiplication by a known ring weight preserves zero.
Thus for each requested row all omitted summands of
\eqref{eq:extract} vanish in the prescribed computation. A garbler
uses only the matrices at requested addresses. Generate a full
virtual block and project it onto these sets. This has the exact
distribution of generating only the retained fields, keeping
common row randomness within each row. The same projection works
on~\eqref{eq:virtual} and after every public-data hybrid. An
untrusted evaluator may compute on different preimages, but its
chosen computation never enters the prescribed-state simulator.
No correctness claim for its deviations is needed. Descriptions
of the sets have polynomial size in the step dimensions and are
computable locally from the public circuit. The layer call need
only receive the bitmaps as agreed public inputs. Counting the
fields proves the formula.
\qed
\end{proof}

\paragraph{Local selector work.}
A table with $j$ actual pins uses only the $2^j$ indicator rows
on those pins. Use the constant-one address for the remaining
$r-j$ positions in every monomial. Expanding all rows now has
$\sum_{k=0}^j\binom jk2^k=3^j$ signed occurrences. Exactly one
row still contributes its plaintext. This saves local work and
preserves the previous worst-case noise bounds. None of the
three changes reduces the coefficient on the number of packs.

\subsection{Per-Position Schedules}\label{sec:schedule}

The layer-wide restriction still pays for the same set of
addresses at every leaf. Suppose a layer contains the two tables
$f(x_1,x_2)$ and $g(x_1,x_3)$, in that pin order. At the first
position only $x_1$ and the public one are needed. At the second,
only $x_2,x_3$ and the public one are needed. A wider tree in a
different layer has no bearing on these sets.

Let $k_d$ be at least one and at least the maximum actual arity
in layer $d$. Take the smallest such integer at most $r$ with
$d_{k_d}\le d_r$ and $h^*_{k_d}\le h^*_r$ in the notation of
Lemma~\ref{lem:shared}. These tests avoid paying extra for new
subtree sizes. They always admit $r$. Define $d_1=0$ and
$h^*_1=2$. At arity one keep the carry unless terminal, refresh
one switched leaf, lift it, multiply each coordinate by $\g$,
and read directly under the leaf key. No tensor is needed.

Use the balanced $k_d$-leaf construction in that layer. Assign the
pins in the compiler's stored order to the wire visits in traversal
order, right before left. Use the constant for the remaining visits
and any position omitted from a monomial. Let $S_{di}$ be the
set of possible leaf addresses for a particular wire visit $i$,
including the constant. Use the same set at its successive levels.
Fold visits still read all $L^2$ entries. The public binding of LUT
arguments to positions is used consistently for every selector.

\paragraph{Which columns can a particular row need?}
At a step with $h$ levels remaining use the group size $e_h$ and
span $B_h$ of Proposition~\ref{prop:live}. Set $P=WL/e_h$ and
$M_h=\ceil{F/B_h}$ for occupied prefix length $F$. For each
requested address $x$ let
\[
 v_x=\fl{x/B_h},\qquad j_x=v_x\bmod P,\qquad
 b_x=v_x-j_x .
\]
Each group $j$ among the $j_x$ requires $e_h$ output rows.
For those rows keep only the first
\[
 I_j=e_h\max_{x:j_x=j}\min(P,M_h-b_x)
\]
columns. Indeed a read of $x$ uses a block beginning at group
$b_x$. If only the final partially filled block requests this
row, the row need not support any full block. Taking a maximum
accounts for all uses of the same public row. Let
$A_{di}=\sum_{j}e_h I_j$ be the number of retained row-column
pairs at a logical step, with $j$ ranging over requested groups.
For folds apply the same formula to all coordinates, in which
case the layer-wide rectangle already suffices.

\begin{proposition}[Matched precision]\label{prop:visits}
Under the same assumptions and sufficient budgets as in
Section~\ref{sec:compact}, the per-sender packet and local columns
together cost
\begin{equation}\label{eq:visit-cost}
\begin{aligned}
 NQ &+(b+\ell)\left[NL\left(\sum_d h^*_{k_d}-1\right)
                   +\sum_d\ceil{K_d/b}\right]+\mo(k_T+\ell)\\
 &+NL\sum_d\sum_i A_{di}(Q-c_{di}).
\end{aligned}
\end{equation}
The truncations $c_{di}$ may be inherited so this cost does not
exceed $P_{\rm short}+T_{\rm live}$ for the same cover.
The number of prepared offset products is $L^2\sum_d d_{k_d}$.
\end{proposition}
\begin{proof}
Embed the smaller tree in the original recursively. When $k$
leaves are required below a node with $j\ge k$ leaves, map its
left and right parts to the corresponding children, since both
rounded halves are monotone. For $k=1$ keep only the leftmost
leaf there. Each surviving non-root internal node maps to a
distinct non-root internal node. The root tensor for $k\ge2$
maps to the root. For a single leaf only its wire visit survives.
In the prescribed traversal the resulting step sequence is a
subsequence of the original. Inherit the number of dropped bits
from each matching step. Generate fresh keys and samples along
the shorter sequence, joining successive steps directly. No key
from a deleted step is used.

In the original norm recurrence, each child bound is at most
its parent's compressed bound. Every retained digest is therefore
bounded by its counterpart. Each factor in an entrance weight
is either retained with a weakly smaller bound or dropped, so
the weighted preimage bounds only decrease. The initial read
error is bounded by the old root tensor error, or zero for the
lifted single leaf. The steps omitted from the upper-bound
recurrence had multiplier at least one and nonnegative fresh
cost. Every retained step has the original precision. Its fresh
term does not increase. This proves dominance for a full traversal,
also with local reader errors. For lifts and refreshes compare
against the original occurrence tree as in Lemma~\ref{lem:shared}.
There are at most as many selector terms. Induction through the
carry gives the same bound for every layer.

For a unary layer the joint switch erasure removes the leaf key's
only occurrence as a target. It then serves as the source of the
first reader and has the required small distribution. For every
other layer use the earlier erasure in its own tree. For a fixed
row the omitted terms vanish on each prescribed use, including
weighted ones. Projection of full rows as in
Proposition~\ref{prop:live} therefore still applies. All row and
column bounds are computed from the public circuit. For each
matched step the per-position address set is contained in the
layer-wide set and $I_j$ is no larger than the old column count.
Summing these costs gives~\eqref{eq:visit-cost}.
\qed
\end{proof}

\subsection{Grouped Anchor Rows}\label{sec:anchors}

The address $j$ identifies a requested value. Even for just one
address the reader produces $L$ gadget coordinates. There is a
second way to spend the error allowance of a local reader. Send
a more precise correction for one coordinate and use it for several
higher powers of $U$. The order of multiplication and digit
decomposition is essential.

\paragraph{Public plan.}
Fix one step, with $u=\log U$, inherited truncation $c$ and
$B=B_0+2^c-1$ in this subsection only. Take $B_s,B_e\ge1$.
Let $d$ be the largest integer in $[0,L-1]$ such that
$B_s U^i\le B$ for every $0\le i<d$. Output zero on both sides
at these first $d$ coordinates. Put
\[
 k_{\max}=
 \begin{cases}
  1 & Q-c\le u,\\
  1+\max\{0,\fl{(c-1-\ceil{\log B_0})/u}\} & Q-c>u .
 \end{cases}
\]
Partition $[d,L)$ in order into groups of this length, shortening
only the last. For each group $[r_0,r_0+k)$ set
$c'=c$ for $k=1$, and $c'=c-(k-1)u-1$ otherwise.
Write $\mathcal B$ for this list of triples $(r_0,k,c')$.

\paragraph{One anchor per group.}
At every requested $j$ the layer call publishes one uniform row
$A\in\R_q^{1\times L}$ for each triple, independently.
Sender $h$ samples a fresh small row $F_h$ and a fresh small
$e_{hi}$ per live column. For this address and triple it sends
the high $Q-c'$ bits of each coefficient of
\begin{equation}\label{eq:anchor}
 Z_{hi}=(s_h A+F_h)b_i+e_{hi}-\ind{i=j}t_h U^{r_0}.
\end{equation}
Let $C_i=\sum_h2^{c'}\fl{[Z_{hi}]_q/2^{c'}}$.
For $0\le v<k$ put $D_v$ equal to the concatenated digit rows
of the $L$ entries of $[U^v A]_q$. Compute
\begin{equation}\label{eq:reexpand}
 G'_{r_0+v}=D_vG,\qquad
 E'_{r_0+v}=D_vE-\sum_i U^v C_i x_i .
\end{equation}
Here $G,E$ denote the concatenated input blocks as in
\eqref{eq:extract}. Every sender applies the first map to its
own shares. Only the evaluator needs $C_i$ and the weighted $x_i$.

\begin{theorem}[Grouped gadget coordinates]\label{thm:anchors}
With the local endpoints of Proposition~\ref{prop:local}, the step
has error at most $\beta E_0+NmZnB$ and preserves the one-shot
guarantee. In \eqref{eq:visit-cost} replace the last line by
\begin{equation}\label{eq:group-charge}
 N\sum_{d,i} A_{di}\!\!\sum_{(r_0,k,c')\in\mathcal B_{di}}(Q-c').
\end{equation}
One copy of the public rows costs $NLQ|\mathcal B_{di}|$ bits
per requested address at that step. Neither quantity increases.
\end{theorem}
\begin{proof}
The target $t=\sum_h t_h$ has a signed lift of norm at most
$nB_s$, by the interior sampling rule or the small endpoint key.
This applies to the completed state as well. Individual endpoint
shares can be large. At skipped coordinate $i$ the missing term
has norm at most $NnB_s ZU^i\le NnZB$.

At a transmitted coordinate write
$C_i=s A b_i-\ind{i=j}tU^{r_0}+\epsilon_i$,
where $\norm{\epsilon_i}\le n(B_0+2^{c'}-1)$.
Since $D_v$ reconstructs $U^v A$ modulo $q$, the difference
in~\eqref{eq:reexpand} equals
\[
 t U^{r_0+v}x_j+D_v\eta-U^v\sum_i\epsilon_i x_i .
\]
There are $L^2$ entries of norm below $U$ in $D_v$,
so the incoming term costs at most $\beta E_0$ independently of $v$.
Scaling the already computed pair would multiply this bound by
$U^v$. For $k>1$, $c'\ge\ceil{\log B_0}$, whence
\[
 U^{k-1}(B_0+2^{c'}-1)\le U^{k-1}2^{c'+1}=2^c\le B.
\]
For a singleton the bound is exactly $B$. This proves the
recurrence for every coordinate and every allowed weight.

For the private completion use~\eqref{eq:virtual} only at the
anchors, taking the indicated scalar projection of each exact
term. Derive all other coordinates by~\eqref{eq:reexpand}.
The honest residual alone suffices there. The garbler map still
has no dependence on any actual correction column. The packet
coupling thus precedes the same erasures as before.
For the reader hybrid, project the original untruncated block onto
the independent anchor rows and live columns. The known target
term in the row hybrid is now $\ind{i=j}t_h U^{r_0}$.
Apply the high-bit maps only after this projection. In the final
hybrid it is the transmitted words that are independent uniform.
The derived rows are correlated deterministic functions, which
the simulator recomputes, also in the virtual state. No hybrid
requires them to be independent. Keys are still erased in visit
order. The public restriction and the shorter traversal apply
unchanged.

For $k>1$ one group costs $Q-c+(k-1)u+1\le k(Q-c)$
bits per coefficient, since $Q-c\ge u+1$. A singleton breaks
even. Summing over live pairs proves~\eqref{eq:group-charge}.
\qed
\end{proof}

\begin{corollary}[Constant number of sampled rows]\label{cor:constant}
In the family of Section~\ref{sec:params}, set $c=A\log U$
at every local step. For growing $r$, the grouped reader uses
$O(1)$ sampled rows per requested address and $O(NQ)$ bits per
live correction column per sender. Each is a factor $\Omega(L)$
smaller than the corresponding ungrouped quantity at the same $c$.
\end{corollary}
\begin{proof}
Here $A$ is the exponent in the parameter family. Eventually
$B_0\le U^2$ and $Nmn\le U/2$ by superpolynomial growth of $U$.
The fresh term is at most $NmU^An(B_0+U^A)\le U^{2A+1}$.
The initial product bound $U^{2A+3}$ and at most $S$ multipliers
at most $U^2$ still give $E_R\le U^{2A+2S+4}$, absorbing
the sum as in Lemma~\ref{lem:err}. All later bounds follow there.
Now $L=3A+2S+2d_{\he}+\gamma+22=\Theta(A)$,
$Q-c=\Theta(Q)$, and $k_{\max}\ge A-2$.
The group count is at most $\ceil{L/(A-2)}$. This saving concerns
reader material. The number of output coordinates, the pack
coefficient and the number of logical visits are unchanged.
\qed
\end{proof}

\subsection{Message-Order Protocol}\label{sec:construction}

Here is a single instantiation combining the preceding choices.
A sender can finish its entire release before the evaluator starts.
In particular the arrow from layer $d$ to $d+1$ below is local to
each machine. We give the compact terminal check for
$\mo\ge1$, with one terminal LUT per output and the conditions
of Section~\ref{sec:compact}. The full-label variant of
Section~\ref{sec:protocol} is available outside these conditions.

\paragraph{1. Compile (public).}
Keep the forced outputs and choose a certified cover. Materialize
each cut as a truth table in a fixed pin order. Give the constant
one address 0, then number inputs and LUTs in layer order.
List each layer's $k_d$, shared subtree sizes and keyed copies.
List the visits in right-first order, the live column prefix
for each request, and the triples of Section~\ref{sec:anchors}
for each step. Bind the original pin order to the visits once.
Public lengths fix every message boundary. No addresses or lengths
depend on the masked values.

\paragraph{2. Prepare (two batches of protected calls).}
Use the records of Section~\ref{sec:backend}. The first batch
fixes inputs, the mask seed, wire keys, shift, bases and terminal tag bits.
The second uses them for input ports, layers and output ports.
For each size allocate the offsets before multiplying their
canonical lifts. Distribute the following views.
\begin{itemize}
\item Everyone receives the public constant
label, bases, switches, product blocks, independent anchor rows
and HE encryptions of the seed bits and next wire key (terminal
$T$ at the last layer).
\item Sender $h$ receives shares of the initial offset digest,
lifted carry offsets, child-offset products, refresh and terminal
offsets, shift and reader endpoints. Shares of a lift and shares
of the corresponding refresh offset are independently randomized.
\item The evaluator receives masked inputs and their labels.
Each owner receives its decoding mask privately. The check retains
protected $(\tau,v_i)$ for each terminal position.
\end{itemize}
The index sets in the first step are public parameters of the calls.
A call does not enumerate the gates of a wide layer.

\paragraph{3. Release (one message from each sender).}
Initialize the incoming block by multiplying each initial digest
share by $\g$. Use fresh interior key portions per layer and
junction. Serialize the shift share once. Then perform the following
loop, appending all words to the same message.
\begin{enumerate}
\item Send the anchor words of~\eqref{eq:anchor}. Apply the garbler
side of the switches to the incoming block. For each physical
refresh contract at $\Delta$ and append $m_h$ from~\eqref{eq:packet},
coefficient by coefficient.
\item Build the physical products in increasing size using
$-[kh]_h a$ in~\eqref{eq:tensor}, where $[kh]_h$ denotes the
prepared share. Fold and issue refresh words below the root.
Use the lifted leaf directly at arity one.
\item For each gate and monomial, traverse the root using only
the $D_v$ maps and zero rows. Form the signed indicators. For
each encrypted row and its authenticated version use the garbler
selection map $\mathcal D(a)G$ and sum over rows.
\item Contract and pack ordinary outputs in order, sending a
word per pack with zero offset. At a nonterminal layer add the
digest of authenticated outputs to the prepared lifted carry
times $\g$. At the terminal layer apply $\Psi$ and send the
offset word at modulus $p_T$ for each output.
\end{enumerate}
These operations never reconstruct a key, a masked wire or an
aggregate correction. The public ciphertexts used for a gate are
evaluated locally from its table and indices.

\paragraph{4. Evaluate (one local pass).}
Sum the shifts. Hash the lifted initial labels and multiply
by $\g$. At each layer compute the clear masked digest as well.
Apply the evaluator switch and tensor maps. At each refresh or
pack subtract $C_{\rm core}$ in~\eqref{eq:packet} from the shifted
rounding at the appropriate modulus. Use reconstructed labels
as tensor operands. Traverse with the weighted preimages of
Lemma~\ref{lem:traverse}, subtracting the expanded columns as in
\eqref{eq:reexpand}. Add $I_a b'$ on the evaluator side of
ciphertext selection. Unpack the ordinary bits, append their
authenticated pairs to the refreshed carry, and continue.
At the terminal layer send the masked bit and scalar label
to the owner of each port.

\paragraph{5. Verify (one protected call per port).}
Reject missing or noncanonical candidates. Submit the received
$(z,l)$ once, release only the verdict of $l=v_i+\tau z\bmod p_T$
to the owner, and on acceptance output $z\xor r_i$. Reject on
failure. There is no second candidate for that port.

\paragraph{Trace for two gates.}
Keep $w=x_1\land x_2$ and $y=w\xor x_3$ as separate LUTs.
Addresses $0,\ldots,5$ are $1,x_1,x_2,x_3,w,y$.
The first layer requests $0,2$ on the right and $0,1$ on the
left. The second requests $0,3$ on the right and $0,4$ on
the left. This fixes the visit order for these symmetric gates.
For either layer let $X,Y$ denote the two masked pins.
From a single tensor, choosing a pin or the constant at each
visit yields encodings $M_{00},M_{10},M_{01},M_{11}$ of
$1,X,Y,XY$. The encoding of the indicator for row $00$ is
$M_{00}-M_{10}-M_{01}+M_{11}$. For rows $10,01,11$ use
$M_{10}-M_{11},M_{01}-M_{11},M_{11}$.
The first encrypted row table contains
$((a_1\xor r_1)\land(a_2\xor r_2))\xor r_4$ and its multiple
by $s_1$. Its ordinary output supplies $\hat w$.
Its authenticated output is appended at address 4 to a carry
that still includes address 3. The second table contains
$(a_1\xor r_4)\xor(a_2\xor r_3)\xor r_5$ and its multiple
by $T$. Only the output owner removes $r_5$.

For example, the arithmetic trace in the supplement uses
$N=2$, $U=2^{32}$, $L=22$, $B_s=B_e=1$ and $c=192$.
The first seven coordinates vanish. The remaining groups begin
at $7,12,17$, each of length five with $c'=63$.
There are four address requests per layer, with four and five
live columns respectively. The column cost is exactly
$2\cdot4(4+5)\cdot3(704-63)=138456$ bits per sender.
The trace uses tiny parameters to expose the data flow.

\section{Empirical Evaluation on Public Circuits}\label{app:experiments}\label{sec:experiments}

The tests measure Boolean compilation and check finite pieces
of the proofs. They do not run an MPC backend.

\subsection{Six Circuit DAGs}

We used six Bristol Fashion circuits~\cite{bristol}. We absorb
inversions into incident truth tables, prune unreachable binary
gates (255 on the divider, zero elsewhere), and count every
remaining AND and XOR. Output polarities and any necessary final
copies are included in the compiled circuit. For each $r\in\{4,6,8\}$
we materialized all three mappings below. We checked every output
against an independent evaluation of the original file on the
all-zero and all-one inputs and 30 deterministic pseudorandom
inputs per circuit. All $626\,688$ output-bit comparisons matched.
These checks can catch implementation mistakes but cannot establish
equivalence on untested inputs.

\begin{table}[t]
\caption{Retained LUT counts after output placement. Rank is
the simultaneous rule, Band shifts levels, and Greedy
merges single-use wires. Bold marks the smallest four-input count.
The last column reports the eight-input rank cover.}\label{tab:kernels}
\centering
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& & &\multicolumn{3}{c}{$r=4$}&$r=8$\\
\cmidrule(lr){4-6}
Circuit & $G$ & $D$ & Rank & Band & Greedy & Rank\\
\midrule
Add-64 &376&188&252&345&\textbf{191}&252\\
Mult-64 &13675&309&7816&8995&\textbf{6098}&6359\\
Div-64 (unsigned)&16633&6425&9402&13391&\textbf{8318}&8008\\
AES-128 &34576&291&\textbf{21245}&26751&23587&18033\\
SHA-256 &133217&5331&75385&93515&\textbf{47836}&71145\\
Keccak-$f$ &153600&168&\textbf{92160}&119040&99840&70080\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Controls.}
Greedy starts from the outputs and works backwards. It repeatedly
expands the highest-index frontier gate that has one use, is not
an output and keeps at most $r$ distinct leaves. This is a
deterministic local baseline, with no claim of optimality.
Rank beats Band in gate count on all 18 circuit--arity pairs.
Greedy beats Rank on 11 of them. In particular, on SHA-256 at
$r=4$, Greedy saves $27\,549$ further gates. The purpose of Rank
is to certify a worst-case bound even where fan-out blocks merging.

\paragraph{Depth can reverse the ranking.}
For the illustrative common weights $N=1024$, $L=227$ and
$b=3936$, the minimum of \eqref{eq:score} differs from the
minimum gate count twice in 18 comparisons, both at $r=8$.
On Keccak-$f$, Band uses 92,160 gates in 80 layers versus 70,080
in 96 for Rank. On the divider, Greedy uses 8,255 gates in 2,266
layers versus 8,008 in 3,310 for Rank. In the latter case Greedy
saves $1044\cdot15NL$ refresh words, whereas it can cost at most
8,255 additional packs, even at $b=1$. This comparison holds at
every common precision. The weights used for ranking are not
security parameters for these circuits.

\paragraph{Local work in the original traversal.}
The padded algorithm evaluates $2^r$ selectors per LUT.
On AES-128, changing Rank from $r=4$ to $r=8$ reduces $K$ by
15.1\% but raises the selector count from 339,920 to 4,616,448.
This is a count of operations in the specified traversal.
Section~\ref{sec:compact} avoids unused selector positions.

\paragraph{The obstruction for full ring output labels.}
With full ring labels, a necessary condition for a release below $G$ bits per party is
$N(b+\ell)<G/\mo$, even with all other terms set to zero.
Among our six circuits, SHA-256 maximizes this ratio at
$133217/256\approx520.38$. At $N=1024$, even a hypothetical
single bit per coefficient gives at least $1.96$ bits per original
gate on every circuit. This obstruction holds for \emph{any}
cover with this output format. Running copies side by side with
separate answers multiplies both $G$ and $\mo$ by the same factor.
With scalar authentication the necessary condition becomes
$k_T+\ell<G/\mo$. The dimension-only argument no longer applies.
\subsection{Structural Bound Tests}

We checked the probability table and the sign of the lower-bound
exponent using rational arithmetic. On all 616 five-vertex simple
DAGs in a fixed topological order with indegree at most two,
we enumerated the $3^5$ type assignments. For each graph we
compared the exact conditional estimator with the enumerated
expectation at one cutoff between 2 and 6. We also verified the
second-pass score on all $149\,688$ graph--assignment pairs,
including $44\,894$ instances of a vertex actually removed from
the initial set. A further $2\,880$ larger tests checked the
pin bound. All 6,403 distinct
probe histories satisfy the two probability inequalities, including
131 following a failed batch. Individual failed observations
were hidden when grouping histories. We also checked the signed
weight decomposition on all $4^8$ words of eight heights in
$\{0,1,2,3\}$. These tests can detect implementation errors.
The asymptotic rate follows from the proof, and the practical
rules of Table~\ref{tab:kernels} do not attain it in these tests.

For Theorem~\ref{thm:bridge} we separately enumerated all $4^5$
refined assignments on each graph, or $630\,784$ pairs. We
compared the signed conditional estimator with direct enumeration,
tested the shortest-path exclusion against breadth-first distances,
and verified the weighted path bound at every length. There were
$11\,048$ instances of an actual removal with at least one bridge
child. We checked the pin budget on $3\,600$ additional cases.
The certificate checks the decimal inequalities of the proof
with exact fractions, including the rounded charges for both
shortcuts. Enumeration on small graphs does not establish a
uniform bound on arbitrary graphs.

\ifdefined\Extended
The width experiment holds the number of answers fixed.

\subsection{Reader Cost Isolation}

Use the synthetic width profile and finite error budget of
Appendix~\ref{app:finite} at every integer $x=48,\ldots,80$
with $w=2^x$. Compare the binary specialization, a left-associated
four-leaf tree and balanced trees with four, six and eight leaves.
The binary row uses our own unary readers. At each width, use the
best offset of the $\fl{\log r}$-level partition. Keep
$(\log U,W_w,W_f)=(96,17,16)$ fixed across all 165 points.
Choose the minimum tree depths for capacity, set $d_{\he}=8+2r+6$,
and recompute the error budget for each tree. The two four-input
trees have exactly the same $K$ and $D_*$. This isolates the effect
of reassociation on the required precision and table size.

\begin{figure}[t]
\centering
\begingroup\setlength{\unitlength}{1pt}\begin{picture}(338,146)
\linethickness{0.35pt}
\put(32.00,37.00){{\color[gray]{0.83}\line(1,0){294}}}
\put(26.00,37.00){\makebox(0,0)[r]{$0.5$}}
\put(32.00,52.00){{\color[gray]{0.32}\line(1,0){294}}}
\put(26.00,52.00){\makebox(0,0)[r]{$1$}}
\put(32.00,67.00){{\color[gray]{0.83}\line(1,0){294}}}
\put(26.00,67.00){\makebox(0,0)[r]{$2$}}
\put(32.00,82.00){{\color[gray]{0.83}\line(1,0){294}}}
\put(26.00,82.00){\makebox(0,0)[r]{$4$}}
\put(32.00,97.00){{\color[gray]{0.83}\line(1,0){294}}}
\put(26.00,97.00){\makebox(0,0)[r]{$8$}}
\put(32.00,112.00){{\color[gray]{0.83}\line(1,0){294}}}
\put(26.00,112.00){\makebox(0,0)[r]{$16$}}
\put(32.00,18.00){\line(0,1){3}}
\put(32.00,10.00){\makebox(0,0){$62$}}
\put(74.00,18.00){\line(0,1){3}}
\put(74.00,10.00){\makebox(0,0){$64$}}
\put(116.00,18.00){\line(0,1){3}}
\put(116.00,10.00){\makebox(0,0){$66$}}
\put(158.00,18.00){\line(0,1){3}}
\put(158.00,10.00){\makebox(0,0){$68$}}
\put(200.00,18.00){\line(0,1){3}}
\put(200.00,10.00){\makebox(0,0){$70$}}
\put(242.00,18.00){\line(0,1){3}}
\put(242.00,10.00){\makebox(0,0){$72$}}
\put(284.00,18.00){\line(0,1){3}}
\put(284.00,10.00){\makebox(0,0){$74$}}
\put(326.00,18.00){\line(0,1){3}}
\put(326.00,10.00){\makebox(0,0){$76$}}
\put(32.00,21.00){\line(1,0){294}}
\put(2.00,136.00){\makebox(0,0)[l]{Direct bits per original gate}}
\put(326.00,136.00){\makebox(0,0)[r]{$w=2^x$}}
{\color[rgb]{0.00,0.30,0.54}\linethickness{0.85pt}
\qbezier(156.00,136.00)(164.00,136.00)(172.00,136.00)
\put(164.00,136.00){\circle*{3.6}}
\put(177.00,136.00){\makebox(0,0)[l]{$r=4$}}
\put(32.00,59.16){\circle*{3.6}}
\qbezier(32.00,59.16)(42.50,55.18)(53.00,51.20)
\put(53.00,51.20){\circle*{3.6}}
\qbezier(53.00,51.20)(63.50,48.34)(74.00,45.47)
\put(74.00,45.47){\circle*{3.6}}
\qbezier(74.00,45.47)(84.50,44.43)(95.00,43.38)
\put(95.00,43.38){\circle*{3.6}}
\qbezier(95.00,43.38)(105.50,42.03)(116.00,40.69)
\put(116.00,40.69){\circle*{3.6}}
\qbezier(116.00,40.69)(126.50,39.96)(137.00,39.24)
\put(137.00,39.24){\circle*{3.6}}
\qbezier(137.00,39.24)(147.50,38.84)(158.00,38.45)
\put(158.00,38.45){\circle*{3.6}}
\qbezier(158.00,38.45)(168.50,38.29)(179.00,38.14)
\put(179.00,38.14){\circle*{3.6}}
\qbezier(179.00,38.14)(189.50,38.00)(200.00,37.87)
\put(200.00,37.87){\circle*{3.6}}
\qbezier(200.00,37.87)(210.50,37.80)(221.00,37.74)
\put(221.00,37.74){\circle*{3.6}}
\qbezier(221.00,37.74)(231.50,37.70)(242.00,37.67)
\put(242.00,37.67){\circle*{3.6}}
\qbezier(242.00,37.67)(252.50,37.63)(263.00,37.59)
\put(263.00,37.59){\circle*{3.6}}
\qbezier(263.00,37.59)(273.50,37.58)(284.00,37.57)
\put(284.00,37.57){\circle*{3.6}}
\qbezier(284.00,37.57)(294.50,37.56)(305.00,37.56)
\put(305.00,37.56){\circle*{3.6}}
\qbezier(305.00,37.56)(315.50,37.56)(326.00,37.56)
\put(326.00,37.56){\circle*{3.6}}
}
{\color[rgb]{0.68,0.22,0.03}\linethickness{0.85pt}
\qbezier(220.00,136.00)(228.00,136.00)(236.00,136.00)
\put(226.30,134.30){\rule{3.4pt}{3.4pt}}
\put(241.00,136.00){\makebox(0,0)[l]{$r=8$}}
\put(30.30,117.34){\rule{3.4pt}{3.4pt}}
\qbezier(32.00,119.04)(42.50,111.70)(53.00,104.36)
\put(51.30,102.66){\rule{3.4pt}{3.4pt}}
\qbezier(53.00,104.36)(63.50,97.17)(74.00,89.98)
\put(72.30,88.28){\rule{3.4pt}{3.4pt}}
\qbezier(74.00,89.98)(84.50,83.39)(95.00,76.80)
\put(93.30,75.10){\rule{3.4pt}{3.4pt}}
\qbezier(95.00,76.80)(105.50,72.86)(116.00,68.92)
\put(114.30,67.22){\rule{3.4pt}{3.4pt}}
\qbezier(116.00,68.92)(126.50,62.93)(137.00,56.93)
\put(135.30,55.23){\rule{3.4pt}{3.4pt}}
\qbezier(137.00,56.93)(147.50,52.13)(158.00,47.34)
\put(156.30,45.64){\rule{3.4pt}{3.4pt}}
\qbezier(158.00,47.34)(168.50,43.51)(179.00,39.69)
\put(177.30,37.99){\rule{3.4pt}{3.4pt}}
\qbezier(179.00,39.69)(189.50,37.97)(200.00,36.25)
\put(198.30,34.55){\rule{3.4pt}{3.4pt}}
\qbezier(200.00,36.25)(210.50,34.40)(221.00,32.54)
\put(219.30,30.84){\rule{3.4pt}{3.4pt}}
\qbezier(221.00,32.54)(231.50,31.41)(242.00,30.28)
\put(240.30,28.58){\rule{3.4pt}{3.4pt}}
\qbezier(242.00,30.28)(252.50,29.67)(263.00,29.06)
\put(261.30,27.36){\rule{3.4pt}{3.4pt}}
\qbezier(263.00,29.06)(273.50,28.83)(284.00,28.61)
\put(282.30,26.91){\rule{3.4pt}{3.4pt}}
\qbezier(284.00,28.61)(294.50,28.40)(305.00,28.18)
\put(303.30,26.48){\rule{3.4pt}{3.4pt}}
\qbezier(305.00,28.18)(315.50,28.07)(326.00,27.96)
\put(324.30,26.26){\rule{3.4pt}{3.4pt}}
}
\end{picture}\endgroup
\caption{Per-sender cost of the direct release plus local reader
columns, with balanced trees. Both axes use logarithmic spacing.
The horizontal line marks one bit per original gate. The curves omit
all other costs. The first sampled width at which eight inputs cost
less than four is $2^{70}$.}\label{fig:width}
\end{figure}

\begin{table}[t]
\caption{Finite accounting, in bits per sender per original gate.
The middle columns split the direct cost at $w=2^{64}$.
$\smash{x_{<1}}$ is the first sampled exponent below one bit for
these two messages combined.}\label{tab:sweep}
\centering
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
&\multicolumn{3}{c}{$w=2^{64}$}&$w=2^{72}$&\\
\cmidrule(lr){2-4}
Tree & Release & Columns & Sum & Sum & $x_{<1}$\\
\midrule
Binary &1.0813&0.0233&1.1046&1.0744&--\\
Four, chain &0.5078&0.6449&1.1527&0.5118&65\\
Four, balanced &0.5154&0.2242&0.7397&0.5157&63\\
Six, balanced &0.5078&1.9409&2.4487&0.5214&67\\
Eight, balanced &0.3265&5.4574&5.7839&0.3665&68\\
\bottomrule
\end{tabular}
\end{table}

At $2^{64}$, balancing the four-leaf tree lowers $L$ from 302 to
227. Its release becomes slightly longer because $b$ drops from
6,240 to 3,936, but its columns shrink by 65.2\%. At $2^{72}$
the chain has a slightly smaller sum because the columns have
largely amortized away. The same effect explains the crossover
in Fig.~\ref{fig:width}. At $2^{69}$ the balanced four- and
eight-input sums are 0.5271 and 0.5663. At $2^{70}$ they become
0.5205 and 0.4829. These crossings are properties of the specified
grid and precision rule. None certifies a full protocol below one bit.

\paragraph{Sensitivity to other communication.}
At $2^{70}$ the eight-input tree saves only $0.0376$ bits per
gate over four. If its remaining traffic exceeds that of four
inputs by more than this amount, the ordering reverses again.
For scale, one copy of all full-precision public reader matrices
has $NQD_*\sum_i m_iL^2$ bits, or $0.01511$ bits per gate
for eight inputs versus $0.00062$ for four. These are output
sizes of the auxiliary computation. Converting them into
communication requires a protocol for that computation.
\fi

\subsection{Direct Traffic Reductions}

We now hold each cover fixed and compare
$P_{\rm old}+T_C$ with $P_{\rm short}+T_{\rm live}$, where
$P_{\rm old}=NQ+(b+\ell)R$. These are the two direct messages
of one garbler in the local variant. We exclude matrix delivery,
the rest of the auxiliary computation, input distribution and
the evaluator's return messages on both sides. This comparison
uses bit lengths computed from the protocol. For these six
benchmarks we execute only the Boolean controls.

\paragraph{Matched precision.}
For each of the 54 covers take $B=G+\mo$, the actual widths and
port counts, and the finite precision rule of Appendix~\ref{app:finite}
with $n=5$, $N=1024$, $\kappa=100$ and $(\log U,W_w,W_f)=(96,17,16)$.
Use the same $L,b,Q,\ell$ and per-step truncations on both sides
of each comparison. Across the 54 paired observations, the median
reduction is 45.53\% for the packet and 73.61\% for the sum.
The latter ranges from 58.31\% to 80.25\%. Restricting both indices
to the occupied prefix alone saves a median 46.88\% of column
traffic. Using the requested rows saves a further median 48.84\%
of the remaining columns. These are separate medians.

\begin{table}[t]
\centering
\caption{Direct bits per sender in units of $10^{15}$ bits, rounded.
Each circuit uses the minimum direct sum among nine covers.
Both variants pick the same four-input cover. The middle column uses
the short packet and prefix restriction only.}\label{tab:compact}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llrrrr@{}}
\toprule
Circuit & Cover & Original & Prefix & Requested & Saved\\
\midrule
Add-64 & Greedy &22.34&6.61&5.83&73.93\%\\
Mult-64 & Greedy &195.67&101.96&42.58&78.24\%\\
Div-64 & Greedy &5615.26&2780.27&1108.85&80.25\%\\
AES-128 & Rank &852.57&409.82&191.41&77.55\%\\
SHA-256 & Greedy &15839.81&9399.41&3334.72&78.95\%\\
Keccak-$f$ & Rank &546.15&323.44&210.34&61.49\%\\
\bottomrule
\end{tabular}
\end{table}

At arities four, six and eight the counts $(d_r,h_r^*)$ are
$(2,5)$, $(3,6)$ and $(3,7)$ respectively. Prepared
product counts fall by $1/3,2/5,4/7$. Counting actual pins reduces
selector rows by a median 88.42\% and signed occurrences by a median
96.10\%. The number of reader steps per monomial is unchanged.
These counts alone do not determine runtime.

\paragraph{Checks of the modified operations.}
We expanded the physical key dependencies for every arity from
2 through 1024. In small trees we compared the support counts
with explicitly constructed hash levels and checked 23,446 reads.
At $Q=8$, $b=6$, $\log U=2$, $k_T=3$ and $\ell=1$, enumerating
all shifts for each tested pair of shares gave 491,520 tag words.
The number of disagreements between the true and simulated word
was exactly $2^Q|\nu|/\sigma_T$ per fixed set of coins and
$|\nu|\le7$. We also checked 116,496 selector values at arities
up to eight. These tests concern finite algebraic identities and
boundary counts. They cannot test the computational assumptions.

\paragraph{A different regime at large width.}
We repeated all 132 binary and balanced points from the width
sweep. Since the profile specifies widths only, every occupied
wire address is treated as requested. At $2^{64}$, the four-input
packet saves $86\,973\,810\,880$ bits, less than one part in
a billion of the original packet. The columns save
$11\,230\,697\,165\,837\,457\,408$ bits. Thus almost all the
reduction from $0.739669$ to $0.721220$ bits per gate comes from
empty slots. The first sampled exponents below one remain
$63,67,68$ for four, six and eight inputs. Binary never crosses.
For the 64 output ports at this four-input point, the evaluator's
separate return falls from $257\,949\,760$ to $6\,848$ bits.

\begin{table}[t]
\centering
\caption{Direct bits per original gate at $2^{64}$. The first two
columns use identical precision. The last two show separate
parameter selection for the compact variant.}\label{tab:search}
\begin{tabular}{@{}crrrc@{}}
\toprule
$r$ & Original & Compact & Best sampled & $(\log U,W_w,W_f)$\\
\midrule
2&1.10462&1.10239&1.05950&$(192,7,\text{--})$\\
4&0.73967&0.72122&0.72122&$(96,17,16)$\\
6&2.44870&2.21854&1.94387&$(64,9,8)$\\
8&5.78391&5.04109&4.21899&$(80,9,10)$\\
\bottomrule
\end{tabular}
\end{table}

For Table~\ref{tab:search} we also tried all combinations
\[
\begin{aligned}
 \log U&\in\{32,48,64,80,96,128,160,192\},\\
 W_w&\in\{5,7,9,11,13,15,17,19,21,24,28,32\},\\
 W_f&\in\{3,4,5,6,8,10,12,16\}.
\end{aligned}
\]
Omit the fold dimension at $r=2$. Each of the 2,400 trials reruns
the integer recurrence, including a forward check of the reader
noise. Changing precision can change the hardness assumption.
The search supplies neither an optimum nor a concrete security
level. Before grouping rows the minimum among these choices
uses four inputs. At this point the remaining bits per
sender must be strictly below $169\,705\,140\,393\,181\,382\,735$
for the entire protocol to fit under $G$.

\subsection{Narrower Reader Impact}\label{sec:visit-results}

We repeated the 54 comparisons using the layer-wide restriction
of Table~\ref{tab:compact} as the new baseline. All circuits,
truth tables, pin orders, moduli and original truncation schedules
are unchanged. Equation~\eqref{eq:visit-cost} selects a subsequence
of the old precisions. No search for cheaper parameters enters
this comparison.

As a separate check, we verified the subsequence and entrance
weight inequalities for all 2,079 pairs $2\le r\le64$,
$1\le k\le r$ at small test parameters. For 9,000 steps we
constructed the tree levels bottom up and compared the union
of occupied positions per row with the closed formula. All
counts agreed, with 1,762 strict improvements over rectangles.

\begin{table}[t]
\centering
\caption{Packet plus locally generated columns in $10^{15}$ bits
per sender. Start with the cover minimizing the layer-wide cost
(Layer). Keep that cover fixed through arity adaptation (Arity),
per-position addresses (Pins), and individual row lengths (Rows).
Only the last two columns allow choosing among the nine covers
again. All minimizing arity caps are four.}\label{tab:visits}
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Circuit & Layer & Arity & Pins & Rows & Minimum & Cover\\
\midrule
Add-64 &5.83&2.29&2.28&2.28&2.28&Greedy\\
Mult-64 &42.58&29.15&27.20&26.79&25.52&Band\\
Div-64 &1108.85&437.02&429.09&428.10&428.10&Greedy\\
AES-128 &191.41&190.17&158.26&153.06&98.97&Band\\
SHA-256 &3334.72&2374.28&2181.91&2048.70&1947.75&Band\\
Keccak-$f$ &210.34&116.55&89.31&82.87&82.87&Rank\\
\bottomrule
\end{tabular}
\end{table}

Across all 54 paired observations, $54\,818$ of $64\,072$ layer
instances use fewer leaves than their cap. Only 45 become unary.
Arity adaptation alone reduces the direct sum by a median 57.09\%.
The two subsequent changes reduce their respective preceding
sums by medians of 6.60\% and 1.35\%. Shortening individual rows
helps on 45 covers and leaves nine unchanged. The three stages
together save 61.66\% at the median, ranging from 8.92\% to 90.50\%.
The median reduction in the packet alone is 26.84\%, in the number
of prepared ring products 25.00\%, and in one copy of the public
reader matrices 58.09\%. The latter two quantities are outside
the direct sum.

The best cover changes on Mult-64, AES-128 and SHA-256.
For AES-128 the original four-input Rank cover barely benefits
from arity adaptation. Its direct sum drops to $153.06$ after
both address refinements, while Band reaches $98.97$ in the same
units. These rankings are conditional on the cost model. Even
the smallest new direct rate on the six circuits, on Keccak-$f$,
is about $5.40\cdot10^{11}$ bits per original gate.
The synthetic width profiles have no pin information. We do not
extrapolate these reductions to those profiles.

\subsection{Anchor Row Counts}\label{sec:anchor-results}

We took the final schedule of Section~\ref{sec:visit-results}
as the baseline and applied Theorem~\ref{thm:anchors}. We kept
the same moduli and the same error allowance $B_0+2^c-1$ for
each step. A transmitted row can now have more bits per coefficient.
We charged those bits and checked the scaled residual inequality
for every group using integer arithmetic. A separate test enumerated
20,592 integer schedules, including the singleton fallback.

\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Arity cap & Skip low rows & Group as well & From layer-wide & Matrix\\
\midrule
4 &46.11\%&95.36\%&97.90\%&97.29\%\\
6 &37.53\%&95.06\%&98.03\%&96.78\%\\
8 &36.12\%&95.63\%&98.61\%&97.20\%\\
All &40.12\%&95.36\%&98.40\%&97.10\%\\
\bottomrule
\end{tabular}
\end{center}
The first two columns give median cumulative reductions in
packet plus columns relative to~\eqref{eq:visit-cost}.
The third compares the final sum to the earlier layer-wide
rule. The last measures one copy of the public reader matrices
relative to the schedule before grouping, outside the direct sum.
The second column ranges from 90.32\% to 97.66\% across individual
covers. The lowest direct rate is still $2.07\cdot10^{10}$
bits per gate on Keccak-$f$. The minimum within each circuit
still has cap four. These are calculated lengths.

\paragraph{Widths without wiring.}
Grouping also works when pin locations are unavailable. We keep
the layer-wide prefix rule on the width profiles and repeat
the search of Table~\ref{tab:search}. At width $2^{64}$ the
following values are direct bits per original gate.
\begin{center}
\begin{tabular}{@{}crrrrc@{}}
\toprule
$r$ & Prefix & Skip & Group & Best sampled & $(\log U,W_w,W_f)$\\
\midrule
2&1.10239&1.09605&1.08233&1.02808&$(192,5,\text{--})$\\
4&0.72122&0.65789&0.52225&0.50855&$(192,7,5)$\\
6&2.21854&1.67875&0.54244&0.52302&$(96,9,5)$\\
8&5.04109&3.54623&0.40091&0.37005&$(64,9,3)$\\
\bottomrule
\end{tabular}
\end{center}
Only the last two columns use a parameter search. The preferred
arity at this width changes from four to eight. At fixed precision
the eight-input packet alone costs $0.32649$ bits per gate.
The first sampled width exponents with a grouped sum below one
are 58, 60 and 61 for $r=4,6,8$. No binary point meets the
threshold. These numbers exclude the rest of the protocol.

\paragraph{A separate structural diagnostic.}
We removed forced roots, counted joins and applied the single
topological pass of Corollary~\ref{cor:joins}. The rightmost
column is $(|H|+c_*j(H))/g$. It omits the finite cutoff term
and all communication costs.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Circuit & $g$ & $j(\varnothing)$ & $|H|$ & $j(H)$ & Leading term\\
\midrule
Add-64 &312&124&0&124&.119208\\
Mult-64 &13611&11532&1891&3907&.225029\\
Div-64 &16569&12219&61&10145&.187333\\
AES-128 &34448&34088&3737&17309&.259194\\
SHA-256 &132961&127973&18794&34485&.219143\\
Keccak-$f$ &152000&149440&7360&105280&.256170\\
\bottomrule
\end{tabular}
\end{center}
Four of the six expressions lie below a quarter. No such
finite cover ratio is inferred. The 54 measured covers above
continue to use the three original compiler rules.

\paragraph{A second contraction.}
Using~\eqref{eq:iterated}, we repeated the same topological sweep
on the graph of joins. Each sweep chooses a vertex when its
current deletion removes at least four joins. We kept the
supergraph links for this diagnostic. The following results
use two rounds with no additional roots chosen by sampling.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Circuit & $h$ & $m_2$ & $g-4h-m_2$ & $(h+c_*m_2)/g$\\
\midrule
Add-64 &0&61&251&.058643\\
Mult-64 &1891&62&5985&.140298\\
Div-64 &1952&2264&6497&.158795\\
AES-128 &5054&7370&6862&.210885\\
SHA-256 &19408&9957&45372&.168429\\
Keccak-$f$ &25749&23653&25351&.216076\\
\bottomrule
\end{tabular}
\end{center}
All six expressions are below a quarter before height and
cutoff charges. The calculation uses no girth assumption.
It supplies neither a finite quarter cover nor a communication
measurement. We separately checked 10,000 small path lifts and
the local tree counts for $2\le l\le128$.
For the general quarter proof, we also tested all 9,856
six-vertex simple DAGs consistent with a fixed order and
the indegree bound. Additional delay, layered and random
examples exercised 4,063 local blocks, including 1,423
overlaps between the parent and child sets and 175 early
cycles. Both closure rules were exercised. We checked the
charge bound and the path inequality with three subsequent
cut sets per reduction. These finite checks supplement the
proof of Theorem~\ref{thm:quarter}.

\subsection{Two-Layer Execution}\label{sec:demo}

We ran the trace of Section~\ref{sec:construction} in a single
Python process. The three senders each receive only their local
view and public data. They finish before the evaluator runs.
The code uses negacyclic ring arithmetic with nonzero noise
distribution, secret-key Ring-GSW, two consecutive readers per
layer and actual integer packet rounding. For clarity, the
ciphertext for $\mu$ has $2L$ rows
$(a,-sa+e)+\mu\,\operatorname{diag}(\g,\g)_{\rm row}$
with fresh $a,e$ per row. Multiplication decomposes the left
ciphertext and multiplies by the right ciphertext. For the final
product put the encrypted small polynomial on the left.
The lower $L$ rows supply the selection coefficients.

With $n=3$, $b=96$, $\ell=20$, $k_T=2$ the packet uses
$2\cdot704+(5\cdot2\cdot22+2)(96+20)+22=27182$
bits. Together with the columns this is $165638$ bits per sender,
before auxiliary costs. All eight input triples passed the first
masked-wire check and recovered the intended final bit.
Four isolated tests per triple rejected an altered tag with
unchanged bit, a noncanonical tag, a nonbit and a missing pair.
For a changed bit, exactly one of the four tags passes, illustrating
the deliberately weak toy tag. These predicate tests are separate
from the one-call protocol. We also checked the weighted reader
recurrence and share additivity on 24 random test cases, each with
ordinary aggregation and a private completion.

The trace uses deterministic test coins, independent masks supplied
as encrypted bits in place of seed expansion, and ideal preparation
and checking. It tests neither the bounded-call implementation
nor the computational assumptions. Its size and timing have no
bearing on the security of a deployed system.

\subsection{Scope of Measured Savings}

The improvement concerns bits sent per original binary gate.
It is not a rate per AND gate. The public truth tables and circuit
description must already be available. The construction trades
local computation for communication and can move a substantial
amount of traffic to the evaluator. In particular a large fan-in
requires enumerating many monomials even at a fixed layer.
The polynomial in \eqref{eq:main} can be large. The asymptotic
theorem does not certify that a specific finite circuit crosses
the one-bit threshold. For finite parameters in the local variant
one must bound the actual remaining traffic by
\[
 F_{\rm rest}<G-P_{\rm short}-T_{\rm live}
\]
for the layer-wide rule. With grouped rows, replace the two direct
terms by the first line of~\eqref{eq:visit-cost} and
\eqref{eq:group-charge}. The residual charge includes the entire auxiliary implementation,
broadcast, setup and client communication. We give a reproducible
arithmetic example in Appendix~\ref{app:finite} to show its
sensitivity to circuit width. Efficient concrete implementations
of the auxiliary computations remain open.

\section{Direct Tensor Baseline with Finite Accounting}\label{app:baseline}

\subsection{Direct Tensor Baseline}\label{sec:direct}

One might ask whether a full tensor already gives the leading
coefficient. It does, at a slower arity growth. We give the
comparison explicitly. This is an alternative derivation using
the product idea of Li et al.~\cite{lll}, the large gates
of Ishai et al.~\cite{ill}, and the unary traversal here.
It requires its own multilinear extension and a sharing argument.

Take $r$ independently switched exact copies of the wire digest.
At one tuple of digest coordinates write $\ell_i-k_i=s_ix_i$
over the lifted ring. For a single gadget position $g$ choose
uniform $C_\varnothing$, and in order of increasing maximum
index publish, for $j=\max S$,
\[
 C_S=s_j C_{S\setminus\{j\}}+e_S+
        \ind{S=[r]}(-1)^{r+1} w g .
\]
Use fresh errors and independent initial randomness across
gadget positions. Prepare the $L^r$ products of lifted offsets
before sharing. Use the same public vectors for all tuples.
The two local formulas at the chosen position are
\[
 G=-C_\varnothing\prod_i k_i,\qquad
 E=\sum_{S\subseteq[r]}(-1)^{|S|+1}C_S
             \prod_{i\in S} x_i\prod_{i\notin S}\ell_i .
\]
Expanding the initial term gives $-C_\varnothing\prod_i
(\ell_i-s_ix_i)=G$. The target contributes $wg\prod_i x_i$.
The factor multiplying $(-1)^{|S|+1}e_S$ is
\[
 \prod_{i\in S}x_i
 \prod_{\substack{i<\max S\\i\notin S}}\ell_i
 \prod_{i>\max S}k_i .
\]
Indeed, all ways of appending larger indices sum to the product
of $\ell_i-s_ix_i$ on those indices. After erasing the switches,
process the secrets $s_1,\ldots,s_r$ in order. At step $j$ the
$2^{j-1}$ earlier subset vectors are independent uniform bases
and each is used once in that group. The later secrets and
the target are known. One common-secret Ring-LWE challenge per
group suffices. Apply the unary reader from the last axis to the
first, with weights the other outstanding digest coordinates
times already extracted bits. The garbler still applies a linear
map to prepared products, so both sharing proofs apply.

\paragraph{Precision check.}
Keep $p,U,A$ from the chosen regime. For this baseline take
\[
 \Delta=U^{10r(A+S+d_{\he}+\gamma+10)} .
\]
Then $L=\log_U(p\Delta)=O(r^2)$ for fixed family degree.
The wire digest bound $H\le U^{\gamma+1}$ and the lift estimate
for the switched leaves continue to hold. The initial error is
at most $2^r N^r B_e p^r\le U^{r(A+2)+1}$ eventually, since
$H\le p$ and $r\log N=o(\log U)$. The weighted preimages are
bounded by $U^A$. With $r\gamma\le S$ steps the resulting error
is at most $U^{r(A+2)+2S+3}$ by the same recurrence with full
public readers. The remaining selection, carry and contraction
bounds of Lemma~\ref{lem:err} fit the stated $\Delta$, with no
internal folds to refresh. This comparison assumes Ring-LWE
at the corresponding modulus as well.

\paragraph{What folding buys.}
For $r=\Theta(\log\lambda/\log\log\lambda)$, $L^r$ and $2^rL$
are polynomial. The general leading coefficient still tends to
$1/4$ and the consecutive-level bound is still
$O(1/\log\log\lambda)$. Even the earlier path-hitting
bound~\cite[Main Theorem 1]{ccmn} would give a leading upper
bound $2/5+o(1)$ by hitting paths on $\fl{\log_2 r}$ vertices.
Thus beating one bit alone cannot distinguish the folded route.
At $r=\Theta(\log\lambda)$, $L^r$ is superpolynomial already
for $L=\Omega(r)$. Folding supports this endpoint with
$O(L^2\log r)$ prepared products per layer by Lemma~\ref{lem:shared}.
This is a separation in the resources of two specified constructions.
It is not a lower bound for all direct protocols.

\subsection{Finite Accounting Example}\label{app:finite}

This example measures lengths of two specified messages. It uses
a separate, finite choice of the moduli. It gives neither a security
level nor a runtime estimate. The circuit shape has 32 layers of
width $w$, followed by widths $w/2,w/4,\ldots,64$.
Use the cheapest band offset by gate count, retaining the last
layer and breaking ties in favor of the first offset. For $r=4$
and $w=2^{64}$ this gives $G=33w-64$ and $\dd=45$. No output copies are needed, so $B=G$.
Use $n=5$, $N=1024$, $\mi=\mo=64$, $B_s=B_e=8$,
$\kappa=100$ and $d_{\he}=14+2r$.
This is a synthetic shape calculation. The immense modulus relative
to $N$ has no concrete hardness justification.

\paragraph{Exact finite recurrence.}
Use the traversal of Section~\ref{sec:protocol}. In \eqref{eq:lift}
use the actual digest bounds of the chosen tree. At each tensor node use
$N^2B_e X(2p+X)$ with $X$ the maximum of its two child bounds.
Start the read recurrence at the root product error and at step $i$
apply
\[
 E\gets \beta E+Nm_i Z_i\, n(B_0+2^{c_i}-1),
\]
where $Z_i$ includes the remaining internal hash levels.
Write $u_0=\log U$. A full label contraction at $\Delta$ selects
one digit. For a pack the sum of weights in a layer of width $k$
is $\omega(k)=\fl{k/u_0}(U-1)+2^{k\bmod u_0}-1$, since $u_0$
divides $b$. Thus the tighter version of \eqref{eq:gamma} is
\[
 \Gamma_f=(\Omega+N\mo)E_g+
 N\dd L\big((r+1)E_s+H'\sum_{v\in\mathcal I}E_v\big),
 \quad \Omega=\sum_d\omega(K_d),
\]
where $E_v$ denotes the tensor error at $v$.
Use $\ell=\kappa+\ceil{\log R_{\max}}+2+\ceil{\log n}$,
where $R_{\max}$ replaces the pack sum in \eqref{eq:R} by
$\dd+\ceil{B/b}$. This slightly different finite choice still has
$Rn/2^\ell\le 2^{-\kappa-2}$.

Start with all $c_i=0$ and let $B'$ be
$\fl{\Delta/2^{\ell+\kappa+3}}-\Gamma_f$. Reject negative $B'$.
Distribute $B'$ in proportion to $m_i^2L$, rounding the allocated
budgets $B_i'$ down. Let
\[
 J=3^rNLU\big(\Omega+N\mo+N\dd L(r+1)NHLU\big).
\]
Choose the greatest $c_i<Q$ satisfying
$J\beta^{S-i}Nm_iZ_i n(2^{c_i}-1)\le B_i'$.
A forward recomputation checks the rounded budget.

\paragraph{Precision rule for the sweep.}
Start at $L=16$, fix $u_0=96$ and set $Q=Lu_0$. Recompute the
smallest positive hash depths meeting capacity at each trial. Use
the smallest positive multiple $b$ of $u_0$ for which $p>2B_s$
and the lift bound is at most $2^{-\kappa-3}$. Let $\Gamma_1$
be the unrounded $\Gamma_f$ with a single source of reader noise
per step. If precision is insufficient for the single-source test
or the $n$-source budget above, retry at
\[
 L\gets\max\left\{L+1,
 \ceil{(b+\ell+\kappa+3+\ceil{\log\Gamma_1})/u_0}\right\}.
\]
Stop at the first successful trial. This deterministic rule can
skip feasible points. The code rounds each of the three probability
bounds up to units of $2^{-\kappa-4}$ and checks their sum against
16 units.

\paragraph{An exact point.}
For the balanced four-input tree at $w=2^{64}$, $u_0=96$,
$L=227$, $Q=21792$, $b=3936$,
$(W_w,W_f)=(17,16)$ and $(\gamma_w,\gamma_f)=(15,2)$,
the two direct costs are
\[
\begin{aligned}
 NQ+(b+\ell)R &=313\,774\,305\,343\,500\,069\,937,\\
 T_C &=136\,493\,805\,948\,545\,018\,880.
\end{aligned}
\]
Their sum divided by $G$ is $0.739669\ldots$.
The remaining communication must be strictly less than
$158\,474\,443\,140\,370\,114\,447$ bits per party to achieve the
finite target. The asymptotic bound does not imply this inequality.
The accompanying code recomputes the costs using integer arithmetic.
It also checks all $65\,520$ message and nonzero shift pairs for
\eqref{eq:amd} over $\F_{16}$ modulo $Y^4+Y+1$. At most two
of the 16 coins accept, as predicted by the root count.

\end{document}